\PassOptionsToClass{envcountsame,envcountsect,orivec}{llncs}
\documentclass[runningheads]{llncs}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
\fi
\usepackage{amssymb,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\definecolor{linkblue}{RGB}{0,51,153}
\usepackage{tikz}
\tikzset{
  path diagram/.style={font=\small,>=stealth},
  path cell/.style={draw,rounded corners=2pt,fill=white,minimum width=5.8mm,minimum height=4.8mm,inner sep=2pt},
  selected cell/.style={draw=linkblue,fill=blue!7,semithick},
  chosen path/.style={draw=linkblue,thick},
  other path/.style={draw=black!80,semithick,densely dashed}
}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\renewcommand{\orcidID}[1]{\unskip\,\orcidlink{#1}}

\hypersetup{
  bookmarksdepth=3,
  pdftitle={SuperCollision Quantum Security of Balanced Feistel Networks},
  pdfauthor={Chongxu Ren}
}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\AddToHook{env/proof/begin}{\theopargself}
\AddToHook{env/proof/end}{\leavevmode\qed}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\sR}{\mathsf{R}}
\newcommand{\sL}{\mathsf{L}}
\newcommand{\sD}{\mathsf{D}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\law}{\operatorname{law}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathcal R}
\newcommand{\K}{\mathcal K}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Vcal}{\mathcal V}

\newcommand{\Dcal}{\mathcal D}

\newcommand{\HH}{\mathcal H}
\newcommand{\xorsum}{\mathop{\textstyle\bigoplus}\limits}
\newcommand{\Rep}{\mathsf{Rep}}
\newcommand{\Rec}{\mathrm{rec}}
\newcommand{\Mis}{\mathrm{miss}}

\newcommand{\secname}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}

\usetikzlibrary{arrows.meta,calc,positioning}
\colorlet{teal}{linkblue}
\colorlet{ink}{black}
\colorlet{wash}{blue!4}
\colorlet{tint}{blue!7}
\colorlet{rulegray}{black!60}
\tikzset{wire/.style={draw=ink,thick},lab/.style={font=\small},
 box/.style={path cell},green/.style={path cell,selected cell}}
\begin{document}
\title{SuperCollision Quantum Security of~Balanced~Feistel~Networks}
\titlerunning{SuperCollision Quantum Security of Balanced Feistel Networks}
\author{Chongxu Ren\orcidID{0009-0006-6230-3375}\thanks{This is joint work with two coauthors who remain anonymous in this version.}}
\authorrunning{C. Ren}
\institute{Department of Computer Science and Technology,\\
Tsinghua University, Beijing, China\\
\email{rcx23@mails.tsinghua.edu.cn}}
\maketitle

\begin{abstract}
A balanced Feistel network turns private functions on $n$-bit words into a permutation on $2n$-bit blocks. We study how many adaptive quantum queries are needed to distinguish this permutation from a uniform one when the round functions are independent and uniformly random. For five rounds and forward queries, we prove an advantage bound of $O(q/2^{n/2}+q^{5/2}/2^n)$. For six rounds and coherent access to both directions, we prove $O(q/2^{n/2})$. Constant advantage therefore requires $\Omega(2^{2n/5})$ and $\Omega(2^{n/2})$ queries, respectively.

Both bounds follow from a geometric comparison on partial permutations. Each partial permutation specifies the endpoints of a family of Feistel paths. We retain paths that share a round-function entry and control the interference between families that occupy the same cells. In five rounds we average compatible assignments in the Walsh basis and track repeated output rows in the comparison. In six rounds the two middle addresses allow us to recover the paths in either direction.
\end{abstract}

\section{Introduction}
A Feistel round adds a function of one half of a block to the other half. The round is invertible even when the function is not. Luby and Rackoff~\cite{luby-rackoff} showed that independent private random functions suffice to obtain classical pseudorandomness in three rounds and strong pseudorandomness in four. The natural scale in their bounds is the birthday bound $2^{n/2}$ for a single $n$-bit half of the block.

With quantum access, an adversary can query a superposition of inputs and combine the answers before choosing its next query. This changes both the number of rounds needed and the significance of a collision inside the network. The early quantum distinguishers of Kuwakado and Morii~\cite{kuwakado-morii}, Kaplan et al.~\cite{kaplan-feistel} and Ito et al.~\cite{ito-feistel} show why the classical round counts alone give little guidance. We study the query complexity of distinguishing at five and six rounds. In particular, we seek a bound that reaches the branch birthday scale even when a query can coherently select encryption or decryption.

\subsection{Security Bounds}
Each round function is sampled independently and uniformly from the functions on $n$-bit words. All calls use the same private tables. The ideal oracle uses one uniform permutation on $2n$-bit blocks. We write $\mu_r$ for the law of the $r$-round permutation and measure advantage by the absolute difference of acceptance probabilities. Q2-CPA allows adaptive forward XOR queries (qPRP). Q2-CCA also allows inverse XOR queries, with a coherent choice of direction (qSPRP). Section~\ref{sec:model} gives the experiments.

\begin{theorem}[Five-round Q2-CPA]\label{thm:five-forward}
For all integers $n\ge1$ and $q\ge0$,
\begin{equation}\label{eq:main5}
 \Adv^{\rm qPRP}(\mu_5,q)=O\!\left(\frac{q}{2^{n/2}}+\frac{q^{5/2}}{2^n}\right).
\end{equation}
\end{theorem}
\begin{theorem}[Six-round Q2-CCA]\label{thm:six-birthday}
For all integers $n\ge1$ and $q\ge0$,
\begin{equation}\label{eq:main6}
 \Adv^{\rm qSPRP}(\mu_6,q)=O\!\left(\frac{q}{2^{n/2}}\right).
\end{equation}
\end{theorem}
\begin{corollary}[Queries for constant advantage]\label{cor:scales}
For any fixed $\eta>0$, advantage at least $\eta$ requires $\Omega_\eta(2^{2n/5})$ forward queries at five rounds and $\Omega_\eta(2^{n/2})$ queries in either direction at six rounds.
\end{corollary}
\begin{proof}
If $q\le c2^{2n/5}$, the two terms in~\eqref{eq:main5} are at most $c2^{-n/10}$ and $c^{5/2}$. If $q\le c2^{n/2}$, the term in~\eqref{eq:main6} is at most $c$. In each case a sufficiently small $c>0$ depending on $\eta$ makes the advantage less than $\eta$.
\end{proof}
The term \emph{SuperCollision} refers to the quantum collision scale of a single $n$-bit branch. Given direct access to a uniform random function on $n$-bit words, finding a collision with constant probability takes $\Theta(2^{n/3})$ quantum queries~\cite{zhandry-collision}. Both lower bounds in Corollary~\ref{cor:scales} exceed this scale, and the six-round bound reaches the branch birthday scale $2^{n/2}$. The adversary in our experiments sees only the $2n$-bit permutation, which has no collisions on distinct inputs.

Whether either exponent is attainable remains open. The six-round bound also applies to longer networks (Corollary~\ref{cor:longer}). Appendix~\ref{sec:q2-feistel-transfers} transfers the bounds by affine changes of coordinates, and Appendix~\ref{sec:round-prfs} gives the reduction for independently keyed quantum PRFs.

\subsection{The Geometry of Shared Entries}
A partial permutation records several input--output pairs. For each pair, the round functions determine a path between its endpoints. If two paths read the same table at the same address, they must see the same word. We call this a \emph{contact}. To see its cost, fix the outer functions and the two endpoints of a path in six rounds. There are two free middle words $u,v$. At the second inner table the required value is $a+v$, where $a$ is fixed by the input. Meeting an earlier path there fixes $u$, and the stored value fixes $v$. Only one of $2^{2n}$ choices remains. The shared cell saves one independent table value, multiplying its weight in probability by $2^n$. The resulting relative weight is $2^{-n}$.

Discarding every such contact can therefore cost order $h/2^n$ in squared norm after $h$ queries. The sum of the square roots grows as $q^{3/2}/2^{n/2}$, which reaches constant order at $q=2^{n/3}$. To go beyond this scale we keep the first contact. We must also account for interference. Several assignments of endpoints to paths can occupy the same cells, so their amplitudes add before we square them.

\paragraph{A common comparison.}
We arrange the probabilities of partial permutations into a Gram matrix. Its off-diagonal entries describe interference between different sets of endpoints. A query extends a partial permutation by one pair with a Walsh sign. In Section~\ref{sec:q2-dual} we construct a quadratic form that dominates the two final Gram matrices and decreases under every permitted query extension. This gives an adaptive bound by checking one linear map at a time.

Section~\ref{sec:openings} relates that comparison to the paths. One map encodes the endpoints as partial tables before the query is specified. A second map marks the path that must supply the answer. The comparison charges the squared norm excess of the first map once. Its remaining cost depends on how well reading the tables agrees with exposing a partner and then marking its path.

\paragraph{Five rounds.}
Only one middle word is free. Even with no shared cells, several assignments can realize the same partial tables. We identify each assignment with a subspace of vectors invariant under certain translations. In a common Walsh basis the projections onto these subspaces are diagonal, so we can average precisely the assignments that support each frequency. The error also depends on how often two outputs share their first word. We keep this count in the quadratic form and bound its change under a forward query. Section~\ref{sec:five} shows why this gives the term $q^{5/2}/2^n$.

\paragraph{Six rounds.}
The two middle words predict the two end addresses. For the path lists retained in Section~\ref{sec:feistel-six-cca}, this recovers the pairing of visible middle cells. When a shared end is hidden, we bound the number of remaining pairings and the weight carried by their common component. The resulting opening error is $O(2^{-n/2})$ uniformly over both directions.

\subsection{Related Work}
Chartouny, Patarin and Toulemonde~\cite{cpt-five} studied quantum distinguishers for five-round Feistel networks. Chartouny, Cogliati and Patarin~\cite{ccp-six} studied classical and quantum distinguishers for six rounds. These works bound the cost of specific distinguishers. Corollary~\ref{cor:scales} gives query lower bounds for all adaptive quantum distinguishers with forward access at five rounds and coherent access to both directions at six rounds.

Zhandry's recording technique~\cite{zhandry-record} and quantum lazy sampling~\cite{cmsz-lazy} describe the information in a quantum query to a random function. For permutations we use the matching coordinates of compressed permutation oracles~\cite{carolan,carolan-majenz-compressed,kim-compression}. In particular, we state the ideal query estimate we use from Kim in Theorem~\ref{thm:perm-isometry}.

Bhaumik et al.~\cite{bhaumik-bad-norms} identified an operator norm issue in an earlier adaptive Feistel argument~\cite{hosoyamada-iwata}. Their analysis for a single parallel batch illustrates the importance of controlling coherent sums of paths. For adaptive bidirectional access, Carolan~\cite[Theorem~6.5]{carolan} proved advantage $O(q^3/2^{n/2})$ for seven rounds. Theorem~\ref{thm:six-birthday} gives a linear dependence on $q$ at six rounds. Huang et al.~\cite{huang-feistel-tools} considered a different construction with independent permutation layers around a Feistel core and classical direction control.
\section{Preliminary}\label{sec:model}
Throughout the paper, $V=\F^n$ denotes the space of $2^n$ branch words and $X=V^2$ the space of $2^{2n}$ blocks. Addition on words and blocks is bitwise XOR, and linear maps on words and blocks are over $\F$ unless stated otherwise. Quantum amplitudes and operators use the complex field. For any finite set $D$, $\Sym(D)$ denotes the symmetric group on $D$, $\Unif(D)$ denotes the uniform distribution on $D$, and $\mathbb C^D$ carries the orthonormal basis $\{|u\rangle:u\in D\}$. We write $A^*$ for the adjoint of a linear operator $A$, and $\|\cdot\|$ for the Euclidean norm on vectors and the induced operator norm on linear maps.

\subsection{Balanced Feistel}
We represent balanced Feistel using alternating right- and left-wire updates so that successive rounds require no explicit wire swap. For any function $f:V\to V$, define the involutions $\sR_f,\sL_f\in\Sym(X)$ by
\[
 \sR_f(x,y)=(x,\,y+f(x)),\qquad \sL_f(x,y)=(x+f(y),\,y).
\]
Given round functions $F_1,\ldots,F_r:V\to V$, the \emph{$r$-round balanced Feistel permutation} $P_r\in\Sym(X)$ applies $\sR_{F_1},\sL_{F_2},\sR_{F_3},\ldots$ in order (starting with $\sR_{F_1}$ and alternating through round $r$). We write $\mu_r$ for the \emph{ideal-round Feistel distribution} of $P_r$ obtained by sampling $F_1,\ldots,F_r:V\to V$ independently and uniformly once.

Writing $\tau(x,y)=(y,x)$ for the wire swap and ordering each intermediate state with the next round's input word first recovers the standard Feistel recurrence
\begin{equation}\label{eq:feistel-normal-recurrence}
 (y_i,y_{i-1})\longmapsto(y_{i+1},y_i),\qquad
 y_{i+1}=y_{i-1}+F_i(y_i).
\end{equation}
After $r$ rounds this produces $\tau^r P_r$ in our alternating convention, whereas the traditional right-first convention $(L,R)\mapsto(R,L+f(R))$ corresponds to $\tau(\tau^r P_r)\tau$ (Figure~\ref{fig:feistel-rounds}).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=stealth,
  font=\small,
  wire/.style={thick},
  fbox/.style={draw, rounded corners=2pt, fill=blue!7, minimum width=0.72cm, minimum height=0.52cm, inner sep=1pt},
  xor/.style={draw, circle, inner sep=0pt, minimum size=0.34cm, thick},
  dot/.style={fill, circle, inner sep=1.2pt}
]
  \def\yT{1.14}
  \def\yB{0.0}
  \def\yM{0.57}

  \node[left] at (0,\yT) {$y_1$};
  \node[left] at (0,\yB) {$y_0$};
  \node[right] at (10.2,\yT) {$y_5$};
  \node[right] at (10.2,\yB) {$y_4$};

  \node[xor] (x1) at (1.5,\yB) {};
  \draw (x1.west)--(x1.east) (x1.south)--(x1.north);
  \node[xor] (x2) at (3.9,\yT) {};
  \draw (x2.west)--(x2.east) (x2.south)--(x2.north);
  \node[xor] (x3) at (6.3,\yB) {};
  \draw (x3.west)--(x3.east) (x3.south)--(x3.north);
  \node[xor] (x4) at (8.7,\yT) {};
  \draw (x4.west)--(x4.east) (x4.south)--(x4.north);

  \draw[wire] (0,\yT) -- (1.5,\yT) node[dot] (d1) {} -- (x2.west);
  \draw[wire] (x2.east) -- node[above,yshift=1pt] {$y_3$} (6.3,\yT) node[dot] (d3) {} -- (x4.west);
  \draw[wire,->] (x4.east) -- (10.2,\yT);

  \draw[wire] (0,\yB) -- (x1.west);
  \draw[wire] (x1.east) -- node[below,yshift=-1pt] {$y_2$} (3.9,\yB) node[dot] (d2) {} -- (x3.west);
  \draw[wire,->] (x3.east) -- (8.7,\yB) node[dot] (d4) {} -- (10.2,\yB);

  \node[fbox] (f1) at (1.5,\yM) {$F_1$};
  \draw[->] (d1) -- (f1.north);
  \draw[->] (f1.south) -- (x1.north);

  \node[fbox] (f2) at (3.9,\yM) {$F_2$};
  \draw[->] (d2) -- (f2.south);
  \draw[->] (f2.north) -- (x2.south);

  \node[fbox] (f3) at (6.3,\yM) {$F_3$};
  \draw[->] (d3) -- (f3.north);
  \draw[->] (f3.south) -- (x3.north);

  \node[fbox] (f4) at (8.7,\yM) {$F_4$};
  \draw[->] (d4) -- (f4.south);
  \draw[->] (f4.north) -- (x4.south);

  \node[above,yshift=4pt] at (1.5,\yT) {$\sR_{F_1}$};
  \node[above,yshift=4pt] at (3.9,\yT) {$\sL_{F_2}$};
  \node[above,yshift=4pt] at (6.3,\yT) {$\sR_{F_3}$};
  \node[above,yshift=4pt] at (8.7,\yT) {$\sL_{F_4}$};
\end{tikzpicture}
\caption{Four-round alternating balanced Feistel $P_4 = \sL_{F_4}\circ \sR_{F_3}\circ \sL_{F_2}\circ \sR_{F_1}$ in recurrence coordinates~\eqref{eq:feistel-normal-recurrence}: round $i$ reads $y_i$ and updates $y_{i+1}=y_{i-1}+F_i(y_i)$.}\label{fig:feistel-rounds}
\end{figure}

\subsection{Quantum Query Model and Security Games}\label{sec:block-games}
We work in the information-theoretic quantum query model. The adversary has oracle access only to the sampled permutation (with unrestricted computation between queries), while the underlying round functions remain private. For a direction bit $\mathsf{dir}\in\{+,-\}$ and a permutation $P\in\Sym(X)$, set $P_+=P$ and $P_-=P^{-1}$. The coherent XOR block oracle acts on $\mathbb C^{\{+,-\}\times X\times X}$ as
\begin{equation}\label{eq:oracle}
 O_P|\mathsf{dir},x,z\rangle=|\mathsf{dir},x,z+P_{\mathsf{dir}}(x)\rangle .
\end{equation}
In the quantum pseudorandom permutation (\emph{qPRP}) game, $\mathsf{dir}=+$ is fixed. In the strong quantum PRP (\emph{qSPRP}) game, $\mathsf{dir}$ may be queried in coherent superposition. Starting from a state independent of the sampled oracle, a $q$-query tester $\mathcal A$ interleaves arbitrary unitaries on its workspace with at most $q$ calls to~\eqref{eq:oracle}, followed by a binary measurement outputting $\mathcal A^{O_P}\in\{0,1\}$.
\begin{definition}[Adaptive block-oracle advantage]\label{def:quantum-advantage}
For a distribution $\mu$ on $\Sym(X)$ and $\mathsf{Game}\in\{\mathrm{qPRP},\mathrm{qSPRP}\}$, the $q$-query distinguishing advantage is
\[
 \Adv^{\mathsf{Game}}(\mu,q)=
 \sup_{\mathcal A}
 \left|\Pr_{P\sim\mu}[\mathcal A^{O_P}=1]
       -\Pr_{\pi\sim\Unif(\Sym(X))}[\mathcal A^{O_\pi}=1]\right|,
\]
where the supremum ranges over all $q$-query testers allowed by $\mathsf{Game}$ (with the oracle sampled once).
\end{definition}
A family of permutation distributions $\mu=\mu_n$ has \emph{polynomial-query security} in $\mathsf{Game}$ if $\Adv^{\mathsf{Game}}(\mu_n,q(n))$ is negligible in $n$ for every polynomial $q(n)$.

Whenever a reversible circuit $D$ computes $g_{\mathsf{dir}}(x)$ into a zeroed ancilla, XORing into the answer register via $C$ and uncomputing gives
\begin{equation}\label{eq:compute-xor-uncompute}
 D^* C D|\mathsf{dir},x,0,z\rangle=|\mathsf{dir},x,0,z+g_{\mathsf{dir}}(x)\rangle ,
\end{equation}
so evaluating $g_{\mathsf{dir}}$ in $m$ oracle calls implements its coherent XOR oracle in $2m$ calls. In particular, the wire swap $\tau$ (and more generally any public affine bijection on inputs or outputs) preserves advantage query for query in both games (Lemma~\ref{lem:adv-affine}).
\begin{lemma}[Simulation of an independent suffix]\label{lem:adv-basic}
If $P$ and $H$ are independent random permutations of $X$, then in either game
\[
 \Adv^{\mathsf{Game}}(\law(H\circ P),q)\le\Adv^{\mathsf{Game}}(\law(P),2q).
\]
\end{lemma}
\begin{proof}
Given a challenge oracle $O_Q$ (where $Q$ is either $P$ or $\pi\sim\Unif(\Sym(X))$), sample $H$ once and compute $H(Q(x))$ when $\mathsf{dir}=+$ or $Q^{-1}(H^{-1}(x))$ when $\mathsf{dir}=-$ into a zeroed ancilla, controlling $H,H^{-1}$ on $\mathsf{dir}$. Each evaluation uses one call to $O_Q$, so~\eqref{eq:compute-xor-uncompute} simulates $q$ queries to $O_{H\circ Q}$ in at most $2q$ calls, and for every fixed $H$ the composition $H\circ\pi$ remains uniform on $\Sym(X)$.
\end{proof}

\subsection{Walsh Phases and Private Oracle Registers}\label{sec:walsh}
On any binary vector space $D=\F^m$, let $\langle\alpha,v\rangle=\sum_{i=1}^m\alpha_i v_i\bmod 2$ denote the standard $\F$-inner product and define the additive character $\chi_\alpha(v)=(-1)^{\langle\alpha,v\rangle}$ for $\alpha,v\in D$. Characters satisfy $\chi_\alpha(u+v)=\chi_\alpha(u)\chi_\alpha(v)$, $\chi_{\alpha+\beta}(v)=\chi_\alpha(v)\chi_\beta(v)$, and the orthogonality relation
\[
 |D|^{-1}\sum_{v\in D}\chi_\alpha(v)=\mathbf{1}_{\alpha=0}.
\]
The \emph{Walsh--Hadamard basis} of $\mathbb C^D$ consists of the orthonormal vectors
\[
 |\widehat\alpha\rangle=|D|^{-1/2}\sum_{v\in D}\chi_\alpha(v)|v\rangle \qquad (\alpha\in D),
\]
where we abbreviate $|+\rangle=|\widehat 0\rangle$ on a single word space $V$. For any shift $t\in D$, the XOR translation operator $X_t|v\rangle=|v+t\rangle$ is diagonalized by this basis:
\begin{equation}\label{eq:walsh-translation}
 X_t|\widehat\alpha\rangle=\chi_\alpha(t)\,|\widehat\alpha\rangle .
\end{equation}

To analyze a sampled-once oracle $P\sim\mu$ coherently, we purify its randomness into a private oracle register initialized to the unit prior $\sum_{P}\sqrt{\mu(P)}\,|P\rangle$ and answer each query with the controlled unitary $\sum_P|P\rangle\langle P|\otimes O_P$. Because the adversary never acts on the private register, measuring it in the $|P\rangle$ basis at the end commutes with the entire interaction and reproduces the exact sampled-once acceptance probability $\sum_P\mu(P)\Pr[\mathcal A^{O_P}=1]$. For $r$-round balanced Feistel, we purify the $r$ independent uniform round functions directly into the uniform superposition $|+\rangle^{\otimes r\cdot 2^n}$ over all round-table entries. Applying a local Walsh--Hadamard transform to the answer register of~\eqref{eq:oracle} diagonalizes each query into a phase kickback: since $O_P$ acts as $X_{P_{\mathsf{dir}}(x)}$ on the answer register,~\eqref{eq:walsh-translation} gives
\begin{equation}\label{eq:oracle-phase-diag}
 |P\rangle|\mathsf{dir},x,\widehat\alpha\rangle
   \longmapsto\chi_\alpha(P_{\mathsf{dir}}(x))\,|P\rangle|\mathsf{dir},x,\widehat\alpha\rangle .
\end{equation}
Because the zero mask $\alpha=0$ acts as the identity, any tester making at most $q$ queries may be padded with $\alpha=0$ calls to make exactly $q$ queries.
\section{The Geometry of Adaptive Queries}\label{sec:q2-dual}
We first express both experiments on the same space of partial permutations. A query acts on this space independently of the law being tested. The law determines a quadratic form that evaluates the probability of the final decision.

\subsection{Partial Permutations and Moment Matrices}
A \emph{matching} $I\subseteq X\times X$ has distinct first coordinates and distinct second coordinates. Write $I\subseteq P$ when $P$ extends $I$. For a law $\lambda$ on permutations let $K_\lambda(I)=\Pr_{P\sim\lambda}[I\subseteq P]$, with value zero for conflicting pairs. In particular $K_\lambda(\varnothing)=1$. For the uniform law $*$, prescribing $k$ pairs leaves $(|X|-k)!$ completions, so $K_*(I)=(|X|-k)!/|X|!$.

For a fixed permutation put $T_P[y,x]=\ind_{\{P(x)=y\}}$. In the tuple matrix $\E_\lambda T_P^{\otimes k}$, the entry at output row $(y_j)_j$ and input column $(x_j)_j$ is $K_\lambda(\{(x_j,y_j)\}_j)$. The same $P$ acts on all coordinates. Since $T_{Q\circ P}=T_QT_P$, independent stages satisfy
\[
 \E T_{Q\circ P}^{\otimes k}=(\E T_Q^{\otimes k})(\E T_P^{\otimes k}).
\]
This factors the Feistel rounds while preserving a common table at repeated addresses within a round.

\begin{definition}[Moment matrix]\label{def:moments}
Let $\R_{\le h}$ have orthonormal basis $\ket I$ for $|I|\le h$. The moment matrix of $\lambda$ on this space is
\[
 H_{\lambda,h}[I,J]=K_\lambda(I\cup J).
\]
\end{definition}
To realize this matrix, let $\omega$ denote the private sample with probabilities $p_\lambda(\omega)$ and permutation $P_\omega$ of law $\lambda$. Define
\begin{equation}\label{eq:realize}
 u_\lambda\ket I=\sum_\omega\sqrt{p_\lambda(\omega)}\,
       \ind_{\{I\subseteq P_\omega\}}\ket\omega .
\end{equation}
Both indicators in the inner product equal one precisely on the joint event. Thus $u_\lambda^*u_\lambda=H_{\lambda,h}$ on $\R_{\le h}$. This identity still holds after an isometric change of private coordinates. For two different matchings, the squared length of $u_\lambda(\ket I+\ket J)$ is
\[
 K_\lambda(I)+K_\lambda(J)+2K_\lambda(I\cup J).
\]
The last term can be nonzero even when the two records are orthogonal in $\R_{\le h}$. This is why we must compare whole quadratic forms.

\subsection{Query Extensions and Comparison Matrices}
Write $p=(\mathsf{dir},x)$ for a query point and $s=(p,\alpha)$ for its label in the Walsh basis. For a proposed answer $y$, let $e_p(y)$ be the pair $(x,y)$ in the forward direction and $(y,x)$ in the inverse direction.

\begin{definition}[Query extension]\label{def:extension}
For $h<q$ define $L_s:\R_{\le h}\to\R_{\le h+1}$ by
\[
 L_s\ket I=\sum_{y\in X}\chi_\alpha(y)\ket{I\cup\{e_p(y)\}},
\]
with a conflicting union interpreted as the zero vector.
\end{definition}
A repeated pair leaves $I$ unchanged. On a sample extending $I$, only its true answer contributes after evaluation. On every other sample the result is zero. Writing $U_s^\lambda$ for the private phase in~\eqref{eq:oracle-phase-diag} in the chosen coordinates, we obtain
\begin{equation}\label{eq:extension-eval}
 u_\lambda L_s=U_s^\lambda u_\lambda,\qquad
 L_s^* H_{\lambda,h+1} L_s=H_{\lambda,h}.
\end{equation}
These identities also cover the zero mask used for padding.

\begin{definition}[Comparison matrices]\label{def:dual}
For laws $\mu,*$ and a specified set of labels, a comparison consists of Hermitian forms $Y_h$ on $\R_{\le h}$ such that
\begin{equation}\label{eq:dual}
 Y_q\succeq H_{\mu,q},\quad Y_q\succeq H_{*,q},\qquad
 Y_h\succeq L_s^*Y_{h+1}L_s \quad(h<q,\ \text{all permitted }s).
\end{equation}
\end{definition}
Here $A\succeq B$ means that $A-B$ is positive semidefinite. In particular, every inequality holds on arbitrary linear combinations of matchings.

\begin{lemma}[Adaptive comparison]\label{lem:dual}
Every comparison for the permitted labels satisfies
\[
 \Adv^{\mathsf{Game}}(\mu,q)\le\langle\varnothing|Y_0|\varnothing\rangle-1 .
\]
\end{lemma}
\begin{proof}
Start with the tester's unit state tensored with $\ket\varnothing$. Keep its local unitaries and replace a query by $\sum_s\ket s\bra s\otimes L_s$, with identity on the rest of the workspace. By~\eqref{eq:extension-eval}, applying $u_\lambda$ to the record at the end gives the purified computation for either law. The intermediate record vector need not have unit norm.

On a vector $\sum_s\ket s z_s$ the form after a query is
\[
 \sum_s\ip{z_s}{(\Id\otimes L_s^*Y_{h+1}L_s)z_s}
 \le\sum_s\ip{z_s}{(\Id\otimes Y_h)z_s}.
\]
Local unitaries preserve this last form. The orthogonality used here is that of the query register at this call, so labels can be recombined coherently between calls. Let $E$ be the final effect for accepting $\mu$. Then
\[
 E\otimes H_{\mu,q}+(\Id-E)\otimes H_{*,q}\preceq\Id\otimes Y_q .
\]
On the final vector the left side evaluates to $1+\Pr_\mu[1]-\Pr_*[1]$. The right side is bounded by the initial value. Exchanging $E$ and $\Id-E$ gives the other sign.
\end{proof}

\subsection{A Comparison with an Auxiliary Observable}\label{sec:weighted}
The ideal realization of all records of size at most $h$ spans $\K_{\le h}=u_*(\R_{\le h})$. An encoding $S$ sends $\K_{\le q}$ to the real private space and maps the ideal prior to the real prior. We will bound its squared norm by $1+\delta$. Write $U_s=U_s^\mu$ and denote the phase for the uniform law by $U_s^{\rm id}$. On a record vector $c$ the residual $u_\mu c-Su_*c$ changes under $L_s$ to
\begin{equation}\label{eq:residual}
 U_s(u_\mu c-Su_*c)+(U_sS-SU_s^{\rm id})u_*c .
\end{equation}

In six rounds we can bound the second term by a multiple of $\norm{u_*c}$. In five rounds we also need the size of a diagonal observable on matching records, counting repeated output rows. We allow a linear map $B$ on ideal vectors to report this extra information in an auxiliary Hilbert space. Its value on the prior is zero. The next theorem accounts for its growth and for the residual in a single comparison.

For $0\le h<q$, let $a_h>0$ bound the direct query error per unit ideal norm and $g_h>0$ bound the increase of the observable norm per unit ideal norm. The coefficient $\kappa\ge0$ measures the additional query error per unit of $\norm{B\psi}$. We accumulate these bounds as follows.
\begin{equation}\label{eq:costs}
 r_h=\sum_{j<h}g_j,\qquad
 t_h=\sum_{j<h}(a_j+\kappa r_j),\qquad T=t_q.
\end{equation}
The term $g_j$ first affects the residual at call $j+2$. Thus
$T=\sum_{j<q}(a_j+(q-1-j)\kappa g_j)$.

\begin{theorem}[Weighted comparison]\label{thm:common-walk}
Suppose $\norm S^2\le1+\delta$ with $\delta\ge0$, $Su_*\ket\varnothing=u_\mu\ket\varnothing$ and $Bu_*\ket\varnothing=0$. Suppose for every permitted $s$, $0\le h<q$ and $\psi\in\K_{\le h}$,
\begin{align}
 \norm{(U_s S-SU_s^{\rm id})\psi}
    &\le a_h\norm\psi+\kappa\norm{B\psi},\label{eq:res-cost}\\
 \norm{BU_s^{\rm id}\psi}
    &\le\norm{B\psi}+g_h\norm\psi .\label{eq:obs-cost}
\end{align}
Then $\Adv^{\mathsf{Game}}(\mu,q)\le\delta+2T$.
\end{theorem}
\begin{proof}
For $q=0$ the laws give identical observations. Otherwise, on $\R_{\le h}$ set
\[
 A(c)=\norm{u_*c}^2,\quad
 D_h(c)=\frac{\norm{u_\mu c-Su_*c}^2}{t_h},\quad
 Z_h(c)=\frac{\norm{Bu_*c}^2}{r_h}.
\]
Use $D_0=Z_0=0$ since both numerators vanish at level zero. Weighted Cauchy--Schwarz gives $(\sum_i x_i)^2/(\sum_i w_i)\le\sum_i x_i^2/w_i$ for positive weights. Apply it to~\eqref{eq:residual} with weights $t_h,a_h,\kappa r_h$, omitting zero terms, and to~\eqref{eq:obs-cost} with weights $r_h,g_h$. Since both phases are unitary,
\begin{align*}
 D_{h+1}(L_s c)&\le D_h(c)+a_h A(c)+\kappa Z_h(c),\\
 Z_{h+1}(L_s c)&\le Z_h(c)+g_h A(c).
\end{align*}
Each remaining query can charge $\kappa Z_h$ once. Accordingly set
\[
 b_h=\sum_{h\le j<q}\big(a_j+(q-1-j)\kappa g_j\big)
\]
and define the quadratic form
\begin{equation}\label{eq:constructed-dual}
 \ip c{Y_h c}=D_h(c)+(q-h)\kappa Z_h(c)
       +(1+\delta+b_h)A(c)+T\norm{u_\mu c}^2 .
\end{equation}
Substitution gives the query inequality in~\eqref{eq:dual}, since $b_h-b_{h+1}=a_h+(q-h-1)\kappa g_h$ and both realization lengths are invariant by~\eqref{eq:extension-eval}.

At level $q$ the ideal bound is immediate. For the real law, split $u_\mu c$ into its residual and $Su_*c$. The same inequality with weights $T,1$ gives
\[
 \norm{u_\mu c}^2\le (1+T)\big(D_q(c)+(1+\delta)A(c)\big).
\]
Since $1/(1+T)+T\ge1$, the last term of~\eqref{eq:constructed-dual} supplies the remaining weight. Finally $b_0=T$ and both prior lengths are one, giving $1+\delta+2T$ at the empty matching. Apply Lemma~\ref{lem:dual}.
\end{proof}
When $B=0$ and $\kappa=0$ we can omit $Z_h$ altogether. In both cases $\delta$ enters only at the terminal comparison, even if $S$ is not an isometry.
\section{From Partial Permutations to Feistel Paths}\label{sec:openings}
We construct $S$ in two steps. First we express the ideal realization in orthogonal matching coordinates. Then we encode each matching as a superposition of partial Feistel tables. The same coordinates will serve both round counts.

\subsection{Harmonic Matching Coordinates}\label{sec:queries}
Let $\ket{[I]}$ denote the normalized uniform sum over permutations extending $I$. Thus $u_*\ket I=\sqrt{K_*(I)}\ket{[I]}$. A point $p$ is \emph{recorded} if its specified endpoint occurs in $I$, and \emph{missing} otherwise. At a missing point, write $Y_{p,I}$ for the unused partners and $I_y=I\cup\{e_p(y)\}$. These are the children of the parent $I$. Every extension of $I$ contains one child, so
\[
 \ket{[I]}=(2^{2n}-|I|)^{-1/2}\sum_{y\in Y_{p,I}}\ket{[I_y]}.
\]
A uniform sum of children repeats information already present at the parent. The orthogonal complement of that sum captures the new information.

\begin{definition}[Harmonic arrays]\label{def:harmonic}
The space $\Z_{\le h}\subseteq\R_{\le h}$ consists of the arrays satisfying
\begin{equation}\label{eq:six-zero-sum}
 \sum_{y\in Y_{p,I}}c_{I_y}=0
 \qquad\text{for every parent $I$ of size below $h$ and every missing $p$}.
\end{equation}
Both directions are used in this definition.
\end{definition}
For size one, the constraints set all row and column sums to zero. For example, the array with entries $1,-1,-1,1$ on a two-by-two rectangle and zero elsewhere is harmonic. Its diagonal sum can still be two. We will need the full sum over partners before restricting a coefficient to a subset.

On the space of all matching records, let $C_p$ exchange each missing $\ket I$ with the unit vector
\[
 g_{p,I}=(2^{2n}-|I|)^{-1/2}\sum_{y\in Y_{p,I}}\ket{I_y}
\]
and fix the orthogonal complement in this family~\cite{carolan}. The families are disjoint since deleting the edge at $p$ recovers the parent. Thus $C_p$ is a unitary involution. Write $P_p^{\rm rec}$ for the projection onto records containing $p$, $c^\Rec=P_p^{\rm rec}c$ and $c^\Mis=c-c^\Rec$. For $c\in\Z_{\le h}$, the recorded coefficients have zero mean in each family. Hence
\begin{equation}\label{eq:ideal-matching-open}
 C_pc=c^\Rec+\sum_{I:\,p\ {\rm missing}} c_I g_{p,I}.
\end{equation}
Define $C_p^{\rm flat}$ on all basis records by keeping the records at $p$ and mapping missing $\ket I$ to $2^{-n}\sum_{y\in Y_{p,I}}\ket{I_y}$. This replaces $g_{p,I}$ in~\eqref{eq:ideal-matching-open} by $\sqrt{1-|I|/2^{2n}}\,g_{p,I}$. Using orthogonality and $1-\sqrt{1-x}\le x$ on $[0,1]$ gives
\begin{equation}\label{eq:matching-flat-partner}
 \norm{(C_p-C_p^{\rm flat})c}\le h2^{-2n}\norm c
 \qquad(c\in\Z_{\le h}).
\end{equation}

Let $\Lambda_s$ multiply each recorded matching by the sign of its partner at $p$ and act as the identity on missing records. In these coordinates $C_p\Lambda_s C_p$ approximates the ideal phase. We use the following form of Kim's comparison. Write $\Pi_{\le h}^{\rm perm}$ for the orthogonal projection onto $\K_{\le h}$.
\begin{theorem}[Permutation coordinates {\cite[Sections 3.2--3.4, Lemmas 1--2 and Eq.~(3.11)]{kim-compression}}]\label{thm:perm-isometry}
There is a single isometry $J$ from the private uniform permutation space into the matching space with $J\ket{[\varnothing]}=\ket\varnothing$ and $J\K_{\le h}\subseteq\Z_{\le h}$ in the range $h+1\le 2^{2n}/4$. In either direction,
\begin{equation}\label{eq:kim-phase-bound}
 \norm{(\Lambda_s C_pJ-C_pJU_s^{\rm id})\Pi_{\le h}^{\rm perm}}
 \le 4\,2^{-n}\qquad (h+1\le 2^{2n}/4).
\end{equation}
\end{theorem}
Kim's embedding $W_N$ is our $J$ with $N=|X|=2^{2n}$. The vanishing sums in his Lemma~2 give~\eqref{eq:six-zero-sum} in both directions by inversion. Restricting his Eq.~(3.11) to the Walsh label $s$ and multiplying on the left by $C_p$ gives~\eqref{eq:kim-phase-bound}, since $4/\sqrt{|X|}=4\,2^{-n}$. The isometry corrects the overlaps between distinct completion vectors. Simply replacing each $\ket{[I]}$ by $\ket I$ would violate the parent identity above.

\subsection{Paths and Their Weights}\label{sec:incidence}
Write $f=F_1$, $g=F_r$ and $T_j=F_{j+1}$ for the inner tables, $1\le j\le r-2$. We call $f,g$ the outer masks. Fix them for the moment. A path specifies the successive addresses between two endpoints and the required table entries given by~\eqref{eq:feistel-normal-recurrence}. A path list $\gamma$ selects one path per edge of a matching $I$. It is consistent when all visits to a cell prescribe the same value. The \emph{owners} of a cell are the paths using it. Write $\mathcal T(\gamma)$ for the union of the prescriptions.

If $\gamma$ occupies $m$ distinct inner cells, its probability is $2^{-nm}$. Different lists for the same $I$ are disjoint events because full tables determine a unique path for each input. Consequently, for $k=|I|$,
\begin{equation}\label{eq:moment-path}
 \begin{aligned}
 K_{\mu_r}(I)&=\E_{f,g}\sum_{\gamma\text{ consistent over }I}2^{-nm(\gamma)},\\
 w(k,m)&=\sqrt{2^{-nm}/2^{-2nk}}=2^{n(k-m/2)} .
 \end{aligned}
\end{equation}
The denominator uses $k$ flat partners. If the new path contributes $d$ fresh cells, then
\begin{equation}\label{eq:feistel-first-contact-match}
 \underbrace{w(k,m)\,2^{-nd/2}}_{\text{encode, then read}}
 =\underbrace{2^{-n}w(k+1,m+d)}_{\text{append, then encode}} .
\end{equation}
This holds even for a reused entry. For a single pair in five rounds there are $2^n$ paths of weight $2^{-n/2}$, and in six rounds $2^{2n}$ paths of weight $2^{-n}$. In both cases the squares sum to one.

At fixed masks the raw incidence matrix $\mathcal I$ has a column per matching and a row per partial table $R$. On a coefficient array $c$ it acts by
\begin{equation}\label{eq:incidence-sum}
 (\mathcal I c)_R=\sum_I c_I\!
     \sum_{\gamma\text{ over } I:\,\mathcal T(\gamma)=R} w(|I|,m(\gamma)).
\end{equation}
The probability formula~\eqref{eq:moment-path} controls separate columns. Once two matchings contribute to a row, the cross term depends on their relative phase. We modify this matrix to obtain the encoding $W$.

\subsection{Reading and Marking a Path}
Store $f,g$ in numerical form, coherently and uniformly. Every map $T$ indexed by these masks appends them in orthogonal coordinates with amplitudes $\sqrt{\Pr[f,g]}$. Thus for a fixed source $c$,
\begin{equation}\label{eq:private-average}
 \norm{Tc}^2=\E_{f,g}\norm{T_{f,g}c}^2 .
\end{equation}
All paths use the same $f,g$. A coefficient formed after applying $T_{f,g}$ can already depend on both functions.

For each inner cell, adjoin a blank $\ket\bot$ orthogonal to the numerical word space. Put $P^+=\ket+\bra+$ and $P^\perp=\Id-P^+$ on that space. Following Zhandry~\cite{zhandry-record}, exchange $\ket\bot$ and $\ket+$ by the unitary involution $H$ fixing their orthogonal complement. Then
\begin{equation}\label{eq:one-cell}
 H\ket\bot=\ket+,\quad H\ket+=\ket\bot,\quad
 H\ket y=P^\perp\ket y+2^{-n/2}\ket\bot .
\end{equation}
Apply $H$ at every inner cell to represent the full tables, taking the prior to all blanks. To open $p$, the unitary $D_p$ applies $H$ at the visited cells in query order. Each numerical result specifies the next address. Treat a blank control as zero to define the operator on the whole space. Each read is unitary since its controls are in earlier tables in this order. On a represented full table, $H^2=\Id$ restores every visited word. With $A_s$ the diagonal phase of the resulting answer, $U_s=D_p^* A_s D_p$ therefore implements the real query.

On a numerical word supplied by a path list, the same read changes the mean component. A small set of possible words suffices to bound this change.
\begin{lemma}[Erasure of a stored word]\label{lem:erase}
If for each fixed row $R$ of the remaining registers a numerical vector $v$ has at most $m$ possible words, then
$\norm{(H-\Id)v}^2\le 2m\,2^{-n}\norm v^2$.
\end{lemma}
\begin{proof}
For $v_R=\sum_y\ket y c_{R,y}$, equation~\eqref{eq:one-cell} gives
\[
 (H-\Id)v_R=(\ket\bot-\ket+)2^{-n/2}\sum_y c_{R,y}.
\]
The vector in parentheses has squared norm two. Apply Cauchy--Schwarz to the sum of at most $m$ terms and add the squares over $R$.
\end{proof}
For successive physical reads $D_1,\dots,D_l$ and proposed intermediate vectors $v_0,\ldots,v_l$, cancellation of adjacent terms gives
\begin{equation}\label{eq:six-telescope}
 D_l\cdots D_1v_0-v_l
 =\sum_{j=1}^l D_l\cdots D_{j+1}(D_jv_{j-1}-v_j).
\end{equation}
The factors after each local difference are unitary, so we may estimate the difference on its own prefix.

\subsection{Opening Error and Query Error}
The closed map $W$ encodes records independently of $p$. The marked map $W^p$ vanishes on absence and keeps the answer to $p$ readable on every surviving record. We require $A_s W^p=W^p\Lambda_s$. The two routes to an opened table are
\[
\begin{tikzpicture}[>=stealth,baseline=(a.base)]
 \node (a) at (0,0) {matching $c$};
 \node (b) at (6,0) {exposed $C_pc$};
 \node (d) at (0,-1.45) {partial tables $Wc$};
 \node (e) at (6,-1.45) {opened tables};
 \draw[->] (a)--node[above]{$C_p$}(b);
 \draw[->] (a)--node[left]{$W$}(d);
 \draw[->] (d)--node[below]{$D_p$}(e);
 \draw[->] (b)--node[right]{$W^p$}(e);
\end{tikzpicture}
\]
Their difference is the opening error
\begin{equation}\label{eq:defect}
 \mathcal E_p=D_p W-W^p C_p .
\end{equation}
\begin{lemma}[Query error from an opening]\label{lem:open}
Suppose $q+1\le 2^{2n}/4$, $S=WJ$, $A_sW^p=W^p\Lambda_s$ and $\norm{W^p|_{\R_{\le q+1}}}\le L$. For $h<q$ and $\psi\in\K_{\le h}$,
\begin{equation}\label{eq:open}
 \norm{(U_s S-SU_s^{\rm id})\psi}
 \le \norm{\mathcal E_p J\psi}
    +\norm{\mathcal E_p JU_s^{\rm id}\psi}+4L2^{-n}\norm\psi .
\end{equation}
\end{lemma}
\begin{proof}
Insert $D_pW=\mathcal E_p+W^p C_p$ on both sides of the phase. This gives
\[
 D_p(U_s S-SU_s^{\rm id})=
 A_s\mathcal E_p J-\mathcal E_p JU_s^{\rm id}
 +W^p(\Lambda_s C_pJ-C_pJU_s^{\rm id}).
\]
Equation~\eqref{eq:extension-eval} takes the ideal vector to degree at most $h+1$, and exposure adds at most one further edge. Apply~\eqref{eq:kim-phase-bound} and unitarity of $D_p,A_s$.
\end{proof}
We write $\lesssim$ for an inequality up to an absolute constant. For each network we now bound $\norm W^2-1$, $\norm{W^p}$ and $\mathcal E_p$ on the required subspaces, then apply Theorem~\ref{thm:common-walk}.
\section{Five-Round Security with Forward Queries}\label{sec:five}
The three inner tables leave one free word on each path. We first describe the resulting ambiguity and the subspaces used to resolve it. We then apply the weighted comparison to the resulting opening estimate.

\subsection{Competing Assignments of Paths}\label{sec:five-geometry}
For $x=(t,\ell)$, $y=(b,z)$,
\begin{equation}\label{eq:five-again}
 \begin{gathered}
 a=\ell+f(t),\quad v=z+g(b),\quad d=a+v,\\
 T_1(a)=t+u,\quad T_2(u)=d,\quad T_3(v)=u+b .
 \end{gathered}
\end{equation}
Fix the outer functions. Before choosing $u$, every path has three labels $a,d,v$. Two are addresses and the third is a value. A \emph{cover} assigns the labels to paths subject to $a+d=v$ on each path. The source matching gives one such assignment. The collection of assignments over which we average is specified by the visible wires, which can lose some of the source multiplicities. The assignment can be ambiguous even when all three lists are simple, meaning that no label repeats within a list.

\paragraph{An example with no contacts.}
Write $0,1,2,3$ for two-bit words and let $A=\{0,1,2\}$, $\Dcal=\{0,1,2\}$ and $\Vcal=\{1,2,3\}$ be the first addresses, middle values and terminal addresses. There are two covers.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset in {0,6.2}{
\begin{scope}[shift={(\offset,0)}]
\foreach \pos/\coordname in {0/a,2/d,4/v}{\node[lab] at (\pos,1.53) {$\coordname$};}
\end{scope}}
\draw[wire] (0,.9)--(2,0)--(4,.9) (0,0)--(2,-.9)--(4,-.9) (0,-.9)--(2,.9)--(4,0);
\begin{scope}[shift={(6.2,0)}]
\draw[draw=teal,thick] (0,.9)--(2,-.9)--(4,0) (0,0)--(2,.9)--(4,.9) (0,-.9)--(2,0)--(4,-.9);
\end{scope}
\foreach \offset in {0,6.2}{
\begin{scope}[shift={(\offset,0)}]
\foreach \u/\y/\w in {0/.9/1,1/0/2,2/-.9/3}{
 \node[box,minimum height=6mm] at (0,\y) {$\u$};
 \node[green,minimum height=6mm] at (2,\y) {$\u$};
 \node[box,minimum height=6mm] at (4,\y) {$\w$};}
\end{scope}}
\end{tikzpicture}
\end{center}
Here are actual tables realizing both covers. Take $f=g=0$. On the indicated sets put
\[
 T_1(a)=0\ (a\in A),\qquad T_2(d)=d\ (d\in\Dcal),\qquad T_3(v)=0\ (v\in\Vcal).
\]
For each triple $(a,d,v)$ the middle address is $u=d$. The external edge is $(d,a)\mapsto(d,v)$. Read the middle column of each diagram in order of the first addresses. On the left it gives $(1,2,0)$ and on the right $(2,0,1)$. Thus at $a=0$ the two matchings use, respectively,
\[
              (1,0)\mapsto(1,1),\qquad (2,0)\mapsto(2,2).
\]
These are different inputs. The permutation answers each input uniquely. The ambiguity is which three edges produced this one row $R$ of partial tables.

\paragraph{Interference in one row.}
Call the matchings $I_{\rm L},I_{\rm R}$. For each of them, $T_1$ fixes all middle addresses, so exactly one path list gives $R$. Each matching has three edges and prescribes nine cells. Hence both entries of $\mathcal I$ equal $4^{3-9/2}=1/8$. On $c_\pm=(\ket{I_{\rm L}}\pm\ket{I_{\rm R}})/\sqrt2$, equation~\eqref{eq:incidence-sum} gives
\[
              |(\mathcal I c_\pm)_R|^2
               =\left|\frac{1\pm1}{8\sqrt2}\right|^2
               =\begin{cases}1/32 &\text{for }c_+,\\ 0 &\text{for }c_-.\end{cases}
\]
These test vectors illustrate interference in the raw map. Equation~\eqref{eq:dual} tests arbitrary vectors of this kind.

Each cover lets some table words vary together. We will characterize its possible amplitudes by these simultaneous shifts. This will tell us exactly which coefficients to average.

\subsection{Difference coordinates on a tree}
Call a triple $(a,d,v)$ an \emph{arm}. Give an isolated arm three word registers, or wires,
\[
        s_a=T_1(a),\qquad u_d=\text{address storing }d,\qquad c_v=T_3(v).
\]
The center wire holds an address, the others hold values. Here $c_v$ is a terminal word, while $c_I$ is a matching coefficient. Differences along the chain $s_a$--$u_d$--$c_v$ recover $t=s_a+u_d$ and $b=u_d+c_v$, hence also $\ell=a+f(t)$ and $z=v+g(b)$.

Conversely, given $t,b$, the choice of $u$ fixes all three words. With weight $w(1,3)$ we get

\begin{equation}\label{eq:one-tree}
           \ket{t,b}\longmapsto
             \frac1{2^{n/2}}\sum_{u\in V}\ket{t+u,u,b+u}.
\end{equation}
The $2^n$ terms have total squared weight one. Distinct pairs $(t,b)$ have disjoint supports, so the map is isometric. A common shift by $\delta$ simply reindexes the sum by $u+\delta$.

\paragraph{Translation-invariant frequencies.}
Use the Walsh basis of Section~\ref{sec:walsh} on each wire. The common shift multiplies a product of three Walsh vectors by $\chi_{\lambda_s+\lambda_u+\lambda_c}(\delta)$. Its average over $\delta$ is one if the frequencies sum to zero, and zero otherwise.

\begin{lemma}[Translation subspaces]\label{lem:tree}
Put a word at each vertex of a forest and the difference of its endpoints on each edge. Sending an edge-label list to the uniform unit vector on its vertex assignments is an isometry. Its range consists of vectors invariant under simultaneous translation on each component. In a Walsh sector, meaning a fixed tuple of wire frequencies, the range projector tests
\begin{equation}\label{eq:balance}
                 \sum_{w\text{ in the component}}\lambda_w=0
                         \qquad\text{on every component}.
\end{equation}
All such projectors on the same wires commute.
\end{lemma}
\begin{proof}
One root value per tree determines every other word. The assignments for a difference list form a single orbit of root shifts, disjoint from other such orbits. Their normalized sums span the invariant vectors. The character calculation above gives \eqref{eq:balance}, diagonal in the same basis for every forest.
\end{proof}

Glue two arms at their shared wire. Each $s$--$u$ edge carries $t$ and each $u$--$c$ edge carries $b$. Subscripts here distinguish the two arms.

\begin{center}
\begin{tikzpicture}[x=.84cm,y=1cm,cell/.style={circle,fill=wash,draw=rulegray,inner sep=2.1pt,minimum size=6mm},share/.style={cell,draw=teal,fill=tint,text=teal}]
\foreach \off/\kind/\captionname in {0/1/first,5/2/middle,10/3/terminal}{
\begin{scope}[shift={(\off,0)}]
\ifnum\kind=1
 \node[share] (s) at (0,0) {$s$};
 \foreach \i/\y in {1/.6,2/-.6}{\node[cell] (u) at (1.45,\y) {$u_{\i}$};
 \node[cell] (c) at (2.9,\y) {$c_{\i}$};\draw[wire] (s)--(u)--(c);}
\fi
\ifnum\kind=2
 \node[share] (u) at (1.45,0) {$u$};
 \foreach \i/\y in {1/.6,2/-.6}{\node[cell] (s) at (0,\y) {$s_{\i}$};
 \node[cell] (c) at (2.9,\y) {$c_{\i}$};\draw[wire] (s)--(u)--(c);}
\fi
\ifnum\kind=3
 \node[share] (c) at (2.9,0) {$c$};
 \foreach \i/\y in {1/.6,2/-.6}{\node[cell] (s) at (0,\y) {$s_{\i}$};
 \node[cell] (u) at (1.45,\y) {$u_{\i}$};\draw[wire] (s)--(u)--(c);}
\fi
\node[lab] at (1.45,-1.34) {shared \captionname\ cell};
\end{scope}}
\end{tikzpicture}
\end{center}
Each component is still a tree. With $k$ arms and $j$ components we have $2k$ edges, $2k+j$ vertices and $j$ free shifts. When every wire describes a distinct cell, this gives exactly the incidence weight $2^{-nj/2}=w(k,2k+j)$.

\subsection{Averages over compatible covers}
Suppose a direction belongs to two cover subspaces. Describing a single vector in both copies duplicates its coefficient in this direction. The adjoint adds the copies, giving twice the coefficient. We need a map that recovers one copy. In a direction belonging to only one subspace we must leave its coefficient unchanged.

Let $P_1,\ldots,P_m$ be commuting orthogonal projections on a finite-dimensional space $\HH$. Define
\[
     \mathcal L z=(P_1z,\ldots,P_mz),\qquad G=\mathcal L^*\mathcal L=\sum_i P_i .
\]
Here $G^\dagger$ inverts $G$ on its range and vanishes on its kernel.
\begin{lemma}[Averaging compatible descriptions]\label{lem:inverse}
On the span of the ranges of the $P_i$, the map $G^\dagger\mathcal L^*$ recovers $z$ from $\mathcal L z$. On a simultaneous eigenspace with active index set $S=\{i:P_i=1\}$ and $r=|S|>0$, it acts by
\begin{equation}\label{eq:average}
        (z_1,\ldots,z_m)\longmapsto\frac1r\sum_{i\in S}z_i .
\end{equation}
The squared operator norm there is $1/r$. On a space with no active index the map vanishes.
\end{lemma}
\begin{proof}
Commuting projections have a common orthonormal eigenbasis. In one such direction $\mathcal L$ copies a coefficient into exactly $r$ positions. The adjoint adds those positions and $G$ multiplies by $r$. The row with $r$ entries $1/r$ has squared norm $1/r$.
\end{proof}

For each possible cover $\pi$ use a separate copy of the difference space. Lift the coefficients in that copy to a wire vector $z_\pi$ by \lem{lem:tree}. Let $P_\pi$ denote the translation projector with any additional frequency tests specified below. Call $\pi$ \emph{active} at $\lambda$ when $P_\pi(\lambda)=1$. Use \lem{lem:inverse} on the tuple $(z_\pi)_\pi$, writing $\mathsf{Avg}=(\mathcal L^*\mathcal L)^\dagger\mathcal L^*$. It gives
\begin{equation}\label{eq:join}
  \widehat{\mathsf{Avg} z}(\lambda)=
  \frac{1}{r(\lambda)}\sum_{\pi:\ P_\pi(\lambda)=1}\widehat z_\pi(\lambda),
    \qquad r(\lambda)=\sum_\pi P_\pi(\lambda).
\end{equation}
We take the value zero when $r=0$. The squared row norm is at most one.

The index set in~\eqref{eq:join} depends on the wires and the frequency. A cover with zero source coefficient still enters $r(\lambda)$ if it passes the tests. For instance, a source uses each first address at most twice, whereas a competing cover may attach more arms at one first wire if their frequency contributions are linearly independent. In a first-address block, independence on a singleton requires a nonzero first frequency. For a hidden terminal, the two possible orientations of the same four wires contribute to one index. Appendix~\ref{sec:five-blocks} specifies the tests and Lemma~\ref{lem:sector-normalization} gives the resulting norm.

\begin{example}[Two Walsh sectors]\label{ex:two-sectors}
In the two covers of Section~\ref{sec:five-geometry}, order the first and center wires by $0,1,2$ and give each terminal wire frequency zero. Balance in~\eqref{eq:balance} requires equal frequencies at the first and center wires of each arm. If both triples of frequencies are $(1,1,1)$, both covers are active and~\eqref{eq:join} gives $(z_{\rm L}+z_{\rm R})/2$. If the triples are $(1,2,3)$ and $(3,1,2)$, only the left cover pairs equal frequencies, giving $z_{\rm L}$. In particular, the same coefficient pair $(z,0)$ gives $z/2$ in the first sector and $z$ in the second.
\end{example}

\subsection{An Opening Estimate with Repeated Output Rows}
There is one further dependence between paths. Outputs $(b,z)$ and $(b,z')$ use the same outer value $g(b)$. Thus a collision estimate that charges an independent mask for each output can fail. We count the number of outputs for which that mask is already present.

\begin{definition}[Output-row surplus]\label{def:surplus}
For a matching $I$ with outputs $(b_i,z_i)$ and multiplicities $m_b=|\{i:b_i=b\}|$, the diagonal observable $\Rep$ acts by $\Rep\ket I=\Rep(I)\ket I$, where
\begin{equation}\label{eq:surplus}
 \Rep(I)=\sum_b(m_b-1)_+=|I|-|\{b_i\}| .
\end{equation}
\end{definition}
For example, first words $1,1,3,3,3$ give surplus $1+2=3$. We use this observable on every record before imposing any restrictions on its paths.

The closed encoding $W_5$ uses~\eqref{eq:join} on each collection of wires. It keeps disjoint pairs sharing a first address and allows a single repeated middle value or a single repeated terminal address in separate cases. A repeated middle value can occur at two addresses or at one shared address. At a shared terminal we keep both the centered word and its mean, representing the mean by a blank as in~\eqref{eq:one-cell}. For each case we assign the differences, lift them to wire vectors, average in the Walsh basis and return to numerical coordinates. Only then do we project onto distinct addresses for distinct centers and write the table entries. Appendix~\ref{app:five-geometry} specifies these maps. To form $W_5^p$, delete the edge at the marked input, encode the parent and insert the prescribed answer by~\eqref{eq:feistel-first-contact-match}. Appendix~\ref{sec:five-mark} specifies the insertion for each type of contact.

\begin{proposition}[Five-round encoding estimates]\label{prop:five-summary}
If $q+3\le2^{2n/5}/4$, the maps $W_5,W_5^p$ send the empty matching to the real prior and zero, respectively. For every forward label $s=(p,\alpha)$,
\[
 \norm{W_5|_{\R_{\le q}}}^2\le1+O(q^2/2^n),\quad
 \norm{W_5^p|_{\R_{\le q+1}}}\lesssim 1,\quad A_sW_5^p=W_5^p\Lambda_s .
\]
For $0\le h\le q$ and $c\in\Z_{\le h}$,
\begin{equation}\label{eq:five-defect}
 \norm{(D_pW_5-W_5^p C_p)c}^2
 \lesssim\left(2^{-n}+\frac{(h+3)^3}{2^{2n}}\right)\norm c^2+
       2^{-n}\norm{\Rep c}^2 .
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:five-static} bounds $W_5$ by using orthogonality between the different types of tables and contractivity of the averaging rows. Lemma~\ref{lem:marked5} bounds the marked map by recovering the parent tables from the inserted path. The marked map is zero on absence by construction.

For the opening, a recorded input selects a particular middle address $u_d$ by the equation $s_a+u_d=t$. If a competing component translates $s_a$ without translating $u_d$, only the zero translation preserves this equation. Thus its invariant projection has norm at most $2^{-n/2}$ on that subspace, as shown in~\eqref{eq:overlap}. A shared terminal can move both wires together. Appendix~\ref{sec:five-terminal} bounds this case, retaining the dependence on $\Rep$. For a missing input, a previous tie can involve two old slots while the next contact involves a third. Equation~\eqref{eq:cubic} gives the corresponding cubic term. Lemmas~\ref{lem:recorded5} and~\ref{lem:missing5} establish the two estimates, and Proposition~\ref{prop:five} combines them across all degrees to give~\eqref{eq:five-defect}.
\end{proof}

For a squared opening contribution of order $(h+3)^\ell/2^{nd}$, the norm sum for $q\ge1$ satisfies
\begin{equation}\label{eq:scale}
 \sum_{h=0}^q\sqrt{(h+3)^\ell/2^{nd}}
 \lesssim q^{1+\ell/2}2^{-nd/2}
 \quad\text{for fixed $\ell,d\ge0$}.
\end{equation}
Indeed $q+3\le4q$. The cases $(\ell,d)=(3,2)$ and $(8,4)$ give the same query scale $2^{2n/5}$. This calculation applies only after controlling the sums of amplitudes in each row.

\subsection{Growth of the Output-Row Surplus}\label{sec:surplus}
Using $\norm{\Rep|_{\R_{\le h}}}\le h$ in~\eqref{eq:five-defect} would be too costly. Instead take $B=\Rep J$ in Theorem~\ref{thm:common-walk}. We need a bound on the change of its norm under one query.

\begin{lemma}[Forward growth]\label{lem:surplus}
For $h+1\le 2^{n/2}$ and $h+2\le 2^{2n}/4$, every forward label $s$ and $\psi\in\K_{\le h}$ satisfy
\begin{equation}\label{eq:surplus-growth}
 \norm{\Rep JU_s^{\rm id}\psi}\le \norm{\Rep J\psi}
      +C\sqrt{h+1}\,2^{-n/2}\norm\psi
\end{equation}
for an absolute constant $C$.
\end{lemma}
\begin{proof}
On a family consisting of a missing parent $I$ of size $k\le h$ and its children, let $P$ project onto the children whose answer uses an old output row. On this family $\Rep=\Rep(I)\Id+P$. Since each old row has at most $2^n$ available outputs, the uniform child vector satisfies
\[
 p_I=\norm{P g_{p,I}}^2\le\frac{k\,2^n}{2^{2n}-k}.
\]
Put $w=\ket I-g_{p,I}$, $v=Pw$ and $u=w-v$. The swap is $C_p=\Id-ww^*$ on the family. As $u\perp v$ and $\norm w^2=2$,
\[
 [\Rep,C_p]=uv^*-vu^*,\qquad
 \norm{[\Rep,C_p]}=\norm u\,\norm v=\sqrt{p_I(2-p_I)} .
\]
The equality follows by applying the commutator to the two normalized vectors. If $v=0$ it vanishes. The phase $\Lambda_s$ commutes with $\Rep$, so expanding the commutator of $\widetilde U_s=C_p\Lambda_s C_p$ costs at most twice this bound. Each family meeting $\R_{\le h}$ has a parent of size at most $h$, and the whole operation stays within that family. Hence
\[
 \norm{[\Rep,\widetilde U_s]|_{\R_{\le h}}}\lesssim
       \sqrt{h+1}\,2^{-n/2}.
\]
Multiplying~\eqref{eq:kim-phase-bound} by $C_p$ bounds $JU_s^{\rm id}-\widetilde U_s J$ by $4\,2^{-n}$ on $\K_{\le h}$. In the range of the lemma the two terms have degree at most $h+1$ in matching coordinates. Thus
\begin{align*}
 \norm{\Rep JU_s^{\rm id}\psi-\widetilde U_s\Rep J\psi}
 &\le\norm{[\Rep,\widetilde U_s]J\psi}
        +4(h+1)2^{-n}\norm\psi\\
 &\lesssim\sqrt{h+1}\,2^{-n/2}\norm\psi .
\end{align*}
Use unitarity of $\widetilde U_s$ to conclude.
\end{proof}

The direction restriction enters in $p_I$. If $I$ contains an output $(b,z)$, an inverse query at an unused $(b,z')$ forces the new output row to be $b$ for every possible partner. In that family $p_I=1$.

\begin{proof}[of Theorem~\ref{thm:five-forward}]
Suppose $q\ge1$ and $q+3\le2^{2n/5}/4$. The degree conditions above hold through $q+1$. Take $S=W_5J$ and $B=\Rep J$. The prior has zero surplus. Proposition~\ref{prop:five-summary} gives $\delta=O(q^2/2^n)$ and $L=O(1)$ in Lemma~\ref{lem:open}. Apply~\eqref{eq:five-defect} first to $J\psi$ and then to $JU_s^{\rm id}\psi$. The extra term in the second application from~\eqref{eq:surplus-growth} is $O(\sqrt{h+1}\,2^{-n})\norm\psi$. Taking square roots in~\eqref{eq:five-defect} and adding as in~\eqref{eq:open} gives~\eqref{eq:res-cost} and~\eqref{eq:obs-cost} with
\[
 a_h=C\big(2^{-n/2}+(h+4)^{3/2}2^{-n}\big),\quad
 \kappa=C2^{-n/2},\quad g_h=C\sqrt{h+1}\,2^{-n/2}
\]
for a sufficiently large absolute $C$. Consequently $r_h\le Ch^{3/2}2^{-n/2}$, and
\[
 T=\sum_{h<q}(a_h+\kappa r_h)
    \lesssim q2^{-n/2}+q^{5/2}2^{-n}.
\]
By Theorem~\ref{thm:common-walk} the advantage is at most $\delta+2T$, giving~\eqref{eq:main5} since $q\le 2^{n/2}$. For $q=0$ it vanishes. Outside the stated range with $q\ge1$, $4q\ge q+3>2^{2n/5}/4$, so $q^{5/2}/2^n$ is bounded below by an absolute positive constant. The trivial upper bound one suffices.
\end{proof}
\section{Six-Round Security via First-Contact Encodings}\label{app:feistel-six-cca}\label{sec:feistel-six-cca}\label{sec:six-encoding}\label{sec:feistel-six-encoding}\label{app:six-opening}
We now construct the four-round inner core and first-contact admission rules, build the closed and marked encodings $(W_6,W_6^p)$, establish their static-norm and path-opening bounds (Propositions~\ref{prop:six-encoder-norm} and~\ref{lem:six-open}), and prove Theorem~\ref{thm:six-birthday} and Corollary~\ref{cor:longer}.

\subsection{Four-Round Core and First-Contact Weights}
Fix the outer round functions $f=F_1$ and $g=F_6$. Any plaintext $(t,\ell)$ and ciphertext $(r',z)$ fix the end addresses $a=\ell+f(t)$ and $b=r'+g(z)$, after which choosing two free middle words $(u,v)\in V^2$ prescribes four entries of the inner tables $T_i=F_{i+1}$ (Figure~\ref{fig:four-table-core}):
\begin{equation}\label{eq:six-core-path}
 T_1(a)=t+u,\qquad T_2(u)=a+v,\qquad T_3(v)=u+b,\qquad T_4(b)=v+z .
\end{equation}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=stealth,
  font=\small,
  wire/.style={thick},
  fbox/.style={draw, rounded corners=2pt, fill=blue!7, minimum width=0.60cm, minimum height=0.44cm, inner sep=1pt},
  xor/.style={draw, circle, inner sep=0pt, minimum size=0.30cm, thick},
  dot/.style={fill, circle, inner sep=1.2pt}
]
  \def\yT{1.06}
  \def\yB{0.0}
  \def\yM{0.53}

  \node[left] at (0,\yT) {$t$};
  \node[left] at (0,\yB) {$\ell$};
  \node[right] at (11.2,\yT) {$r'$};
  \node[right] at (11.2,\yB) {$z$};

  \draw[dashed, rounded corners=2pt, fill=black!4] (0.35,-0.22) rectangle (1.35,1.28);
  \node[fbox,fill=white] (f1) at (0.85,\yM) {$f$};
  \node[xor] (xf) at (0.85,\yB) {};
  \draw (xf.west)--(xf.east) (xf.south)--(xf.north);

  \draw[dashed, rounded corners=2pt, fill=black!4] (9.85,-0.22) rectangle (10.85,1.28);
  \node[fbox,fill=white] (fg) at (10.35,\yM) {$g$};
  \node[xor] (xg) at (10.35,\yT) {};
  \draw (xg.west)--(xg.east) (xg.south)--(xg.north);

  \node[xor] (x1) at (2.55,\yT) {};
  \draw (x1.west)--(x1.east) (x1.south)--(x1.north);
  \node[xor] (x2) at (4.65,\yB) {};
  \draw (x2.west)--(x2.east) (x2.south)--(x2.north);
  \node[xor] (x3) at (6.75,\yT) {};
  \draw (x3.west)--(x3.east) (x3.south)--(x3.north);
  \node[xor] (x4) at (8.85,\yB) {};
  \draw (x4.west)--(x4.east) (x4.south)--(x4.north);

  \draw[wire] (0,\yT) -- (0.85,\yT) node[dot] (df) {} -- (x1.west);
  \draw[wire] (x1.east) -- (4.65,\yT) node[dot] (d2) {} -- (x3.west);
  \node[above,yshift=2.5pt,fill=blue!10,rounded corners=1.5pt,inner sep=1.5pt] at (4.65,\yT) {$u$};
  \draw[wire] (x3.east) -- (8.85,\yT) node[dot] (d4) {} -- (xg.west);
  \node[above,yshift=1pt] at (8.85,\yT) {$b$};
  \draw[wire,->] (xg.east) -- (11.2,\yT);

  \draw[wire] (0,\yB) -- (xf.west);
  \draw[wire] (xf.east) -- (2.55,\yB) node[dot] (d1) {} -- (x2.west);
  \node[below,yshift=-1pt] at (2.55,\yB) {$a$};
  \draw[wire] (x2.east) -- (6.75,\yB) node[dot] (d3) {} -- (x4.west);
  \node[below,yshift=-2.5pt,fill=blue!10,rounded corners=1.5pt,inner sep=1.5pt] at (6.75,\yB) {$v$};
  \draw[wire,->] (x4.east) -- (10.35,\yB) node[dot] (dg) {} -- (11.2,\yB);

  \draw[->] (df) -- (f1.north);
  \draw[->] (f1.south) -- (xf.north);
  \draw[->] (dg) -- (fg.south);
  \draw[->] (fg.north) -- (xg.south);

  \node[fbox] (t1) at (2.55,\yM) {$T_1$};
  \draw[->] (d1) -- (t1.south);
  \draw[->] (t1.north) -- (x1.south);

  \node[fbox] (t2) at (4.65,\yM) {$T_2$};
  \draw[->] (d2) -- (t2.north);
  \draw[->] (t2.south) -- (x2.north);

  \node[fbox] (t3) at (6.75,\yM) {$T_3$};
  \draw[->] (d3) -- (t3.south);
  \draw[->] (t3.north) -- (x3.south);

  \node[fbox] (t4) at (8.85,\yM) {$T_4$};
  \draw[->] (d4) -- (t4.north);
  \draw[->] (t4.south) -- (x4.north);
\end{tikzpicture}
\caption{Four-round inner core ($T_1,\ldots,T_4$) between outer rounds $f=F_1$ and $g=F_6$. Fixed endpoints $(t,\ell),(r',z)$ fix $a,b$ and leave two free middle words $u,v$ (shaded).}\label{fig:four-table-core}
\end{figure}
\paragraph{A first contact.}
Use the path-list weight in~\eqref{eq:moment-path}. Suppose a new path $0$ meets an existing path $i$ at a single cell, say at $T_1$. Consistency forces
\begin{equation}\label{eq:six-first-contact}
 a_0=a_i\quad\Longrightarrow\quad t_0+u_0=t_i+u_i
 \quad\Longrightarrow\quad u_0=u_i+t_i+t_0 .
\end{equation}
For distinct plaintexts, this is impossible when $t_0=t_i$. When $t_0\ne t_i$, it occurs with probability $2^{-n}$ over $f$ for fixed inputs. In a single contact the cells at $u_0,v_0,b_0$ must all be fresh. Symmetrically, a sole contact at $T_2$ fixes $v_0=v_i+a_i+a_0$ and requires fresh cells at $a_0,v_0,b_0$. In both cases $d=3$, so~\eqref{eq:feistel-first-contact-match} matches the two orders identically. We retain disjoint first contacts. Section~\ref{sec:six-provisional} identifies the branches on which the two orders also apply the same projections to old cells.
\subsection{Visible Paths and Numerical Admission}\label{sec:decoding-tests}
Consider a consistent generating list $\gamma=(\pi_1,\ldots,\pi_k)$ of paths $\pi_i=(a_i,u_i,v_i,b_i)$ through the four inner tables~\eqref{eq:six-core-path}, restricted to their occupied address sets $A_j=\operatorname{dom} T_j$ ($j\in\{1,2,3,4\}$). Each pair of occupied middle cells $(u_i,v_j)$ predicts the end addresses
\begin{equation}\label{eq:six-visible-graph}
 a_{ij}^{\rm pred}=T_2(u_i)+v_j=a_i+v_i+v_j,\qquad b_{ij}^{\rm pred}=T_3(v_j)+u_i=b_j+u_i+u_j.
\end{equation}
Whenever $a_{ij}^{\rm pred}\in A_1$ and $b_{ij}^{\rm pred}\in A_4$, we call $e_{ij}=(a_{ij}^{\rm pred},u_i,v_j,b_{ij}^{\rm pred})$ a \emph{visible path} (with \emph{middle owners} $i,j$). It is a \emph{chosen path} if $(u_i,v_j)$ appears in $\gamma$, and an \emph{extra path} otherwise. The \emph{occupied-cell hypergraph} $\mathcal H(\gamma)$ has vertex set $\bigsqcup_{j=1}^4(\{j\}\times A_j)$ and $4$-vertex hyperedges given by all visible paths. Components refer to $\mathcal H(\gamma)$: a vertex is \emph{isolated} if it lies on no hyperedge, and $\nu_j(C)=|C\cap(\{j\}\times A_j)|$ counts the $T_j$-addresses in a component $C$.

For each occupied cell $(j,z)$, let $\operatorname{own}(j,z)\subseteq[k]$ be the set of indices $i$ whose path $\pi_i$ visits $(j,z)$. For a visible edge $e=(a,u,v,b)$, its \emph{owner set} is
\[
 \operatorname{own}(e)=\operatorname{own}(1,a)\cup\operatorname{own}(2,u)\cup\operatorname{own}(3,v)\cup\operatorname{own}(4,b)\subseteq[k].
\]
Partition $[k]$ into \emph{contact groups} by connecting $i,j\in[k]$ whenever $\pi_i$ and $\pi_j$ share a cell, and let $S\subseteq[k]$ be the set of \emph{singletons} (indices whose contact group has size $1$).
\begin{definition}[Admitted path list]\label{def:six-admitted}
A consistent path list $\gamma=(\pi_1,\ldots,\pi_k)$ is \emph{admitted} if all four conditions hold:
\begin{enumerate}
\item \emph{Disjoint single contacts:} $|\operatorname{own}(j,z)|\le 2$ for every occupied cell $(j,z)$, and each path $\pi_i$ visits at most one cell with $|\operatorname{own}(j,z)|=2$. (Thus every contact group is either a pair or a singleton.)
\item \emph{Isolated paired components:} every extra edge $e_{ij}$ whose middle owners $i,j$ lie in distinct contact groups satisfies $\operatorname{own}(e_{ij})\subseteq S$.
\item \emph{No crossed ends within a shared-end pair:} for every ordered pair of distinct paths sharing an end,
\begin{equation}\label{eq:six-crossed-end}
 a_i=a_j\Rightarrow a_{ij}^{\rm pred}\notin A_1,\qquad b_i=b_j\Rightarrow b_{ij}^{\rm pred}\notin A_4
 \quad(i\ne j).
\end{equation}
\item \emph{Bounded singleton crossings and no partner swaps:} any two extra edges $e_{ij},e_{i'j'}$ with distinct unordered middle-owner pairs $\{i,j\}\ne\{i',j'\}\subseteq S$ have disjoint owner sets $\operatorname{own}(e_{ij})\cap\operatorname{own}(e_{i'j'})=\varnothing$. Moreover, $(T_2(u_i),T_3(v_i))\ne(T_2(u_j),T_3(v_j))$ for all distinct $i,j\in S$.
\end{enumerate}
\end{definition}
All four tests depend only on addresses, middle entries, and the proposed pairing; their failures are bounded case by case in Lemma~\ref{lem:six-stopping-loss}. Together they yield a complete classification of the components of $\mathcal H(\gamma)$:

\begin{lemma}[Classification of visible components]\label{lem:six-visible-components}
In the occupied-cell hypergraph $\mathcal H(\gamma)$ of an admitted list $\gamma$, every connected component $C$ is one of two types:
\begin{enumerate}
 \item \emph{Paired component:} consists solely of the two chosen edges of a size-$2$ contact group (no extra edges), with $\nu_j(C)=1$ in the shared table $j$ and $\nu_\ell(C)=2$ for $\ell\ne j$. Blanking a shared end isolates its six remaining vertices.
 \item \emph{All-private component:} consists of $1\le m\le6$ chosen edges from $S$, with $\nu_j(C)=m$ for every $j\in\{1,2,3,4\}$, whose only possible extra edges are $e_{ij}$ and $e_{ji}$ for a single unordered pair $\{i,j\}\subseteq S$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first show that no extra edge can exist within a size-$2$ contact group or touch any paired owner. Let $e_{rs}$ be an extra edge, so $r\ne s$.
\begin{itemize}
 \item If $r$ and $s$ lie in the same contact group, then $\{r,s\}$ is a size-$2$ group by Condition~1. If $\{r,s\}$ shares a middle cell ($u_r=u_s$ or $v_r=v_s$), then $(u_r,v_s)$ already equals $(u_s,v_s)$ or $(u_r,v_r)$, so $e_{rs}$ is a chosen path rather than an extra edge. If $\{r,s\}$ shares an end cell ($a_r=a_s$ or $b_r=b_s$), Condition~3 forbids $a_{rs}^{\rm pred}\in A_1$ or $b_{rs}^{\rm pred}\in A_4$, so $e_{rs}$ is not visible.
 \item Hence $r$ and $s$ must lie in distinct contact groups. Condition~2 then forces $\operatorname{own}(e_{rs})\subseteq S$, so $e_{rs}$ touches no paired owner.
\end{itemize}
Each size-$2$ contact group therefore forms a connected component $C$ consisting solely of its two chosen edges, with $\nu_j(C)=1$ in its unique shared table $j$ (Condition~1) and $\nu_\ell(C)=2$ for $\ell\ne j$. When $j\in\{1,4\}$, blanking the shared end destroys both chosen edges and leaves all six remaining vertices isolated.

Every remaining component $C$ consists solely of cells owned by singletons in $S$. Since singleton chosen paths are pairwise vertex-disjoint, $m$ chosen paths in $C$ give $\nu_j(C)=m$ for all $j\in\{1,2,3,4\}$, and two chosen paths in $C$ can only be linked via extra edges. If $C$ contained extra edges from two distinct unordered pairs $\{i,j\}\ne\{i',j'\}\subseteq S$, connectivity of $C$ would force two such extra edges to share an owner, contradicting Condition~4. Thus all extra edges in $C$ belong to a single unordered pair $\{i,j\}\subseteq S$ (at most $e_{ij}$ and $e_{ji}$). These two edges touch the two middle owners $i,j$ and at most four end owners (of $a_{ij}^{\rm pred},b_{ij}^{\rm pred},a_{ji}^{\rm pred},b_{ji}^{\rm pred}$), so $1\le m\le 6$.
\end{proof}

\begin{lemma}[Uniqueness before blanking]\label{lem:six-visible-decode}
For an admitted list $\gamma$, its occupied addresses $(A_1,\ldots,A_4)$ and middle entries $(T_2,T_3)$ uniquely determine its unordered middle pairs $\{(u_i,v_i):i\in[k]\}$. For fixed $(f,g)$, the end tables $(T_1,T_4)$ then uniquely determine its external matching.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:six-visible-components}, each paired component of $\mathcal H(\gamma)$ contains only its two chosen edges. In an all-private component, all extra edges arise from at most one unordered pair $\{i,j\}\subseteq S$, so only $i$ and $j$ could exchange middle partners. Because the remaining paths fill all end addresses outside $\{a_i,a_j\}$ and $\{b_i,b_j\}$, any swap preserving both end sets must shift them by $v_i+v_j\ne0$ and $u_i+u_j\ne0$. This forces $T_2(u_i)=a_i+v_i=a_j+v_j=T_2(u_j)$ and $T_3(v_i)=b_i+u_i=b_j+u_j=T_3(v_j)$, contradicting Condition~4. Finally, $t_i=T_1(a_i)+u_i$, $z_i=T_4(b_i)+v_i$, $\ell_i=a_i+f(t_i)$, and $r'_i=b_i+g(z_i)$ recover the matching.
\end{proof}
Fix the masks and order the paths of an admitted list. Its \emph{geometry} $G$ consists of the address sets, middle entries and ordered middle pairs. Condition~1 prevents two paths from sharing $(a_i,u_i)$ or $(b_i,v_i)$. Varying the end words $(Y,Z)\in V^{A_1}\times V^{A_4}$ therefore bijectively parametrizes the compatible ordered external matchings $I(G,Y,Z)$, with identical admission and weight. Deleting any path together with its private cells also preserves admission. Shrinking the occupied addresses creates no new visible edges, and any equal-middle-values swap involving its former mate would already have crossed a paired owner.

\subsection{Encodings and Blank-End Decoding}\label{sec:six-blanks}
Blanking a single shared end can already leave two compatible pairings, even when every middle table entry is known. For instance, take $d\ne0$ with $T_2(u)=u$ and $T_3(v)=0$ on $\{0,d\}$, which predicts end addresses $(u+v,u)$. While the shared first cell $A_1=\{0\}$ is visible, this forces $(u,v)=(0,0),(d,d)$. Once $A_1=\{0\}$ is reflected to blank, the crossed pairing $(0,d),(d,0)$ matches the same surviving last cells $\{0,d\}$ and restores first address $d$. We now define the closed and marked encodings $(W_6,W_6^p)$ and show that blanking $b(R)$ shared ends leaves at most $2^{b(R)}$ compatible pairings.
Let $E$ be a set of eligible shared ends (all shared ends of $\gamma$, or all except a shared end on the queried path when marking $p$). For a blank set $B\subseteq E$, call its owner pairs \emph{hidden}, and denote their surviving first and last private addresses by $A_{1,\rm priv}(B)$ and $A_{4,\rm priv}(B)$. To prevent distinct hidden pairs from linking across isolated cells when their shared ends are blanked (which would merge their $2\times 2$ matching blocks), we \emph{retain} $B$ if and only if
\begin{equation}\label{eq:six-hidden-test}
 a_{ij}^{\rm pred}\notin A_{1,\rm priv}(B),\qquad
 b_{ij}^{\rm pred}\notin A_{4,\rm priv}(B)
 \quad\text{for $u_i,v_j$ from distinct hidden pairs.}
\end{equation}
For $e\in E$ write $P_e^+=|+\rangle\langle+|_e$ and $P_e^\perp=\Id-P_e^+$ on numerical words. Closing reflects the selected means into $|\bot\rangle$ and leaves the centered components numerical:
\begin{equation}\label{eq:six-close-subset}
 Q_B^E=\prod_{e\in B}P_e^+\prod_{e\in E\setminus B}P_e^\perp,\qquad
 \operatorname{Close}(E)=\left(\prod_{e\in E}H_e\right)
 \sum_{\substack{B\subseteq E\\B\text{ passes }\eqref{eq:six-hidden-test}}}Q_B^E .
\end{equation}
Fix the outer tables $f,g$. For each matching $I$, range over its admitted path lists $\gamma$ in~\eqref{eq:six-core-path} (one middle pair per matched pair) and write $|\mathcal T(\gamma)\rangle$ for the four partial tables of $\gamma$, storing numerical entries at its $m(\gamma)$ occupied cells and blanks $|\bot\rangle$ elsewhere:
\begin{itemize}
 \item The \emph{closed six-round encoding} $W_6$ sends $|I\rangle$, at fixed $f,g$, to
 \[
  W_{6,f,g}|I\rangle=\sum_{\gamma\ \text{admitted}}w(|I|,m(\gamma))\operatorname{Close}(E(\gamma))|\mathcal T(\gamma)\rangle,
 \]
 where $E(\gamma)$ is the set of all shared ends of $\gamma$, and appends $(f,g)$ in their independent uniform superposition~\eqref{eq:private-average}.
 \item The \emph{marked six-round encoding} $W_6^p$ sends $|I\rangle$ to zero if $p$ is missing from $I$, and otherwise uses the same sum with the shared end on the path containing $p$ (if any) omitted from $E(\gamma)$.
\end{itemize}
In particular, $W_6$ is independent of $p$ and maps $|\varnothing\rangle$ to the real prior, since its empty path list has weight $1$ and all four tables blank (with $f,g$ uniform). By contrast, the marked path in $W_6^p$ retains all four numerical words and evaluates its actual partner, giving $A_s W_6^p=W_6^p\Lambda_s$ (where $A_s$ phases the computed partner).
For a retained blank set, let $R$ be the observed numerical cells, construct its hypergraph using only these cells, and write $b(R)$ for half the number of isolated $T_2$-addresses. Let $\operatorname{Pair}(R)$ be the set of unordered middle pairings of admitted lists that yield $R$ under a retained blank set (respecting the marked query point when present).
\begin{lemma}[Reconstruction from a retained observation]\label{lem:six-blank-decode}
For either encoding, $R$ determines the generating matching size $k$ and the list $\operatorname{Pair}(R)$. They satisfy
\begin{equation}\label{eq:six-observed-size}
 k=2b(R)+\sum_{C\ {\rm nonisolated}}\max_i\nu_i(C),\qquad |\operatorname{Pair}(R)|\le 2^{b(R)}.
\end{equation}
Each listed pairing determines all hidden addresses and, on a marked row, the marked owner. When $b(R)=0$ the pairing is unique.
\end{lemma}
\begin{proof}
Blanking a shared end destroys both chosen edges of its paired component, leaving two isolated cells in each middle table and two at the opposite end, while each nonisolated component contributes its maximum table count (Lemma~\ref{lem:six-visible-components}), yielding the size formula in~\eqref{eq:six-observed-size}.

To bound $|\operatorname{Pair}(R)|$, form the bipartite graph on the isolated $T_2$- and $T_3$-addresses of $R$ in which $u\sim v$ whenever exactly one of $T_2(u)+v$ or $T_3(v)+u$ lies in the corresponding isolated end set. Every compatible pairing induces a perfect matching of this graph, and any valid reconstruction partitions its vertices into $b(R)$ blocks of size $2\times 2$ with no interblock edges (by~\eqref{eq:six-hidden-test}). Each $2\times 2$ block has at most two perfect matchings, so enumerating all perfect matchings gives at most $2^{b(R)}$ candidates. Each matched edge predicts its missing end address, Lemma~\ref{lem:six-visible-decode} decodes the intact components, and filtering for admission yields $\operatorname{Pair}(R)$. On a marked row, the queried point and first read identify $(a,u)$ (or $(b,v)$ in reverse), fixing a unique owner by Condition~1.
\end{proof}
Consequently, writing $a_{R,\pi}$ for the coefficient of $\pi\in\operatorname{Pair}(R)$ (including the coherent sum over hidden end words weighted by $\langle+|y\rangle=2^{-n/2}$ at each blank), Cauchy--Schwarz over $\operatorname{Pair}(R)$ yields
\begin{equation}\label{eq:six-pairing-cost}
 \sum_R\Big\|\sum_{\pi\in\operatorname{Pair}(R)}a_{R,\pi}\Big\|^2
 \le\sum_R 2^{b(R)}\sum_{\pi\in\operatorname{Pair}(R)}\|a_{R,\pi}\|^2 .
\end{equation}

\subsection{Static Norm Bound}\label{sec:six-norm}
Write $|_{\le h}$ for restriction to matchings of size at most $h$, and set $\Gamma(\lambda)=e^{2\lambda}/\sqrt{1-4\lambda}$ for $0\le\lambda<1/4$. For a geometry $G$ of size $k$, write $j(G)$ for the number of shared middle cells and $m_G$ for the total number of occupied cells. We call positions in the ordering \emph{slots}. In the closed map give each ordering of $I$ coefficient $c_I/\sqrt{k!}$. In the marked map place the mark first and give each remaining ordering coefficient $c_I/\sqrt{(k-1)!}$. In either case the sum of the squared coefficients over the orderings of an included matching is $|c_I|^2$. Write $c^{\rm ord}$ for the ordered array and form the vector
\begin{equation}\label{eq:geometry-vector}
 v_G(c^{\rm ord})=w(k,m_G)\sum_{Y,Z}
 c^{\rm ord}\big(I(G,Y,Z)\big)\ket{Y,Z},
\end{equation}
where $(Y,Z)$ ranges over $V^{A_1}\times V^{A_4}$. We suppress the argument of $v_G$ when the array is fixed.

By~\eqref{eq:six-pairing-cost}, it suffices to sum $2^{|B|}\|Q_B^E v_G\|^2$. A moment with weights $2^{j(G)}3^{|B|}$ simultaneously controls this sum and the prescribed contacts needed for opening. In the following lemma, proved in Appendix~\ref{app:moment-series}, $\sum_{G,B}^{*}$ ranges over geometries containing the required ties and blank sets containing the required ends.
\begin{lemma}[Prescribed-contact moment]\label{lem:six-contact-moment}
Let $\lambda=h^2/2^n\le1/16$. Condition on the values of $f,g$ at $L$ specified inputs in total. Let $c$ be an ordered matching array of sizes at most $h$, independent of the remaining masks. Prescribe $b$ blank ends and $s$ middle ties on specified, mutually disjoint slot pairs. Then
\begin{equation}\label{eq:six-mean-series}
 \mathbb E\sum_{G,B}^{*}2^{j(G)}3^{|B|}\|Q_B^E v_G\|^2
 \le C_{b,s,L}2^{-n(b+s)}\|c\|^2 .
\end{equation}
For $b=s=L=0$ the bound holds with multiplier $\Gamma(\lambda)$. An additional geometry test gains $2^{-nt}$ if it holds for at most that fraction of middle assignments at fixed endpoints and masks within \emph{each eligible exact contact pattern}, before distinctness tests.
\end{lemma}
\emph{Proof overview.}
At fixed endpoints, each middle tie removes two free words while saving one cell prescription, giving net squared weight $2^{-n}$. Summing over additional disjoint middle ties with weight $2$ therefore contributes at most $e^{2\lambda}$ (Lemma~\ref{lem:six-weighted-middle-contacts}). At each optional shared end, expand the weighted factor $P_e^\perp+3P_e^+=\Id+2P_e^+$ by choosing either the identity or twice the mean projection. For a selected set of end pairs $\mathcal B$, the product of the mean projections averages tie-preserving displacements. In ordered matching coordinates it is the orthogonal projection $A^{\mathcal B}_{f,g}$ of~\eqref{eq:six-orbit-operator}. Lemma~\ref{lem:six-endpoint-means} bounds the expected projection for $k$ means by $2^{-nk}\prod_{i<k}(1+L+2i)$ via a weighted Schur estimate. Summing over optional means then yields $(1-4\lambda)^{-1/2}$ (Appendix~\ref{app:moment-series}).
\begin{proposition}[Static norm of the closed and marked encodings]\label{prop:six-encoder-norm}
For every $p$ and $h$ with $h^2/2^n\le1/16$,
\begin{equation}\label{eq:six-closed-marked}
 \max\{\|W_6|_{\le h}\|^2,\|W_6^p|_{\le h}\|^2\}
 \le \Gamma(h^2/2^n).
\end{equation}
\end{proposition}
\begin{proof}
Distinct sizes are orthogonal by~\eqref{eq:six-observed-size}. At each size,~\eqref{eq:six-mean-series} dominates the pairing weight $2^{|B|}$ (also with a fixed mark), and its excess weight absorbs any fixed polynomial in $j(G)$ and $|B|$ since $2^{|B|}(1+j(G)+|B|)^m\le C_m2^{j(G)}3^{|B|}$.
\end{proof}
\subsection{Path Opening and Proof of Theorem~\ref{thm:six-birthday}}\label{sec:six-query}\label{sec:feistel-six-opening-proof}\label{sec:feistel-ideal-opening}\label{sec:six-provisional}
Fix a forward query point $p=(+,x_0)$ with $x_0=(t_0,\ell_0)$, a unit array $c\in\mathcal Z_{\le h}$, and $H=h+3\le c_0\,2^{n/2}$ (for an absolute constant $0<c_0\le 1/4$). Introducing an intermediate \emph{provisional opening} $\eta_p(c)$, we split the opening error into three terms:
\begin{equation}\label{eq:six-master-split}
\begin{aligned}
 \|D_pW_6c-W_6^pC_pc\|
 &\le \underbrace{\|D_pW_6c-\eta_p(c)\|}_{\text{physical vs.\ provisional reads}}\\
 &\quad+\underbrace{\|\eta_p(c)-W_6^pC_p^{\rm flat}c\|}_{\text{stopping / rejection error}}
       +\underbrace{\|W_6^p(C_p^{\rm flat}-C_p)c\|}_{\text{partner normalization}}.
\end{aligned}
\end{equation}
Split $c=c^{\rm rec}+c^{\rm miss}$ with $c^{\rm rec}=P_p^{\rm rec}c$. The flat exposure $C_p^{\rm flat}$ keeps $c^{\rm rec}$ and appends each unused partner of a missing parent with amplitude $2^{-n}$. By orthogonality,~\eqref{eq:matching-flat-partner}, and Proposition~\ref{prop:six-encoder-norm}, the third term obeys
\begin{equation}\label{eq:six-partner-normalization}
 \|W_6^p(C_p^{\rm flat}-C_p)c\|\le\|W_6^p|_{\le h+1}\|\, h/2^{2n}
 =O(h/2^{2n}).
\end{equation}

We define intermediate states $v_0(c),v_1(c),\ldots,v_4(c)$ starting at $v_0=W_6c$ and ending at $\eta_p(c)=v_4(c)$. Expand the ordered histories of $W_6c$, apply the linear rules below through read $j\in\{1,2,3,4\}$, and sum amplitudes with identical physical outputs:
\begin{itemize}
 \item \emph{Missing input ($c^{\rm miss}$):} fill fresh cells uniformly, read the first contact with an unpaired owner numerically, and switch to physical reads $D_j$ upon any second contact or hit on a paired owner.
 \item \emph{Recorded path ($c^{\rm rec}$):} read numerical cells directly; at a shared end $e$, undo the reflection by fixing the other blanks and writing $\tau_{\rm vis},\tau_{\rm hid}$ for retention with $e$ visible or hidden:
 \begin{equation}\label{eq:six-marked-end-split}
  [\tau_{\rm vis}P_e^\perp+\tau_{\rm hid}P_e^+]v
  =\tau_{\rm vis}v+(\tau_{\rm hid}-\tau_{\rm vis})P_e^+v ,
 \end{equation}
 continuing the first term numerically and the discrepancy physically.
\end{itemize}
Write $\eta_p^{\rm adm}(c^{\rm miss})$ for the sum of missing-input branches completing all four reads without a stop and passing admission and retention.
\begin{lemma}[Admitted provisional opening on missing inputs]\label{lem:six-missing-agreement}
The admitted missing-input branches of the provisional opening agree identically with the marked encoding of the flat exposure:
\[
 \eta_p^{\rm adm}(c^{\rm miss})=W_6^p C_p^{\rm flat}c^{\rm miss}.
\]
\end{lemma}
\begin{proof}
Fix the outer masks $(f,g)$. We establish a bijection between admitted marked child lists (with a retained blank set) and completed parent branches that pass admission and retention without a stop. Every completion at a missing plaintext yields an unused ciphertext because its tables extend to a permutation. Conversely, deleting the marked path and its private cells shrinks the visible-edge set, and any equal-middle-values swap involving its former mate would already have crossed a paired owner, so the deleted parent remains admitted. Replaying from this admitted parent hits at most one unpaired owner and recovers the child uniquely, keeping any newly shared marked end numerical while leaving the old hidden pairs, projections, and retention tests unchanged. Finally,~\eqref{eq:feistel-first-contact-match} gives $w(k,m)\,2^{-nd/2}=2^{-n}w(k+1,m+d)$; summing over this bijection establishes the identity.
\end{proof}

The first two terms in~\eqref{eq:six-master-split} are bounded by the following two lemmas, proved in full in Appendix~\ref{app:opening-details}.
\begin{lemma}[Total stopping error]\label{lem:six-stopping-loss}
$\|\eta_p(c)-W_6^p C_p^{\rm flat}c\|=O(H/2^n)$.
\end{lemma}
\emph{Proof overview.}
By Lemma~\ref{lem:six-missing-agreement}, $\eta_p(c)-W_6^p C_p^{\rm flat}c$ consists of early-stopped missing branches, completed branches failing Definition~\ref{def:six-admitted} or~\eqref{eq:six-hidden-test}, and the marked-end discrepancies in~\eqref{eq:six-marked-end-split}. Guessing which subset $F\subseteq\{1,2,3,4\}$ of visited cells were fresh and deleting them recovers an admitted parent observation. Each failure witness with $v$ free old slots and $d$ prescribed words has squared mass $O(H^v 2^{-nd})$ (Lemma~\ref{lem:six-witness-mass}). Verifying $d\ge2$ and $v\le 2d-2$ across all five failure modes bounds every term by $O(H^2/2^{2n})$ for $H^2/2^n\le 1/16$.

\begin{lemma}[Four physical reads]\label{lem:six-stored-reads}
$\|D_pW_6c-\eta_p(c)\|=O(2^{-n/2})$.
\end{lemma}
\emph{Proof overview.}
Write $D_j$ for the physical read at table $j$ and $D_{\ge j}=D_4\cdots D_j$. Telescoping $v_0=W_6c$ to $v_4=\eta_p(c)$ gives $D_pW_6c-\eta_p(c)=\sum_{j=1}^4 D_{\ge j+1}(D_jv_{j-1}-v_j)$, where fresh and stopped reads agree identically. For middle reads ($j\in\{2,3\}$), erasing the stored word breaks one path in the occupied-cell hypergraph. Its surviving private neighbor then lies in a component with table-count imbalance one (Lemma~\ref{lem:six-component-recovery}). This bounds the candidate list polynomially in old blanks and middle ties, giving squared error $O(2^{-n})$ (Corollary~\ref{cor:middle-table-reads}). For private-end reads ($j\in\{1,4\}$), all $2^n$ words can contribute. However, the zero partner-sum conditions~\eqref{eq:six-zero-sum} cancel the mean across unexposed outer-mask rows (Lemma~\ref{lem:six-private-end}), again yielding squared error $O(2^{-n})$ (Corollary~\ref{cor:private-end-reads}).

\begin{proposition}[Opening one path on arrays with zero partner sums]\label{lem:six-open}
There are absolute constants $C_{\rm op}$ and $0<c_0\le1/4$ such that for every query point $p$ and $h+3\le c_0\,2^{n/2}$,
\begin{equation}\label{eq:six-open}
 \big\|\big(D_p W_6-W_6^p C_p\big)|_{\mathcal Z_{\le h}}\big\|
 \le C_{\rm op}/2^{n/2}.
\end{equation}
\end{proposition}
\begin{proof}
For forward queries, substituting Lemmas~\ref{lem:six-stored-reads} and~\ref{lem:six-stopping-loss} together with~\eqref{eq:six-partner-normalization} into~\eqref{eq:six-master-split} yields $\|D_pW_6c-W_6^pC_pc\|\le O(2^{-n/2})+O(H/2^n)+O(h/2^{2n})\le C_{\rm op}/2^{n/2}$. For decryption, let $R_I$ send $(x,y)\mapsto(\tau y,\tau x)$ and $R_T$ reverse the four inner tables while exchanging $f$ and $g$, mapping $p=(-,y)$ to $p'=(+,\tau y)$ and $(a,u,v,b)$ to $(b,v,u,a)$. Since admission, blank-set retention, and path-list weights are reversal-symmetric, $R_T(D_pW_6-W_6^pC_p)=(D_{p'}W_6-W_6^{p'}C_{p'})R_I$. As reversal exchanges the two partner zero-sum conditions, the forward estimate applies verbatim to decryption, and taking the direct sum over $p$ handles coherent direction superpositions.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:six-birthday}]\label{sec:six-accumulation}
Assume $q\ge1$ and $q+4\le c_0\,2^{n/2}$. Use the same ideal coordinates and put $S=W_6J$. The empty matching maps to the real prior, and Proposition~\ref{prop:six-encoder-norm} gives
\[
 \delta=\Gamma(q^2/2^n)-1=O(q^2/2^n),\qquad
 L=\sqrt{\Gamma((q+1)^2/2^n)}=O(1).
\]
For $\psi\in\K_{\le h}$, $h<q$, Theorem~\ref{thm:perm-isometry} puts $J\psi$ and $JU_s^{\rm id}\psi$ in $\Z_{\le h}$ and $\Z_{\le h+1}$, respectively. Apply Proposition~\ref{lem:six-open} to these two vectors in~\eqref{eq:open}. In either direction this gives
\begin{equation}\label{eq:six-query-defect}
 \norm{(U_s S-SU_s^{\rm id})\psi}
 \le (2 C_{\rm op}2^{-n/2}+4L2^{-n})\norm\psi .
\end{equation}
Thus Theorem~\ref{thm:common-walk} applies with $B=0$, $\kappa=0$ and $a_h$ equal to the coefficient in~\eqref{eq:six-query-defect}. It gives
\begin{equation}\label{eq:feistel-six-query-sum}
 \Adv^{\rm qSPRP}(\mu_6,q)
 \le \Gamma(q^2/2^n)-1 + 2q(2C_{\rm op}2^{-n/2}+4L2^{-n})
 \lesssim q2^{-n/2}.
\end{equation}
For $q=0$ the advantage vanishes. Outside the range with $q\ge1$, we have $5q\ge q+4>c_0\,2^{n/2}$, so the bound follows from advantage at most one.
\end{proof}

\begin{corollary}[Independent suffix rounds]\label{cor:longer}
For all $r>6$ and $q\ge 0$, with an absolute constant independent of $r$,
\[
 \Adv^{\rm qSPRP}(\mu_r,q)=O(q/2^{n/2}).
\]
\end{corollary}
\begin{proof}
The last $r-6$ rounds form one independent permutation. Lemma~\ref{lem:adv-basic} bounds the advantage by $\Adv^{\rm qSPRP}(\mu_6,2q)$. Apply Theorem~\ref{thm:six-birthday}.
\end{proof}
\section{Conclusion}\label{sec:conclusion}
The two query bounds arise from the same comparison on partial permutations. In six rounds, two middle addresses determine enough of a path to control a stored read in either direction. In five rounds, a common translation can preserve several assignments. Averaging their Walsh coefficients controls the norm, while the repeated output rows account for a cost that depends on the permitted direction.

The distinction is quantitative. After $h$ queries, a five-round contribution involving three previous paths can impose just two independent word equations. Its squared cost is of order $h^3/2^{2n}$. Taking square roots and summing gives $O(q^{5/2}/2^n)$. The six-round opening costs $O(2^{-n})$ in squared norm throughout the required range. These estimates explain the proven query scales. They leave open the optimal distinguishing advantage for each network.

\appendix
\renewcommand{\theHsection}{appendix.\Alph{section}}
\section{Affine Equivalence to Two-Word XOR Networks}\label{sec:q2-feistel-transfers}
We now show directly via explicit linear coordinate changes that full-rank UFLM and linear orthomorphic Lai--Massey (including ideal two-word FOX) networks are affinely equivalent in law to $r$-round balanced Feistel, transferring all qPRP and qSPRP bounds verbatim.

\subsection{Lai--Massey, Ideal FOX, and UFLM Networks}\label{sec:network-models}
We consider $r$-round two-word permutations built from independent secret uniform round functions $f_1,\ldots,f_r:V\to V$ sampled once, interleaved with fixed public linear layers.

\paragraph{Unified Feistel--Lai--Massey (UFLM) networks.}
The UFLM family~\cite{dai-uflm,guo-full,GWL26} alternates right-wire Feistel updates $\sR_{f_i}(u,v)=(u,\,v+f_i(u))$ with invertible linear layers $L_i=\bigl(\begin{smallmatrix}A_i & B_i\\ C_i & D_i\end{smallmatrix}\bigr)\in\GL(X)$:
\begin{equation}\label{eq:two-word-network}
 \cC_r = L_r\circ\sR_{f_r}\circ L_{r-1}\circ\cdots\circ L_1\circ\sR_{f_1} .
\end{equation}
We call $\cC_r$ \emph{full-rank} if every intermediate upper-right block $B_i\in\GL(V)$ ($1\le i<r$) is invertible.

\paragraph{Linear orthomorphic Lai--Massey and ideal two-word FOX.}\label{def:fox-wiring}
A diagonal round reads $x+y$ and XORs $m=f_i(x+y)$ into both wires. A linear orthomorphic Lai--Massey round follows this update with $H_{\sigma_i}(x,y)=(\sigma_i x,y)$, giving
\[
 \sD_{f_i}(x,y)=(x+m,y+m),\qquad
 H_{\sigma_i}\sD_{f_i}(x,y)=(\sigma_i(x+m),y+m),
\]
where both $\sigma_i:V\to V$ and $\sigma_i+\Id$ are invertible linear maps~\cite{vaudenay-lai-massey,yun-park-lee}. Ideal two-word FOX (both FOX64 and FOX128~\cite{junod-vaudenay-fox,chauhan-fox}) is a special case on even word length $n$. Its orthomorphism $\sigma(u,v)=(v,u+v)$ acts on half-words (applied once in FOX64 and on each 32-bit half in FOX128). Omitting the final public layer as in FOX~\cite{junod-vaudenay-fox} does not affect distinguishing advantage (Lemma~\ref{lem:adv-affine}).

\subsection{Direct Affine Equivalence to Balanced Feistel}
We first note that fixed public affine bijections at the input and output do not change distinguishing advantage.
\begin{lemma}[Advantage under public affine changes of coordinates]\label{lem:adv-affine}
Let $A,B$ be fixed public affine bijections of $X$. For every permutation law, query budget $q$, and game $\mathsf{Game}\in\{\mathrm{qPRP},\mathrm{qSPRP}\}$,
\[
 \Adv^{\mathsf{Game}}(\law(BPA),q)=\Adv^{\mathsf{Game}}(\law(P),q).
\]
\end{lemma}
\begin{proof}
Write $B(y)=Ly+t$. To simulate $BPA$ using $P$, map $(x,z)$ to $(Ax,L^{-1}z)$, query $P$, restore the input register, and apply $w\mapsto Lw+t$ to the answer register. This produces $z+B(P(Ax))$. For decryption, the same construction implements $A^{-1}P^{-1}B^{-1}$ with all coordinate changes controlled on the direction bit. Each simulation uses one challenge query and maps the uniform permutation law to itself. Applying the inverse coordinate changes yields equality.
\end{proof}

Grassi showed that iterated Lai--Massey is affinely equivalent to a generalized Feistel network without rotation~\cite[Sec.~3.2, Prop.~4]{grassi-lm}, and Guo et al.\ gave explicit UFLM-to-Feistel transformations in the full-rank case at depths two through four~\cite[Sec.~5.1, Fig.~10]{guo-full}. The following theorem gives a linear change of output coordinates at arbitrary depth $r$.
\begin{theorem}[Direct affine equivalence of full-rank UFLM to Feistel]\label{thm:network-normal-form}
Let $\cC_r=L_r\sR_{f_r}\cdots L_1\sR_{f_1}$ ($r\ge1$) be an $r$-round UFLM network~\eqref{eq:two-word-network} with independent secret uniform round functions and invertible upper-right blocks $B_i\in\GL(V)$ for all $1\le i<r$. Then there is a fixed public linear bijection $A_{\rm out}\in\GL(X)$ such that
\[
 \law(\cC_r)=\law(A_{\rm out}\circ P_r),\qquad P_r\sim\mu_r .
\]
\end{theorem}
\begin{proof}
For any $L=\bigl(\begin{smallmatrix}A & B\\ C & D\end{smallmatrix}\bigr)\in\GL(X)$ with $B\in\GL(V)$, its Schur complement $S=C+DB^{-1}A\in\GL(V)$ is invertible (since $\bigl(\begin{smallmatrix}\Id & 0\\ DB^{-1} & \Id\end{smallmatrix}\bigr)L=\bigl(\begin{smallmatrix}A & B\\ S & 0\end{smallmatrix}\bigr)$). Setting $K=\bigl(\begin{smallmatrix}B & 0\\ D & S\end{smallmatrix}\bigr)\in\GL(X)$, direct block multiplication yields $L=K\circ\tau\circ\sR_{B^{-1}A}$:
\[
 \begin{pmatrix}B & 0\\ D & S\end{pmatrix}
 \begin{pmatrix}0 & \Id\\ \Id & 0\end{pmatrix}
 \begin{pmatrix}\Id & 0\\ B^{-1}A & \Id\end{pmatrix}
 =\begin{pmatrix}A & B\\ C & D\end{pmatrix}
 =L.
\]
Hence, for a uniform table $f:V\to V$,
\[
 L\circ\sR_f = K\circ\tau\circ\sR_{\widetilde f},\qquad \widetilde f(u)=f(u)+B^{-1}Au\ \text{(uniform)}.
\]
Pushing $K$ past the next round $\sR_{f'}$ yields
\[
 \sR_{f'}\circ K(x,y)=\sR_{f'}(Bx,\,Dx+Sy)=K\bigl(x,\,y+S^{-1}f'(Bx)\bigr)=K\circ\sR_{\widehat f'}(x,y),
\]
where $\widehat f'(x)=S^{-1}f'(Bx)$ remains independent and uniform. When $K$ meets the next linear layer $L'=\bigl(\begin{smallmatrix}A' & B'\\ C' & D'\end{smallmatrix}\bigr)$, the product $L'K$ has upper-right block $B'S\in\GL(V)$, which is again invertible.

Iterating from round $1$ through round $r-1$ and pushing the final $K_{r-1}$ past $\sR_{f_r}$ produces independent uniform tables $F_1,\ldots,F_r$ and a fixed $M_{\rm out}\in\GL(X)$ such that
\[
 \cC_r = M_{\rm out}\circ\sR_{F_r}\circ\tau\circ\sR_{F_{r-1}}\circ\cdots\circ\tau\circ\sR_{F_1}
       = (M_{\rm out}\tau^{r-1})\circ P_r ,
\]
since $\tau\sR_f\tau=\sL_f$. Setting $A_{\rm out}=M_{\rm out}\tau^{r-1}$ completes the proof.
\end{proof}

\begin{corollary}[Advantage transfer to UFLM, Lai--Massey, and ideal FOX]\label{cor:normal-form-advantage}\label{cor:feistel-applications}\label{cor:wordwise}\label{cor:mixed-update-count}
For every $r\ge1$, $q\ge0$, and $\mathsf{Game}\in\{\mathrm{qPRP},\mathrm{qSPRP}\}$:
\begin{enumerate}
 \item Every $r$-round full-rank UFLM network $\cC_r$ (with $B_i\in\GL(V)$ for $1\le i<r$) satisfies
 \begin{equation}\label{eq:normal-form-advantage}
  \Adv^{\mathsf{Game}}(\law(\cC_r),q)=\Adv^{\mathsf{Game}}(\mu_r,q).
 \end{equation}
 \item Every $r$-round linear orthomorphic Lai--Massey network $H_{\sigma_r}\sD_{f_r}\cdots H_{\sigma_1}\sD_{f_1}$ (including ideal two-word FOX64 and FOX128) satisfies the same exact equality~\eqref{eq:normal-form-advantage}.
\end{enumerate}
\end{corollary}
\begin{proof}
Item~1 follows immediately from Theorem~\ref{thm:network-normal-form} and Lemma~\ref{lem:adv-affine}. For item~2, conjugate by the linear involution $M(x,y)=(x+y,\,y)$: we have $M\sD_{f_i}M^{-1}=\sR_{f_i}$ and
\[
 L_i:=M H_{\sigma_i}M^{-1}=\begin{pmatrix}\sigma_i & \sigma_i+\Id\\ 0 & \Id\end{pmatrix},
\]
whose upper-right block $\sigma_i+\Id$ is invertible by the orthomorphism property. Thus $M(H_{\sigma_r}\sD_{f_r}\cdots H_{\sigma_1}\sD_{f_1})M^{-1}$ is an $r$-round full-rank UFLM network, and applying item~1 together with Lemma~\ref{lem:adv-affine} yields~\eqref{eq:normal-form-advantage}.
\end{proof}

Applying~\eqref{eq:normal-form-advantage} with $r=5$ and forward access gives~\eqref{eq:main5} for each of these networks. For $r\ge6$ and either direction, Theorem~\ref{thm:six-birthday} and Corollary~\ref{cor:longer} give~\eqref{eq:main6}. The equality preserves the query budget in each case.
\section{Instantiation with Quantum PRFs}\label{sec:round-prfs}
We lift our information-theoretic bounds to computationally keyed round functions via a standard hybrid argument with $2s$-wise independent polynomials. Let $F:\mathcal K_n\times V\to V$ be efficiently evaluable with an efficient uniform key sampler, and write $U_g|x,z\rangle=|x,z+g(x)\rangle$. A tester $\mathcal B$ with coherent access to $U_g$ for a single sampled function has \emph{quantum PRF advantage}
\[
 \Adv_F^{\rm qPRF}(\mathcal B)
 =\left|\Pr_{\mathrm{key}\leftarrow\mathcal K_n}[\mathcal B^{U_{F_{\mathrm{key}}}}=1]-\Pr_{f\leftarrow V^V}[\mathcal B^{U_f}=1]\right|,
\]
and $F$ is a \emph{quantum PRF} if $\Adv_F^{\rm qPRF}(\mathcal B)$ is negligible for every efficient quantum tester $\mathcal B$~\cite{zhandry-prf}.
\begin{lemma}[Limited independence for quantum queries {\cite[full version, Fact~2]{zhandry-prf}}]\label{lem:zhandry-limited}
Let $s\ge1$, and let $\mathcal D$ be a $2s$-wise independent uniform distribution on $V^V$ (so for every $k\le\min(2s,2^n)$ distinct inputs $x_1,\ldots,x_k\in V$, the tuple $(g(x_1),\ldots,g(x_k))$ is uniform on $V^k$ for $g\sim\mathcal D$). For every quantum tester $\mathcal B$ making at most $s$ queries to $U_g$ whose initial state and auxiliary oracles are independent of $g$,
\[
 \Pr_{g\sim\mathcal D}\!\left[\mathcal B^{U_g}=1\right]
 =\Pr_{f\sim\Unif(V^V)}\!\left[\mathcal B^{U_f}=1\right].
\]
\end{lemma}
\begin{proof}
Each entry of the XOR oracle is a table-value indicator, so each query raises the degree of every state amplitude in these indicators by at most one. Acceptance probabilities therefore have degree at most $2s$, and their expectations agree term by term.
\end{proof}
A uniform polynomial of degree at most $2s-1$ over $\mathbb F_{2^n}$ realizes such a $2s$-wise independent table (its evaluations at any $k\le\min(2s,2^n)$ distinct points are independent and uniform by interpolation) and can be sampled and evaluated in time polynomial in $n$ and $s$.

For a block permutation built from $r$ independently keyed round families, let $\Adv^{\mathsf{Game}}_{\rm keyed}(\mathcal A)$ denote the absolute acceptance gap of tester $\mathcal A$ between the keyed permutation and a uniform permutation in $\mathsf{Game}\in\{\mathrm{qPRP},\mathrm{qSPRP}\}$, and write $\Adv_i^{\rm qPRF}$ for the quantum PRF advantage of round family $i$.
\begin{corollary}[From ideal rounds to a keyed permutation]\label{cor:qprf}
Consider $r$-round balanced Feistel, full-rank UFLM, or linear orthomorphic Lai--Massey (including ideal FOX) with $r$ independently keyed round functions. Let $\mathcal A$ make at most $q$ block queries in $\mathsf{Game}\in\{\mathrm{qPRP},\mathrm{qSPRP}\}$. For each round $i$ there is a tester $\mathcal B_i$ making at most $2q$ forward XOR queries to its round-function challenge, such that
\[
 \Adv^{\mathsf{Game}}_{\rm keyed}(\mathcal A)
 \le \Adv^{\mathsf{Game}}(\mu_r,q)
       +\sum_{i=1}^r \Adv^{\rm qPRF}_{i}(\mathcal B_i).
\]
For efficient round algorithms and public layers, the testers run in time polynomial in $n,r,q$ and the running time of $\mathcal A$.
\end{corollary}
\begin{proof}
Assume $q\ge1$ (at $q=0$ all gaps vanish). For $0\le j\le r$, let $\mathsf{Hyb}_j$ sample independent uniform functions in slots $1,\ldots,j$ and keyed functions in slots $j+1,\ldots,r$. It then runs $\mathcal A$ with the resulting block oracle~\eqref{eq:oracle} and outputs its bit; set $p_j=\Pr[\mathsf{Hyb}_j=1]$.

To interpolate between $\mathsf{Hyb}_{i-1}$ and $\mathsf{Hyb}_i$, place the challenge $g$ in slot $i$. Sample independent uniform polynomials of degree at most $4q-1$ for earlier slots, and sample independent keys for later slots. Fixing these choices factors the permutation as
\[
 P_+=A_{\rm post} N_i A_{\rm pre},\qquad P_-=A_{\rm pre}^{-1}N_i A_{\rm post}^{-1},
\]
where $N_i\in\{\sR_g,\sL_g,\sD_g\}$ is the $i$-th round involution and the known maps $A_{\rm pre},A_{\rm post}$ depend only on the other slots. Controlled on the direction bit, $\mathcal B_i$ applies the appropriate pre- and postprocessing on a scratch copy of the input. In both directions, $N_i=N_i^{-1}$ evaluates a single forward XOR call to $g$ (after conjugating $\sD_g$ by $M(x,y)=(x+y,y)$ if needed). Copying out the result and uncomputing via~\eqref{eq:compute-xor-uncompute} simulates each block query in at most $2$ challenge calls, for at most $2q$ calls overall.

For any earlier slot $j<i$, the same factorization makes at most $2q$ queries to that table (with all other tables, including $g$, fixed). By Lemma~\ref{lem:zhandry-limited}, replacing each polynomial in turn by a truly uniform function does not change $\mathcal B_i$'s acceptance probability. Thus $\mathcal B_i$ accepts with probability $p_{i-1}$ on a keyed challenge and $p_i$ on a uniform challenge. Summing $|p_{i-1}-p_i|$ over $i=1,\ldots,r$ and applying~\eqref{eq:normal-form-advantage} to $\mathsf{Hyb}_r$ completes the proof.
\end{proof}
\section{Table Projections and Masked Sums}\label{app:reference-details}
The following estimates control sums of coefficients when an address or a table value is omitted from a path. The mask is shared by all paths in a list.
\subsection{Partial-Table Reflections, Mask Moments, and Graph Differences}\label{app:path-lists}\label{app:table-tools}
\paragraph{Consistent paths, word--blank reflections, and erasure.}
In the recurrence~\eqref{eq:feistel-normal-recurrence}, a path $(y_0,\ldots,y_{r+1})$ through $r\ge2$ tables prescribes $T_i(y_i)=y_{i-1}+y_{i+1}$ for $1\le i\le r$, with its endpoints fixing $y_0,y_1,y_r,y_{r+1}$. Consistency at any shared cell forces
\begin{equation}\label{eq:feistel-contact-difference}
 \Delta_i=0\quad\Longrightarrow\quad\Delta_{i+1}=\Delta_{i-1},
 \qquad \Delta_i=y_i+y_i'.
\end{equation}
By the reflection formula~\eqref{eq:one-cell}, on any numerical cell vector $v_R=\sum_y|y\rangle c_{R,y}$ with mean coefficient $b_R=2^{-n/2}\sum_y c_{R,y}$,
\begin{equation}\label{eq:unread-leakage}
 P_e^+v_R=|+\rangle b_R,\qquad
 (H_e-\Id)v_R=(|\bot\rangle-|+\rangle)b_R .
\end{equation}
More generally, when distinct histories collide onto the same surviving basis state $R$, orthogonality across distinct $R$ and Cauchy--Schwarz over compatible reconstructions $\pi\in\mathcal P(R)$ give
\begin{equation}\label{eq:row-reconstruction}
 \left\|\sum_R|R\rangle\sum_{\pi\in\mathcal P(R)}a_{R,\pi}\right\|^2
 =\sum_R\left\|\sum_{\pi\in\mathcal P(R)}a_{R,\pi}\right\|^2
 \le\sum_R|\mathcal P(R)|\sum_{\pi\in\mathcal P(R)}\|a_{R,\pi}\|^2 .
\end{equation}

\paragraph{Coefficient sums at a masked address.}
For an address map $\ell:X\to V$, define $(\mathsf{Row}_\ell c)(w)=2^{-n/2}\sum_{\ell(x)=w}c_x$. Write $a_f(t,r)=r+f(t)$ for the address produced by a uniform outer mask $f:V\to V$, and for a vector-valued array $c=(c_t(r))_{t,r\in V}$ set $\mu_t=2^{-n}\sum_r c_t(r)$ (row means), $d_t(r)=c_t(r)-\mu_t$ (centered entries), and $\mu=\sum_t\mu_t$.
\begin{lemma}[Sums at a masked address]\label{lem:feistel-shifted-rows}
Condition on a uniform mask $f:V\to V$ at a fixed set $D\subseteq V$. For every array $c$ fixed under this conditioning, the conditional moments satisfy
\begin{align}
 2^n\,\mathbb E\|\mathsf{Row}_{a_f}c\|^2
 &=2^n\|\mu\|^2+\sum_{a}\left\|\sum_{t\in D}d_t(a+f(t))\right\|^2
    +\sum_{t\notin D}\|d_t\|_2^2 ,\label{eq:feistel-shifted-all}\\
 \mathbb E\left\|\sum_{t\notin D}c_t(a+f(t))\right\|^2
 &=\left\|\sum_{t\notin D}\mu_t\right\|^2
    +2^{-n}\sum_{t\notin D}\|d_t\|_2^2 \qquad(a\in V\ \text{fixed}).\label{eq:feistel-shifted-one}
\end{align}
In particular, if $\sum_{t,r}c_t(r)=0$, then
\[
 2^n\,\mathbb E\|\mathsf{Row}_{a_f}c\|^2\le \max(1,|D|)\|c\|^2,\qquad
 \mathbb E\left\|\sum_{t\notin D}c_t(a+f(t))\right\|^2\le\frac{1+|D|}{2^n}\|c\|^2 .
\]
\end{lemma}
\begin{proof}
The unexposed entries of $f$ remain independent and uniform, so at each fixed $a$ the vectors $d_t(a+f(t))$ for $t\notin D$ are independent with mean zero and their variances add. In~\eqref{eq:feistel-shifted-all}, the deterministic part is $\mu+\sum_{t\in D}d_t(a+f(t))$; summing its squared norm over $a$ cancels the cross term because every $d_t$ has row sum zero, establishing both identities. When $\mu=0$, applying Cauchy--Schwarz to the $|D|$ exposed rows bounds~\eqref{eq:feistel-shifted-all}, while $\sum_{t\notin D}\mu_t=-\sum_{t\in D}\mu_t$ and $2^n\|\mu_t\|^2\le\|c_t\|_2^2$ bound~\eqref{eq:feistel-shifted-one}.
\end{proof}

\paragraph{Word differences on a graph and weighted Schur bound.}
\begin{lemma}[Vertex assignments with prescribed XOR differences]\label{lem:feistel-graph-differences}
Let $G=(V_G,E_G)$ be a finite undirected multigraph with edge labels $\delta_e\in V^d$ ($d\ge1$) and fixed values $z_v^*\in V^d$ on a subset $S\subseteq V_G$, leaving $t=|V_G\setminus S|$ free vertices and $c$ connected components disjoint from $S$. Define
\[
 Z_\delta=\bigl\{(z_v)_{v\in V_G}\in(V^d)^{V_G}:
  z_v=z_v^*\ (v\in S),\ z_u+z_w=\delta_e\ (e=uw\in E_G)\bigr\}.
\]
Then $|Z_\delta|\in\{0,2^{ndc}\}$. Equivalently, for independent uniform values on $V_G\setminus S$, all edge constraints hold with probability either $0$ or $2^{-nd(t-c)}$.
\end{lemma}
\begin{proof}
Choose a spanning tree in each connected component, so its edge labels determine every vertex value from a chosen root. Consistency holds if and only if every cycle sums to zero and paths between fixed vertices match their prescribed differences (in particular, loops must carry label zero and parallel edges must agree). When consistent, exactly one root value in each of the $c$ unfixed components is free, giving $2^{ndc}$ solutions and probability $2^{ndc}/2^{ndt}=2^{-nd(t-c)}$.
\end{proof}
For a nonnegative symmetric matrix $K$, positive weights $\zeta_x$, and a vector-valued array $c$ with norms $a_x=\|c_x\|$, summing $2a_xa_y\le a_x^2\zeta_y/\zeta_x+a_y^2\zeta_x/\zeta_y$ over both orientations gives the \emph{weighted Schur bound}
\begin{equation}\label{eq:weighted-schur}
 \langle c,Kc\rangle\le\sum_{x,y}K_{xy}a_xa_y
 \le\sum_x a_x^2 (K\zeta)_x/\zeta_x .
\end{equation}\par
\section{The Five-Round Encoding}\label{app:five-geometry}
We give the construction for Proposition~\ref{prop:five-summary}. Use the path coordinates in~\eqref{eq:five-again} and the averaging rule in~\eqref{eq:join}.

\subsection{Restrictions on matching coefficients}\label{sec:five-cuts}
To bound ties by independent word equations, we first exclude equalities forced by the endpoints. For instance, the middle value is
\[
             d_i=\ell_i+z_i+f(t_i)+g(b_i).
\]
If $t_i=t_j$ and $b_i=b_j$, both random words cancel from $d_i+d_j$. The equality $d_i=d_j$ could then be forced by the endpoints alone. We first restrict the matching using only public information, and then test the masked lists. Both steps set coefficients to zero without renormalizing them.

Use the output-row surplus $\Rep$ from~\eqref{eq:surplus} on all records, including those rejected by the following tests.

\begin{definition}[Public tests]\label{def:public}
In a matching written as $((t_i,\ell_i),(b_i,z_i))$, require
\begin{enumerate}
\item every output row $b$ has multiplicity at most two,
\item the triples $(t_i,b_i,\ell_i+z_i)$ are distinct,
\item the targets $w_{ij}=(t_i,\ell_i+z_i+z_j)$ are distinct over ordered pairs $i\ne j$ with $b_i=b_j$.
\end{enumerate}
\end{definition}
The first test bounds the number of slots we can name from a row. The second removes the forced equality above. The third controls solutions $x_*=(t_*,\ell_*)$ to $a_*+d_i=v_j$. When $t_*=t_i$ and $b_i=b_j$, the masks cancel, leaving exactly $x_*=w_{ij}$. We allow at most one such ordered pair for each $x_*$.

\begin{lemma}[Cost of the public tests]\label{lem:public}
At any publicly allowed parent of size $k\le h$ and a specified missing input, the number of excluded answers, including already used outputs, is at most
\begin{equation}\label{eq:public-count}
             K(I)=C\big(h+h^2+2^n \Rep(I)\big).
\end{equation}
For each allowed matching, the probability over $f,g$ of any tie within the lists $a_i$, $v_i$ or $d_i$ is $O(h^2/2^n)$.
\end{lemma}
\begin{proof}
There are $k$ used answers. On a parent passing the first test, exactly $\Rep(I)$ rows are doubled, excluding another at most $2^n\Rep(I)$ answers. For the second test, matching a particular old triple fixes $b$ and $z$. For the third test, a new pair has one old mate. The choice of that mate fixes $b$. Choosing an old target and an orientation then fixes $z$. The two orientations of the new pair cannot have the same target, by distinctness of inputs. There are at most $k$ mates and $2\Rep(I)\le k$ old targets. This proves \eqref{eq:public-count}.

Each proposed tie is a word equation on independent $f$ and $g$ entries. A first-address tie at equal input keys or a terminal tie at equal output keys is impossible. A middle-value tie with both keys equal violates the triple test. In every other case a nonzero equation costs $1/2^n$. Sum over pairs.
\end{proof}

Fix the masks. A \emph{tie} is a repetition in one of the three lists $(a_i)_i,(d_i)_i,(v_i)_i$. A tie in the first or third list is a shared table address. A tie in the second list is a repeated value and requires a shared cell only when the corresponding middle addresses coincide.

\begin{definition}[Admitted five-round matching]\label{def:five-admitted}
A matching is admitted if it passes Definition~\ref{def:public} and satisfies one of the following conditions.
\begin{enumerate}
\item The lists of $d_i$ and $v_i$ are simple, and every $a_i$ has multiplicity at most two.
\item The lists of $a_i$ and $v_i$ are simple and the list of $d_i$ has one double occurrence, all remaining entries being distinct.
\item The lists of $a_i$ and $d_i$ are simple and the list of $v_i$ has one double occurrence, all remaining entries being distinct.
\end{enumerate}
A matching with three simple lists is called clean.
\end{definition}
Deletion preserves admission. Each public constraint is inherited by subsets, and deletion can only remove a repeated entry or leave its multiplicity unchanged. In the first case several disjoint pairs may share first addresses. Indeed a single equation $f(t)+f(t')=\ell+\ell'$ can force several such ties. Charging $2^{-n}$ separately for each pair would require independence that need not hold.

\subsection{Admissible contacts}\label{sec:five-blocks}
A \emph{block} fixes the sets of first addresses $A$, middle values $\Dcal$ and visible terminal addresses $\Vcal$ and one of the realizations below. It leaves open the numerical words on the wires and the assignment of labels to arms. All covers within a block use the same wires. Their translation projectors can therefore be compared by \eqref{eq:join}.

For an ordinary cover, assign a source matching to its actual triples and write $t_i,b_i$ on their edges. This is injective, since these differences and the assigned labels recover all the endpoints. Set the other coefficients in that copy to zero. Repetitions change the set of covers and the lift of their coefficients as follows.

\paragraph{Stars at first addresses.}
Use every $d$ and $v$ once and every $a$ at least once. The arms incident to $s_a$ form a star. Write $\omega_d$ for the contribution of arm $d$ to the frequency at its first wire. The balance equation \eqref{eq:balance} becomes
\begin{equation}\label{eq:charge}
 \omega_d=\lambda_{u_d}+\lambda_{c_{a+d}},\qquad
                \lambda_{s_a}=\sum_{d\text{ at }a}\omega_d .
\end{equation}
Call $\omega_d$ the charge of the arm. When a marked arm is removed, the remaining frequency must determine whether its first wire is still occupied.

Require the charges at each star to be linearly independent over $\F$. This says precisely that every nonempty subset has nonzero sum. After any deletions, the remaining sum is zero exactly when the star is empty. In particular $\lambda_{s_a}\ne0$ before deletion, so a first read leaves the centered word unchanged by \eqref{eq:one-cell}.

The source has at most two arms per star. The denominator counts every possible multiplicity satisfying independence. A test on the total alone would allow a competing star with charges $\xi,\xi,\eta$ for $\xi,\eta\ne0$. The sum is $\eta$, but removing the arm of charge $\eta$ leaves two arms whose sum is zero. We would lose the information that the first cell is still in use.

\paragraph{A repeated middle value.}
Two paths may read different cells storing the same $d$ or read the very same cell. The actual cipher permits both. Include both terms in the map.
\begin{enumerate}
\item For separate reads label the copies of the repeated value. With multiplicities $m_d$ there are $s=\prod_d m_d!=2$ labelings. Copy each coefficient to all labelings with factor $1/s$ and use the ordinary singleton covers on labeled wires. After the distinct-address projection, erase the labels. A numerical table has exactly $s$ possible labelings, so the norm $\sqrt s$ of erasure cancels the duplication norm $1/\sqrt s$.
\item For a shared read use one center per distinct value. The double center is determined by
\[
           d_0=\xorsum A+\xorsum\Vcal+\xorsum\Dcal ,
\]
where each set is summed once, without repetitions. Indeed summing $a_i+v_i=d_i$ cancels the two occurrences of $d_0$. Attach its two arms at the same $u_{d_0}$ and apply the tree rule.
\end{enumerate}
For both types and for the terminal types below, impose $\lambda_{s_a}\ne0$ at every first wire as a common projection after averaging. On an ordinary singleton it agrees with \eqref{eq:charge}.

\paragraph{A repeated terminal.}
For the visible part the double location is $v_0=\xorsum A+\xorsum\Dcal+\xorsum\Vcal$. Glue two arms at $c_{v_0}$, average the covers and keep the nonzero frequency of this common value. Its zero frequency needs a separate term. If we simply discarded it, a later read at that address could lose an entire component of the answer.

\subsection{The hidden terminal value}\label{sec:five-hidden}
Consider just the two arms of the terminal pair. With their common value $c$ the path transform puts coefficient $1/2^{n/2}$ on each choice
$u=b+c,\ u'=b'+c,\ s=t+u,\ s'=t'+u'$. Taking $\bra+$ on $c$ leaves the map $K C_0$ given by
\begin{align}
 C_0\ket{t,t',b,b'}&=2^{-n/2}\ket{t,t',b+b'},\label{eq:common-mode}\\
 K\ket{t,t',\Delta}&=2^{-n/2}
            \sum_u\ket{t+u,u,t'+u+\Delta,u+\Delta} .\label{eq:four-wire}
\end{align}
Indeed $\Delta=b+b'=u+u'$ fixes $u'=u+\Delta$. The extra factor $2^{-n/2}$ comes from $\langle +\mid c\rangle$. The map $C_0$ is a coisometry, meaning $C_0 C_0^*=\Id$, because each $\Delta$ has $2^n$ preimages $(b,b')$. The second is the uniform lift of three differences on four wires. Its range projector averages simultaneous translation of all four. Replace the removed value by a blank. The algebra $H\ket\bot=\ket+$ will restore it when needed.

Only the singleton terminal set $S$ of size $k-2$ is visible in this description. The four wires on addresses $a,a'$ and centers $d,d'$ must satisfy
\[
                        a+a'=d+d' .
\]
There are two possible orientations of this component, pairing $a$ with $d$ or with $d'$. Each predicts a common terminal, respectively $a+d$ or $a+d'$. An orientation is possible if its prediction is outside $S$.

\subsection{Normalization of the Cover Average}\label{sec:average-block}
In a reduced cover the four-wire component has the same translation subspace for either orientation. The two orientations can, however, assign different edge differences to~\eqref{eq:common-mode}. We separate the index of a subspace in the average from the assignments that contribute its coefficient.

\begin{definition}[Cover indices]\label{def:cover-index}
For a fixed block, let $\mathcal C$ be its set of covers as specified in Appendix~\ref{sec:five-blocks}. Separate middle reads use labeled copies of the middle value. In a reduced block an index $\pi$ consists of the four wires of the hidden component and the singleton triples on the remaining wires. Let $\mathcal O_\pi$ be the set of orientations of those four wires predicting an address outside $S$. Exclude a reduced index if $\mathcal O_\pi$ is empty. For every other block set $\mathcal O_\pi=\{1\}$.
\end{definition}

For $\pi\in\mathcal C$ and $o\in\mathcal O_\pi$, let $z_{\pi,o}$ be the lifted source vector. The lift uses the factor $1/s$ for each labeled copy in separate middle reads, the shared tree for a common center, and $KC_0$ for a hidden terminal. The visible terminal uses the nonzero frequency of its common word. An assignment with no admitted source has coefficient zero. In particular the source multiplicity bound on first addresses applies to $z_{\pi,o}$, while the permitted competing stars are determined by~\eqref{eq:charge} and independence.

\begin{definition}[Sector average]\label{def:sector-average}
For a cover $\pi$, $P_\pi(\lambda)$ tests the balance condition~\eqref{eq:balance} on each component. In a first-address block it also tests independence of the charges in~\eqref{eq:charge} at each star. In a visible terminal block it additionally requires $\lambda_{c_{v_0}}\ne0$. Put
\[
 \mathcal C_\lambda=\{\pi\in\mathcal C:P_\pi(\lambda)=1\},
 \qquad r(\lambda)=|\mathcal C_\lambda|.
\]
For $r(\lambda)>0$ define the row
\begin{equation}\label{eq:sector-average}
 A_\lambda z=\frac1{r(\lambda)}
    \sum_{\pi\in\mathcal C_\lambda}\sum_{o\in\mathcal O_\pi}
        \widehat z_{\pi,o}(\lambda).
\end{equation}
For $r(\lambda)=0$ set $A_\lambda=0$.
\end{definition}

For the middle and terminal blocks the common centering $\prod_{a\in A}P^\perp_{s_a}$ acts on the result of~\eqref{eq:sector-average}. It is separate from $P_\pi$ and leaves the count $r(\lambda)$ unchanged. In particular the vector before centering still has the full range of first-wire frequencies allowed by the component tests. We use this order in~\eqref{eq:center-pin}.

\begin{lemma}[Normalization by active covers]\label{lem:sector-normalization}
Equation~\eqref{eq:sector-average} agrees with~\eqref{eq:join} on the vectors $z_\pi=\sum_{o\in\mathcal O_\pi}z_{\pi,o}$. As a row on the direct sum of the orientation coordinates at $\lambda$, for $r(\lambda)>0$ it satisfies
\begin{equation}\label{eq:sector-norm}
 \norm{A_\lambda}^2=
 \frac{\sum_{\pi\in\mathcal C_\lambda}|\mathcal O_\pi|}{r(\lambda)^2}
 \le \frac{2}{r(\lambda)} .
\end{equation}
For a nonempty active set outside reduced blocks the squared norm is $1/r(\lambda)$.
\end{lemma}
\begin{proof}
For a hidden component, both orientations translate the same four wires together. By~\eqref{eq:balance}, the frequency test for that component therefore depends only on the sum of the four frequencies. All singleton tests are unchanged. Thus $P_\pi$ acts on the sum of the orientation contributions, and substitution in~\eqref{eq:join} gives~\eqref{eq:sector-average}. In every other block there is just one contribution per index. Each active coordinate has row entry $1/r(\lambda)$, including coordinates whose source value happens to vanish. Summing the squared entries proves~\eqref{eq:sector-norm}, since there are at most two orientations.
\end{proof}

In particular, for a fixed active hidden component with two possible orientations, a marked arm can select only one of them. If its coefficient is $z$ and the other is zero, the contribution is $z/r(\lambda)$. A further division by two would halve the terminal mean restored in Lemma~\ref{lem:recombine}.

\paragraph{The closed encoding.}
For each realization perform the following operations from left to right,
\[
 \text{matching}
   \xrightarrow{\text{assign}} \text{differences}
   \xrightarrow{\text{lift}} (z_\pi)_\pi
   \xrightarrow{\mathsf{Avg}} \text{wires}
   \xrightarrow{\text{route}} \text{partial tables}.
\]
The assignment includes the source tests. The lift includes \eqref{eq:common-mode} for a hidden terminal. Apply the common first-wire projections where specified. To route, return to numerical wires and keep only assignments in which distinct centers occupy distinct addresses. Write $T_2(u_d)=d$, put the first and visible terminal values in their named cells, and leave everything else blank. Erase temporary labels on repeated middle values as described above.

We impose distinctness \emph{after} averaging. Distinctness is a test on numerical center addresses. The averaging acts on frequencies. We may commute the distinctness test with projections on first wires and with other numerical address tests, which is all we need.

Let $W_5$ be the sum of the preceding numerical terms with their blanks and outer registers.
\begin{lemma}[Closed five-round map]\label{lem:five-static}
The map $W_5$ sends the empty matching to the real prior. On original arrays of sizes at most $h$,
\[
              \norm{W_5|_{\R_{\le h}}}^2\le 1+C h^2/2^n .
\]
For fixed masks the norm is bounded by an absolute constant.
\end{lemma}
\begin{proof}
The largest domain of a numerical table has size $k$, the external degree. A first tie decreases only the first size, a shared middle read decreases only the second size, and the two terminal terms decrease only the third size, by one or two. When all three sizes are $k$ the multiset of middle values distinguishes separate equal-value reads from the clean case. Thus the different types and degrees are orthogonal. Within a type the numerical tables determine the address and value sets used for averaging. The only label erasure is the one already bounded for separate reads.

The tree lifts are isometries and the common first projections are contractions. By Lemma~\ref{lem:sector-normalization} the averaging row has squared norm at most one on ordinary blocks and at most two on reduced blocks. Only a tied source can contribute to a reduced block or to two realizations. Hence the extra squared norm is at most a constant times the squared mass of the tied sources. By \lem{lem:public} such columns have total expected squared weight $O(h^2/2^n)\norm c^2$. This proves the estimate using \eqref{eq:private-average}. The empty lists have a single empty cover of coefficient one.
\end{proof}
\section{Insertion and the Marked Arm}\label{sec:five-mark}
Fix $x_*=(t_*,\ell_*)$, $p=(+,x_*)$ and $a_*=\ell_*+f(t_*)$. In the five-round opening we assume $m_h=h+3\le 2^{2n/5}/4$. There are two ways to describe a recorded query, as in \eqref{eq:defect}. We can read the closed average of the child. Or we can remove the marked edge, take the parent average, and insert the prescribed answer.

\paragraph{An isolated arm.}
Consider the forward query at $(1,0)$ with $f=g=0$ in \secname{sec:five-geometry}. It occurs in the left matching. Its path must use $a_*=0$, and the first table gives $T_1(0)=0$, hence $u=1$. The second table gives $d=1$ and therefore $v=1$. Finally $T_3(1)=0$ gives the answer $(1,1)$.

Only the left assignment pairs $a_*=0$ with the required middle value $d=1$. To read the mark we compare the average over both assignments with the average restricted to this partner.

\subsection{Insertion into the parent}
Fix an admitted child containing $x_*\mapsto y=(b,z)$. Delete this edge and apply the closed encoding to the resulting parent. Work in a numerical term of the parent, with partial tables $T_1,T_2,T_3$. Put $v=z+g(b)$ and $d=a_*+v$. The marked path through a proposed middle address $u$ prescribes
\begin{equation}\label{eq:marked-prescriptions}
 T_1(a_*)=t_*+u,\qquad T_2(u)=d,\qquad T_3(v)=u+b .
\end{equation}
Let $j(u)$ be the number of these three cells absent from the parent. Write $R[u]$ for the partial tables obtained from the parent row $R$ by adjoining these prescriptions whenever they agree with every present cell.

\begin{definition}[Marked insertion]\label{def:insert-five}
Let $\mathcal U(R)$ consist of the $u$ for which~\eqref{eq:marked-prescriptions} agrees with the parent and $j(u)\ge2$. The insertion for $x_*\mapsto y$ acts on the parent by
\begin{equation}\label{eq:marked-sum}
 \ket R\longmapsto \sum_{u\in\mathcal U(R)}2^{n(1-j(u)/2)}\ket{R[u]} .
\end{equation}
The map $W_5^p$ applies this insertion to the encoded parent for each admitted child recording $p$, and vanishes on all other records.
\end{definition}
The factor in~\eqref{eq:marked-sum} is the ratio $w(k+1,m+j(u))/w(k,m)$ from~\eqref{eq:feistel-first-contact-match}. With three new cells, every unused $u$ contributes $2^{-n/2}$. With two new cells, the coefficient is one and the old cell specifies the possible addresses. A present first cell forces $u=t_*+s_{a_*}$, and a present terminal forces $u=b+c_v$. When both end cells are new, a present middle cell is allowed precisely at an address already storing $d$. In this last case the sum also includes every fresh middle address. This accounts for both realizations of a repeated middle value.

If an unrelated terminal is hidden, admission requires its actual address to differ from $v$. An alternative orientation can still predict $v$. We therefore keep the full parent average~\eqref{eq:sector-average} and its original denominator. Appendix~\ref{sec:five-terminal} treats the resulting difference. All unqueried cells retain their parent projections.

\begin{lemma}[Marked norm and answer]\label{lem:marked5}
For fixed masks the marked map has bounded norm on arbitrary matching arrays. It satisfies $A_s W_5^p=W_5^p\Lambda_s$.
\end{lemma}
\begin{proof}
Fix $x_*,y$. For a given pattern of new cells the numerical path is read back in order, and erasing its new cells recovers the parent partial tables. In the uniform sum, the different $u$ choices are orthogonal and their total squared factor is at most one. For a determined $u$ the map is a partial injection. The parent's bound in \lem{lem:five-static} applies to each fixed-answer source restriction. There are only constantly many patterns and parent types. Adding their outputs costs a constant by Cauchy--Schwarz. For different $y$ the numerical paths give different answers, so their ranges are orthogonal. This proves both assertions.
\end{proof}

\subsection{The cost of changing the partner}
An assignment specifies which middle value $d$ belongs to the arm at $a_*$. Call the corresponding center the \emph{partner} of the first wire on that arm. There is a simple numerical test for a prescribed partner,
\begin{equation}\label{eq:pin}
                    s_{a_*}+u_d=t_* .
\end{equation}
Write $Q_d$ for the orthogonal projection onto this equality. We call the condition a pin. Before any frequency cuts, every source containing the prescribed arm satisfies the pin.

Let $L$ be a proposed component through $s_{a_*}$ that leaves $u_d$ outside it. Translate all the wires in $L$ by $\delta$ using $T_{L,\delta}$, and set $P_L=2^{-n}\sum_\delta T_{L,\delta}$. Each nonzero shift takes the pin to a disjoint numerical condition. Thus
\[
 Q_d T_{L,\delta}Q_d=\ind_{\{\delta=0\}}Q_d .
\]
Averaging, then using $\|P_L Q_d\|^2=\|Q_d P_L Q_d\|$, gives
\begin{equation}\label{eq:overlap}
         Q_d P_L Q_d=2^{-n} Q_d,\qquad
         \norm{P_L Q_d}=\norm{Q_d P_L}=2^{-n/2}.
\end{equation}
This is the angle between the pinned subspace and the space invariant under translation of $L$. It holds for every vector on the pin, including arbitrary superpositions of table entries.

\paragraph{The angle in the two-cover example.}
The two covers pair $s_0$ with $u_1$ and $u_2$, respectively. For the prescribed input the left cover has $s_0+u_1=1$. The right component translates $s_0,u_2,c_2$ together. It leaves $u_1$ alone. Of its $2^n$ translations only one preserves the pin. Even if both covers are active on some frequencies, only a fraction $1/2^n$ of the squared norm of a pinned vector can lie in this competing translation space.

\paragraph{Local descriptions at the mark.}
The number of complete covers might be large. To use \eqref{eq:overlap} we need to count only the different components incident to $s_{a_*}$. A local description $L$ specifies this component and its assignment. In a hidden component it includes the possible orientations. Say it \emph{allows} a center $d$ if an arm in that assignment, or in one of those possible orientations, pairs $a_*$ with $d$. For separate reads, index a center by $(d,j)$ where $d$ is the stored value and $1\le j\le m_d$ labels its copy. In formulas for a specified partner such as $Q_d$ or $h_d$, we suppress $j$ when there is no ambiguity. The terminal $v=a_*+d$ always uses the value $d$. A component can contain both wires yet omit the arm pairing them. \secname{sec:five-terminal} treats the two cases where this can happen.

At a fixed sector let $\widehat z_\pi^{[d]}$ denote the part of the orientation sum $\sum_{o\in\mathcal O_\pi}\widehat z_{\pi,o}$ in~\eqref{eq:sector-average} supplied by sources with actual marked partner $d$. It vanishes unless $\pi$ allows $d$. The two counts and the restricted average are
\[
 \begin{gathered}
 r=\#\{\text{active covers}\},\qquad
 r_d=\#\{\text{active covers allowing }d\},\\
 h_d=\frac1{r_d}\sum_{\pi\ {\rm active}}\widehat z_\pi^{[d]}.
 \end{gathered}
\]
Set $h_d=0$ if $r_d=0$. We also use $h_d$ for the vector over all sectors. The two averages we want to compare are
\[
      \underbrace{\sum_d(r_d/r)h_d}_{\text{all covers}}
          \qquad\text{and}\qquad
      \underbrace{\sum_d h_d}_{\text{first specify the partner}} .
\]
For a source with actual partner $1$ in the first sector of Example~\ref{ex:two-sectors}, $r=2$ and $r_1=1$. The full average takes half its coefficient. In the second sector $r=r_1=1$, and the two averages agree. Thus a difference requires an active description omitting the actual partner.

\begin{lemma}[Cost of forgetting the marked partner]\label{lem:omit}
Suppose each local description allows at most $K$ partners for fixed $K$. Distinct descriptions may allow the same set. Using the counts above, on every sector
\begin{equation}\label{eq:omit}
 \norm{\sum_d (r_d/r)h_d-\sum_d h_d}^2
   \le C_K\sum_d\ \sum_{\substack{L\ {\rm active}\\L\ {\rm omits}\ d}}\norm{h_d}^2 ,
\end{equation}
with the zero convention for $r=0$. In the sum on the right, distinct local descriptions are counted once, regardless of how many completions they have.
\end{lemma}
\begin{proof}
Assume $r>0$. Let $l$ count the distinct active descriptions. For each partner with $r_d>0$ let $a_d$ count the descriptions allowing it and $o_d=l-a_d$ the ones omitting it. We have $\sum_d a_d\le Kl$, since each description allows at most $K$ partners. Also $a_d\ge1$ on this list.

Only partners with $o_d>0$ contribute to the difference. Cauchy--Schwarz with weights $o_d$ gives
\[
 \norm{\sum_d(1-r_d/r)h_d}^2
 \le \left(\sum_{o_d>0}\frac{(1-r_d/r)^2}{o_d}\right)
                 \left(\sum_d o_d\norm{h_d}^2\right).
\]
The second factor is the desired sum. In the first factor bound the numerator by one. Since $l=o_d+a_d$,
\[
        \sum_{o_d>0}\frac1{o_d}
        =\frac1l\sum_{o_d>0}\left(1+\frac{a_d}{o_d}\right)
        \le\frac2l\sum_d a_d\le2K .
\]
Thus $C_K=2K$ works even when different descriptions have very different numbers of completions.
\end{proof}

Summing the right side over sectors for a fixed description costs at most $\norm{P_Lh_d}^2$, because every such sector is invariant under its component translation. When $Q_dh_d=h_d$ and $L$ leaves $u_d$ fixed, this is $\norm{h_d}^2/2^n$ by \eqref{eq:overlap}. The restricted averages satisfy
\begin{equation}\label{eq:group-norm}
                   \sum_d\norm{h_d}^2\le C\norm{\text{source}}^2 .
\end{equation}
Indeed each restricted row is contractive on its own actual-partner inputs, disjoint across $d$, with at most the constant orientation factor. After the distinct-address projection the pins for different centers are disjoint since $s_{a_*}+t_*$ gives a unique numerical address. For repeated-value labels apply this observation before their bounded erasure.

\paragraph{Preservation of the prescribed difference.}
Numerically, $Q_d$ multiplies by the indicator in \eqref{eq:pin}. In Walsh coordinates it averages with character signs over the line on which both $\lambda_{s_{a_*}}$ and $\lambda_{u_d}$ increase by the same word. Each translation test containing both wires in one component is constant along this line. The restricted averaging denominator therefore commutes with the pin whenever all its other eligibility tests are constant on that line. More explicitly, on this line with parameter $\gamma\in V$, the pin acts on a coefficient function $z$ by
\[
          (Q_d z)_\gamma=\chi_\gamma(t_*)2^{-n}
                      \sum_{\gamma'\in V}\chi_{\gamma'}(t_*)z_{\gamma'} .
\]
It follows both that the magnitudes of a pinned vector are flat along this line and that extracting the pin is a single normalized Fourier row.

\paragraph{Order of operations.}
For middle and terminal ties put $F=P^\perp_{s_{a_*}}$, the common first-cell centering. Use $\widetilde h_d$ for the restricted vector \emph{before} $F$. At a true prescribed arm the raw tree satisfies the pin and the other tests commute with it, hence
\begin{equation}\label{eq:center-pin}
    Q_d\widetilde h_d=\widetilde h_d,\qquad
    (HF-\Id)\widetilde h_d=-P^+_{s_{a_*}}\widetilde h_d .
\end{equation}
The order matters. Centering a single wire may spread a vector beyond the pin. We therefore use \lem{lem:omit} and \eqref{eq:overlap} on the uncentered vectors, then apply $F$ to both sides by contraction. At the physical read $H$ fixes the centered part. This proves the second identity of \eqref{eq:center-pin} and leaves only the mean to estimate. For first-address stars the frequency test depends on the cover. We next show how to release just the constraint on the marked arm.

\subsection{First-address stars and the recovered parent}\label{sec:star}
The difficulty in a star is that deleting a prescribed arm might leave the first address present or remove it altogether. The appropriate parent average depends on which of these happened.

\paragraph{The number of relevant arms.}
In a first-address block, including the clean case, put
\begin{equation}\label{eq:candidates}
      m(a_*)=|\{d\in\Dcal:a_*+d\in\Vcal\}| .
\end{equation}
For a first star we have to specify a subset of these $m(a_*)$ candidates. To use \lem{lem:omit} with an absolute constant, we need to control the blocks with many candidates. Each candidate can be named by two old slots, one providing $d$ and one providing $v$.

Suppose these nominations give $j$ independent word equations. The squared cost of naming their slots and imposing them is at most $h^{2j}/2^{nj}$. By \eqref{eq:scale} this gives query exponent $j/(2j+2)$. To reach $2/5$ we need $j\ge4$. We can bound the number of candidates directly by the support of a basis of these equations. The argument uses the original matching, fixed before the masks are sampled. It applies whether the query is missing or recorded.

A candidate $d=d_j$ satisfies $a_*+d_j=v_k$ for some $k$. Substituting $d_j=a_j+v_j$ gives $a_*+a_j=v_j+v_k$, or equivalently
\begin{equation}\label{eq:nominate}
 f(t_*)+f(t_j)+g(b_j)+g(b_k)=\ell_*+\ell_j+z_j+z_k .
\end{equation}
Write $\nu$ for the binary rank of the coefficient rows of the satisfied equations with $j\ne k$.

\begin{lemma}[Large partner sets]\label{lem:many}
Fix a matching and masks for which the source is admitted with first-address type, including the clean case. Then $m(a_*)\le3+4\nu$. In particular, for a fixed publicly allowed source column of size at most $h$,
\[
        \Pr_{f,g}[\text{first-address type and }m(a_*)\ge16]
                         \le h^8/2^{4n}.
\]
\end{lemma}
\begin{proof}
If $j=k$, then $a_*=a_j$. This accounts for at most two candidates because first addresses on a source have multiplicity at most two.
Each mask entry is a word with coefficient zero or one. We count the distinct $j$ satisfying the equation for some $k$. Each such $j$ supplies only the candidate $d_j$.

\textit{Basis equations involving the input mask.}
If $b_j=b_k$ and $t_j=t_*$, the row vanishes. The equality says $x_*=w_{jk}$, possible at most once by the third public test. If $b_j=b_k$ but $t_j\ne t_*$, the row is $f(t_*)+f(t_j)$. For a given $t_j$, all satisfied equations with this row have the same right side and hence the same target $w_{jk}$. Again there is at most one such pair. These $e$ nonzero rows are independent, since each has its own coordinate $f(t_j)$.

\textit{Output keys in the remaining basis equations.}
Extend these $e$ rows to a basis of the satisfied rows. Each of the other $\nu-e$ basis rows uses two output keys. Every satisfied row uses only keys occurring in this basis, since addition cannot create a new coordinate. If $b_j\ne b_k$, the key $b_j$ must therefore lie in a set of size at most $2(\nu-e)$. At most two slots occupy each output row. We conclude that
\[
     m(a_*)\le
       \underbrace{2}_{j=k}
       +\underbrace{1}_{\text{zero row}}
       +\underbrace{e}_{\text{input only}}
       +\underbrace{4(\nu-e)}_{\text{two output keys}}
       \le 3+4\nu .
\]
Rank at most three gives at most $15$ candidates. Otherwise choose four independent equations among at most $h^2$ ordered nominations. Each fixed system holds with probability $2^{-4n}$ under the original independent masks. A union bound proves the claim.
\end{proof}
Thus $16$ candidates suffice to force four independent equations. Since $m_h^5\le 2^{2n}$ in our range,
\begin{equation}\label{eq:rankfour}
           m_h^8/2^{4n}=(m_h^3/2^{2n})(m_h^5/2^{2n})\le m_h^3/2^{2n} .
\end{equation}
On these exceptional blocks use the bounded full map and the marked insertion on the restricted source. On every remaining block the star at $a_*$ is determined by a subset of at most $15$ candidates. This bounds its number of descriptions by $2^{15}$ and the number of partners per description by $15$. The rest of the cover can have any number of completions.

\paragraph{Recovering the first domain.}
Fix an arm with center $d$ and terminal $v=a_*+d$. Restrict to covers containing it. Call the average \emph{strict} if it retains the independence test on all charges. Call it \emph{relaxed} if the remaining charges must be independent but the charge of $d$ is free. All other tests are unchanged. Put
\begin{equation}\label{eq:rho}
             \rho=\lambda_{s_{a_*}}+\omega_d
                  =\sum_{e\ne d\text{ at }a_*}\omega_e .
\end{equation}
The residual frequency $\rho$ determines whether $a_*$ remains after deletion in every relaxed cover. If $\rho=0$, independence forces the remaining set to be empty. Otherwise the first wire stays, with frequency $\rho$. The independence condition in Appendix~\ref{sec:five-blocks} excludes a nonempty subset with vanishing sum, such as $\xi+\xi$.

As we vary $\lambda_{s_{a_*}}$ and $\lambda_{u_d}$ by the same amount along the pin line, $\omega_d$ varies by that amount too. Thus $\rho$ and all the relaxed tests stay fixed. The relaxed average preserves the pin. The strict average may remove a few frequencies along the line.

\begin{lemma}[Deleting a first arm]\label{lem:firstarm}
For a recorded input, in wire coordinates before testing distinct addresses, the relaxed average for each specified arm equals insertion into the corresponding full parent average. After testing distinct addresses and routing to tables, the squared error in replacing the closed average by the sum of these insertions is $O(2^{-n}+h^8/2^{4n})\norm c^2$ on first-address sources.
\end{lemma}
\begin{proof}
\textit{The relaxed average.}
Fix a parent frequency $\rho$ at $s=s_{a_*}$ and give the answer word $b$ frequency $\beta$. For a new first address, supply a uniform first word, so $\rho=0$. Inserting the arm on these two registers gives
\[
    2^{-n}\sum_{s,b}\chi_\rho(s)\chi_\beta(b)
                    \ket{s,t_*+s,b+t_*+s}.
\]
To take its coefficient at frequencies $(\lambda_s,\lambda_u,\lambda_c)$, multiply by the three characters and sum. The sum over $b$ requires $\lambda_c=\beta$. The sum over $s$ requires $\lambda_s+\lambda_u+\lambda_c=\rho$. The remaining sign is $\chi_{\lambda_u+\lambda_c}(t_*)$. With $\gamma=\lambda_u+\lambda_c$ this gives
\begin{equation}\label{eq:insert-frequency}
  (\lambda_{s_{a_*}},\lambda_{u_d},\lambda_{c_v})
        =(\rho+\gamma,\beta+\gamma,\beta),\qquad
        \text{coefficient }2^{-n/2}\chi_\gamma(t_*)\quad(\gamma\in V).
\end{equation}
The free word $\gamma$ is exactly the marked charge $\omega_d$.

For a fixed output sector, delete $d,v$ and keep the first wire exactly when $\rho\ne0$. Equation~\eqref{eq:rho} and the independence of the remaining charges give an active parent cover. Conversely, insert the arm into any active parent cover, creating the star when $\rho=0$. These two operations are inverse. This matches the denominators, including covers whose source is zero. The coefficient calculation matches the numerators. Finally, keeping distinct child addresses enforces every old distinctness test as well.

\textit{Cost of restoring independence.}

Take $m(a_*)<16$. Consider one Walsh line in \eqref{eq:insert-frequency} with $r$ relaxed active copies. At each $\gamma$ let $l_\gamma$ of them fail the restored independence test. A cover fails exactly when $\gamma$ lies in the span of the remaining charges. There are at most $2^{15}$ such frequencies for each cover, hence $\sum_\gamma l_\gamma\le 2^{15} r$. The relaxed row gives every copy weight $1/r$. The strict row gives the surviving copies weight $1/(r-l_\gamma)$ if any survive, and zero otherwise. Squaring their difference $R_\gamma$ entry by entry gives
\begin{equation}\label{eq:rowchange}
 \norm{R_\gamma}^2=
 \begin{cases}
 l_\gamma/[r(r-l_\gamma)] & l_\gamma<r,\\
 1/r & l_\gamma=r
 \end{cases}
 \quad\Longrightarrow\quad
            \sum_\gamma\norm{R_\gamma}^2\le 2^{15}
\end{equation}
for $r>0$, since each term is at most $l_\gamma/r$. Every actual pinned input has equal magnitudes along the line, by the character formula for \eqref{eq:pin}. Multiplying by the changing rows therefore costs at most $2^{15}/2^n$ times its squared norm, summing over lines.

\textit{The full average.}
Apply \lem{lem:omit} to the strict restricted averages first. In each omitted projection replace them by the relaxed ones with the preceding error. A relaxed average preserves the pin, and every omitting star moves the first wire while fixing $u_d$. Use \eqref{eq:overlap} and \eqref{eq:group-norm}. The number of local descriptions and possible partners is bounded here, so adding the changes to the restricted averages also costs $O(1/2^n)$ squared. Use \lem{lem:many} on the remaining source and the bounded maps after distinctness. This proves the estimate.
\end{proof}

\begin{lemma}[An absent input hitting two old cells]\label{lem:negative}
On the same first-address types, for missing $x_*$ the squared mass that $a_*$ is present and $t_*+s_{a_*}$ is an old middle address is
\[
               O(h^2/2^{2n}+h^8/2^{4n})\norm{c^\Mis}^2 .
\]
\end{lemma}
\begin{proof}
Fix an old center $j$ and test $Q_j$. In the relaxed average restricted to covers containing that arm, the pin gives zero. It commutes with the average and the source contains no such input. Here the original amplitudes need not be flat along the Walsh line. Instead \emph{extracting} the pin is a single normalized Fourier row. For arbitrary input vectors $z_\gamma$ on the line, \eqref{eq:rowchange} gives
\[
 \norm{\frac1{2^{n/2}}\sum_\gamma\chi_\gamma(t_*)R_\gamma z_\gamma}^2
         \le \frac{2^{15}}{2^n} \sum_\gamma\norm{z_\gamma}^2 .
\]
The full average minus the strict containing average vanishes on sectors with no omitting star. This also applies when $j$ is no candidate and the containing average is zero. Partition the remaining sectors by one omitting star. Each part is in its translation range and has squared pin overlap at most $1/2^n$ by \eqref{eq:overlap}. There are constantly many parts at low $m(a_*)$. This bounds the squared cost for $j$ by $O(1/2^n)$ of the block norm squared.

Sum over at most $h$ centers and use $\Pr[a_*\in A]\le h/2^n$ at a missing input, since an equal input row cannot hit. These are block tests before the mask average. The numerical distinct-address test commutes with the pins. On the high-count blocks bound the union of the pins after this projection by one and apply \lem{lem:many} only once.
\end{proof}
\subsection{A repeated middle value}\label{sec:five-duplicate}
With a repeated middle value, the first and terminal addresses are simple. The center read by the marked arm is either a separate labeled copy or the single shared cell. Use the order of operations in \eqref{eq:center-pin} and keep the common first-wire projections at all other addresses.

\begin{lemma}[Deleting an arm at a middle tie]\label{lem:midtie}
At a middle tie, the uncentered restricted averages give the prescribed insertion after numerical routing. For separate reads of a value $d$ the insertion is the sum over the $m_d$ labels of $\widetilde h_{(d,j)}$ after routing and erasure. For a shared read there is a single $\widetilde h_d$. Replacing the closed average by the sum of these contributions with $F$ reapplied costs $O(h^3/2^{2n})\norm c^2$ squared on original arrays.
\end{lemma}
\begin{proof}
For separate reads the component of the mark is an ordinary two-edge tree. Removing it removes precisely the marked first and last addresses and its labeled center. Any active parent cover extends back, with one independent tree. In the Walsh basis a balanced inserted tree has zero total frequency and leaves all other balances unchanged. If the value at the mark has multiplicity $m_d$, then there are $m_d$ choices of its temporary label. Each produces $1/m_d$ of the routed parental insertion, since the duplication factors change from $1/s_{\rm parent}$ to $1/(m_d s_{\rm parent})$. Summing restores coefficient one.

For the shared read the XOR identity in Appendix~\ref{sec:five-blocks} identifies the double center. If this is the marked center, deleting the arm leaves the other arm attached there. Every parent cover has one such arm, which supplies the inverse construction. If the mark is elsewhere, delete its entire singleton component. In the first case prolong the parent's translation by setting the new wires to $s_{a_*}=t_*+u_d$ and $c_v=b+u_d$. Translating the old center translates both new wires by the same amount. Equivalently in Walsh coordinates their frequencies are added to the old center label when one restricts back to the parent. Hence the balance tests correspond exactly. In the second case the independent tree calculation applies. The distinct-address projection includes the old projection in either case.

There are at most $h$ possible singleton components through the marked wire and at most $h$ choices of the other arm at the known shared center. Every omitting component moves $s_{a_*}$ without $u_d$. The uncentered restricted groups preserve \eqref{eq:pin}, so \lem{lem:omit} and \eqref{eq:overlap} cost $O(h/2^n)$ squared on that block. Reapplying $F$ is contractive. Duplication and label erasure cancel in this estimate. Multiply by the original tie probability $O(h^2/2^n)$ from \lem{lem:public}.
\end{proof}
\section{Shared Terminal Values}\label{sec:five-terminal}
When two arms share a terminal cell, its value $c_v$ determines both middle addresses $b+c_v,b'+c_v$. If the marked arm belongs to the pair, the blank and centered components must recombine to give the prescribed numerical word. If it is a singleton, a competing assignment can translate both marked wires together and preserve their prescribed difference. In this case~\eqref{eq:overlap} does not apply. We make both comparisons on the uncentered vectors $\widetilde h_d$ of~\eqref{eq:center-pin} before restoring $F$.

\subsection{Inserting into the nonzero and zero frequencies}
First consider the visible term, with common terminal at the known $v_0$. For a mark on a singleton, delete its three wires, leaving the same double. For a mark on the double, delete its first and middle wires. The remaining arm is the unique parent arm at $v_0$. In both cases the covers containing the prescribed arm are in bijection with the parent covers. In the second case adding the arm sets $u=b+c_{v_0}$, $s_{a_*}=t_*+u$ and extends the parent's translation.

The same deletion can be followed through the zero-frequency term. In a reduced block let $S$ be the set of visible singleton terminals. Suppose the actual marked center is $d$ and $v=a_*+d\notin S$. Any four-wire component containing $s_{a_*},u_d$ permits the orientation pairing them, since its remaining two labels also sum to $v$. Deleting those two wires gives exactly the parental covers of
\[
           A\setminus\{a_*\},\qquad \Dcal\setminus\{d\},\qquad S\cup\{v\}.
\]
The singleton at $v$ in the parent determines the other two wires in the inverse construction.

\begin{lemma}[The common value at a marked double]\label{lem:recombine}
Restoring the blank by $H$ on the reduced term and leaving the centered visible term unchanged gives exactly the numerical parent insertion for the prescribed arm, after the corresponding restricted averages.
\end{lemma}
\begin{proof}
Take the external label $b$ in frequency $\beta$ and the old terminal value in frequency $\kappa$. The insertion $(b,c_v)\mapsto(s_{a_*},u_d,c_v)=(t_*+b+c_v,b+c_v,c_v)$ gives
\begin{equation}\label{eq:terminal-frequency}
    (\lambda_{s_{a_*}},\lambda_{u_d},\lambda_{c_v})
        =(\gamma,\beta+\gamma,\kappa+\beta)
     \quad\text{with coefficient }2^{-n/2}\chi_\gamma(t_*) .
\end{equation}
Indeed the coefficient sum over $b$ enforces $\lambda_s+\lambda_u=\beta$, and that over $c_v$ enforces $\lambda_s+\lambda_u+\lambda_c=\kappa$. The remaining sign is $\chi_{\lambda_s}(t_*)$. In particular, the three frequencies together contribute exactly the old terminal frequency $\kappa$ to the component balance.

If $\kappa+\beta\ne0$, the new terminal has nonzero frequency. The visible term retains it and $H$ fixes it.

If $\kappa=\beta$, the remaining parent arm has first and middle labels summing to $\beta$. The four labels on the reduced component thus sum to zero. This is precisely \eqref{eq:balance} for \eqref{eq:four-wire}. The deletion bijection just described counts each component once. Exactly one orientation in that component pairs $s_{a_*}$ with $u_d$. Its amplitude enters with coefficient one. The map $K C_0$ in \eqref{eq:common-mode}--\eqref{eq:four-wire} thus gives the full projection onto the terminal mean. Dividing by the number of possible orientations here could lose a factor of two.

In numerical coordinates write $Z$ for the intended insertion, with terminal at $v$. The two pieces combine at the last read as
\[
 H_v\left(P_v^\perp Z+\ket\bot_v\bra+_v Z\right)
          =P_v^\perp Z+\ket+_v\bra+_v Z=Z .
\]
This identity explains why the hidden term had to be retained.
\end{proof}

\subsection{A visible double away from the mark}
An alternative visible component through $s_{a_i}$, where $i$ is the marked slot, is a singleton or a star at the known double $v_0$. There are at most $2h$ possibilities because at $v_0$ the center incident to $a_i$ is determined and only the other arm is free. If $v_i=v_0$, every component containing both marked wires pairs them. Suppose $v_i\ne v_0$. A different star moving both must use the two crossed arms
\begin{equation}\label{eq:crosswise}
 \begin{aligned}
 d_j&=a_i+v_0, & a_k&=d_i+v_0,\\
 \text{equivalently}\qquad a_i+a_j&=v_j+v_0, & a_i+a_k&=v_i+v_0 .
 \end{aligned}
\end{equation}

\begin{lemma}[Visible alternative]\label{lem:visible5}
On the original source the squared cost of the exception \eqref{eq:crosswise} and all omitted descriptions in the visible comparison is bounded by
\[
              C\left(\frac{h^3}{2^{2n}}\norm c^2+
                               \frac{\ip c{\Rep c}}{2^n}\right).
\]
\end{lemma}
\begin{proof}
Name the true pair $r,s$ with $v_r=v_s=v_0$. Its distinct output keys give a tie of probability $1/2^n$. Condition only on this equation. The two key variables $g(b_r),g(b_s)$ now differ by a known constant. In any further affine test they act as one variable.

If either equation in \eqref{eq:crosswise} still has a nonzero coefficient row, charge just that equation and the tie. With $i$ fixed there are at most $O(h^3)$ choices of the pair and the one extra index, for a cost $O(h^3/2^{2n})$. If both rows vanish, each appearance of $g(b_i)$ and $g(b_j)$ must cancel against the mask at $v_0$. Thus $b_i,b_j$ lie in the two rows $b_r,b_s$. Here $j\ne i$ because $v_i\ne v_0$, and $j\notin\{r,s\}$ by simplicity of $A$. Each row holds at most two outputs. The row of $i$ therefore has a unique mate, fixing one end of the pair. The other end must also be in a doubled row. There are $O(\Rep(I))$ choices including orientations, each at the tie price $1/2^n$.

Make these removals on the source for the actual partner. The full and restricted maps are bounded there, with disjoint pins after distinctness for the restricted sum. Off this exception every omitting component moves only one marked wire. Use \lem{lem:omit} with $K=2$ and \eqref{eq:overlap} for cost $O(h/2^n)$ times the actual tie mass $O(h^2/2^n)\norm c^2$.
\end{proof}

\subsection{Alternatives at a hidden double}
A reduced component through $s_{a_*}$ is either a singleton or uses two middle centers $d_k,d_l$ and one other first address, necessarily
\begin{equation}\label{eq:otherfirst}
                      a_j=a_*+d_k+d_l .
\end{equation}
Let $L_0$ count the possible local descriptions. It is determined by the reduced sets. It stays fixed while the true common value is averaged.

\begin{lemma}[Number of reduced components]\label{lem:hidden-count}
For a fixed publicly allowed source with the mark recorded,
\[
    \E_{f,g}\big[\ind_{\{\text{terminal pair type}\}} L_0\big]\lesssim h^3/2^n .
\]
The squared cost of omitted components moving $s_{a_*}$ alone of the two wires $s_{a_*},u_d$ is $O(h^3/2^{2n})\norm c^2$.
\end{lemma}
\begin{proof}
At most $h$ descriptions are singletons. Among \eqref{eq:otherfirst} with zero coefficient row, $b_k=b_l$ is necessary. The public cap leaves $O(h)$ such pairs, and simplicity of $A$ determines $j$ from each pair. Multiply these bounds by the probability $O(h^2/2^n)$ of a true tie. For nonzero rows sum at most $h^3$ nominations at price $1/2^n$ each, even ignoring the true tie. This proves the count.

The weighted squared norm is bounded by pulling $L_0$ through the common-mode map \eqref{eq:common-mode} on each true orientation. This is valid because varying the common value preserves $A,\Dcal,S$. Apply the contraction and then the estimate on the original columns. Equations \eqref{eq:omit} and \eqref{eq:overlap} supply the remaining factor $1/2^n$.
\end{proof}

\subsection{Preservation of the marked difference by a competing assignment}\label{sec:cross-example}
Consider a hidden pair and a visible singleton mark. A competing four-wire component can translate both wires of the mark and yet have no allowed orientation that pairs them. This can also change the set of active covers upon insertion.

\begin{example}[Change in the number of active covers]\label{ex:hidden-denominator}
Use three-bit words. Let the parent have $A=\Dcal=\{0,1,2\}$ and a single visible terminal $0$. Its visible arm is $(a,a,0)$ for some $a\in A$. Write $\{i,j\}=A\setminus\{a\}$. Pairing $i$ with itself predicts the occupied terminal $0$, so the hidden arms must be $(i,j,i+j)$ and $(j,i,i+j)$. Their common address is
\[
 i+j=0+1+2+a=3+a
\]
in the word group. For $a=0,1,2$ the respective addresses are $3,2,1$. Take $a=0$ as the actual assignment. Give all first and center wires the same nonzero frequency and all visible terminals frequency zero. Every singleton and every four-wire component is balanced, so the parent has three active covers.

Insert the visible arm $(4,5,1)$. For covers containing this arm, the hidden address must now avoid $\{0,1\}$. This excludes precisely $a=2$. The denominator restricted to the marked arm therefore drops from three to two.
\end{example}

\paragraph{A competing assignment with the same marked difference.}
The child also has the alternative assignment
\[
 \underbrace{(4,0,4),\ (1,5,4)}_{\text{hidden at }4},
 \qquad \underbrace{(0,1,1),\ (2,2,0)}_{\text{visible}} .
\]
Its four-wire component translates $s_4,u_0,s_1,u_5$ together, preserving $s_4+u_5=t_*$. Yet its other orientation would pair $4$ with $5$ and $1$ with $0$. Both sums equal the visible address $1$. It cannot use that orientation, so the component omits the prescribed arm even though it preserves its pin.

After deletion of the mark, the parent cover with $a=2$ in Example~\ref{ex:hidden-denominator} uses the marked terminal $1$ twice. This is a witness for the exceptional event below.

\paragraph{A repeated marked terminal after deletion.}
In general let $i,j$ be the hidden pair and $m$ the marked singleton. Write $\vartheta=v_i=v_j$ and $v_m=a_m+d_m\in S$. Define the event
\begin{equation}\label{eq:exceptionH}
 \mathsf{Twice}(v_m)=
 \left\{\begin{gathered}
 \text{The labels }A\setminus\{a_m\},\,\Dcal\setminus\{d_m\}\text{ have a cover}\\
 \text{using }v_m\text{ twice and each member of }S\setminus\{v_m\}\text{ once.}
 \end{gathered}\right\}.
\end{equation}
We use this as a sufficient reason to set aside the source. Two different problems imply this same event.
\begin{itemize}
\item A competing four-wire component contains $s_{a_m},u_{d_m}$ crosswise. The other two labels sum to $v_m$ since the XOR of all four is zero. Pair these other two. The competitor also has a visible arm at $v_m$. They give the two required occurrences.
\item Adding the visible arm forbids a parent orientation. Its predicted hidden address must be $v_m$. Its two arms already give the required occurrences. The component can still have another orientation, so losing one orientation need not change the denominator.
\end{itemize}
Outside \eqref{eq:exceptionH}, a component containing both marked wires must use the singleton. Deleting it preserves every reduced parent component choice and orientation, including all zero-source choices. Its balance equation is separate. The restricted average is therefore insertion into the whole reduced parent average. All remaining omitted components are covered by \lem{lem:hidden-count}.

\begin{lemma}[A visible singleton beside a hidden pair]\label{lem:H}
The squared cost of setting aside the actual-partner contributions with $\mathsf{Twice}(v_m)$ is at most
\begin{equation}\label{eq:Hcost}
     C\left[\left(\frac{m_h^3}{2^{2n}}+\frac{m_h^8}{2^{4n}}\right)\norm c^2
                       +\frac{m_h^2}{2^{2n}}\norm{\Rep c}^2\right].
\end{equation}
\end{lemma}
\begin{proof}
Fix the marked slot $m$ first. For counting, order the other $k-1$ slots and give each order the factor $1/\sqrt{(k-1)!}$, so that the sum of squares is unchanged. Specify the two slots $i,j$ of the true hidden pair. There are at most $h^2$ choices.

We need two different estimates depending on whether the pair shares an output key with another slot. In both cases we work on the true orientation. The closed map takes the mean $C_0$ of this pair. The marked map removes the singleton $m$ and so takes the very same mean in its parent. With the true $a_m,d_m$ fixed, the test \eqref{eq:exceptionH} depends only on the reduced sets $A,\Dcal,S$. They stay fixed in this mean. All further maps are bounded, using the disjoint pins after numerical distinctness when summing over partners. Hence we may estimate the true source restricted to \eqref{eq:exceptionH} \emph{after} the common mean and \emph{before} combining orientations.

\textit{A repeated output key.}
Let $Y$ be the set of output keys of the other slots. First restrict the original coefficients to $b_i\in Y$ or $b_j\in Y$. At the tie, $b_i\ne b_j$ because the two outputs are distinct. On a row of $C_0$ fix $\Delta=b_i+b_j\ne0$. The restriction implies
\[
             b_i\in Y\cup(Y+\Delta),\qquad b_j=b_i+\Delta .
\]
At fixed masks and fixed $\vartheta$ these two words determine both offsets, since $z_i=\vartheta+g(b_i)$ and $z_j=\vartheta+g(b_j)$. The row thus has at most $2h$ surviving positions, each of weight $1/2^{n/2}$. Cauchy--Schwarz costs at most $2h/2^n$ in squared norm on the tied source. For each original column the tie has probability $1/2^n$. The resulting bound is
\[
      \underbrace{h^2}_{\text{pairs}}\,
      \underbrace{\frac{2h}{2^n}}_{\text{row of } C_0}\,
      \underbrace{2^{-n}}_{\text{tie}}
        =\frac{2h^3}{2^{2n}}.
\]
Discarding these columns before taking the mean would lose the middle factor.

\textit{Two exclusive output keys.}
On each remaining source column, $b_i$ and $b_j$ are distinct and occur nowhere else. Fix the input masks, retaining only simple $A$. Expose the output masks at all other keys. The two unexposed words $g(b_i),g(b_j)$ are independent uniforms. Their tie costs $1/2^n$ and leaves the common address $\vartheta$ uniform.

We will make a list of candidates for $\vartheta$ without using either unexposed word. A witness must assign to $d_i$ some remaining first address $a_p$ and some visible terminal $v_l$. It would then force
\begin{equation}\label{eq:donors}
                   d_i=a_i+\vartheta=a_p+v_l,\qquad
                   \vartheta=a_i+a_p+v_l .
\end{equation}
Allowing all $p,l$ would give up to $h^2$ candidates per pair. We can shorten the list by finding which slots could supply their labels to another arm.

\textit{Slots affected by a change of orientation.}

In a cover witnessing $\mathsf{Twice}(v_m)$, a remaining ordinary slot $s\notin\{i,j,m\}$ whose assigned first address changes must also change its terminal, because their sum is the fixed $d_s$. It needs
\begin{equation}\label{eq:ordinary}
             a_p+v_l=d_s=a_s+v_s,\qquad p\ne s,\quad l\ne s ,
\end{equation}
where $l$ is visible, possibly $m$. If $b_s=b_l$, the slot $s$ belongs to a doubled output row. There are at most $2\Rep(I)$ such slots. Otherwise \eqref{eq:ordinary} is a nonzero equation on two visible mask words. Let $X_0$ count all satisfied triples of this latter kind.

For fixed input masks, the same coefficient row and right side have at most eight descriptions. The two output keys can be ordered in two ways, each has at most two slots, and the equation fixes $a_p$, hence $p$. Let $T=O(h^3)$ be the number of nominations. In the expansion of $X_0^2$ we can bound contributions in two groups.
\begin{itemize}
\item Two nominations with the same row have to agree on the right side. There are at most $8T$ such ordered pairs, each costing $1/2^n$.
\item Distinct nonzero binary rows are independent. At most $T^2$ ordered pairs then cost $1/2^{2n}$ each.
\end{itemize}
Consequently
\begin{equation}\label{eq:second}
               \E X_0^2\lesssim h^3/2^n+h^6/2^{2n} .
\end{equation}

\textit{The second moment.}
Return to \eqref{eq:donors}. If an ordinary slot supplies its first address to $d_i$, it must change its own assignment because the first address is used once. The same holds if it supplies its terminal, since only $v_m$ can appear twice. Our list of possible changed ordinary slots has size at most $2\Rep(I)+X_0$. We may also use $a_i,a_j$ and $v_m$. The number of candidates is therefore at most
\[
      (2+2\Rep(I)+X_0)(1+2\Rep(I)+X_0).
\]
It takes just two labels to predict $\vartheta$, so we need only a second moment.

The list uses neither unexposed mask. We use simplicity of the middle values and the restriction $\vartheta\notin S$ only as necessary conditions for an admitted witness. We have not conditioned the uniform draw on either test. The probability of the tie and the witness is at most $C\E(1+\Rep(I)+X_0)^2/2^{2n}$. Sum over the specified pairs and apply \eqref{eq:second} to get
\[
 \frac{Ch^2}{2^{2n}}\left(1+\Rep(I)^2+\frac{h^3}{2^n}+\frac{h^6}{2^{2n}}\right).
\]
On these original columns the common mean is contractive. Add the repeated-key contribution and use $h^2\le 2^n$ to obtain \eqref{eq:Hcost}.
\end{proof}

The term $h^8/2^{4n}$ here has a different origin from the rank-four cutoff in \lem{lem:many}. Here it counts two nominations of three changed-slot labels each, together with the two hidden slots. Both estimates fit \eqref{eq:rankfour}. Neither count is a maximum over possible answers after the common value has been erased.
\section{The Five-Round Opening Estimate}\label{sec:five-reads}
We bound $D_pW_5c-W_5^p C_pc$ for $m_h=h+3\le 2^{2n/5}/4$. On a recorded input we have located the arm inside the average. We still need to show that reading its stored words does little damage. On a missing input we need to show that reading the tables creates exactly the weighted insertion, up to the cases we can afford to discard.

Collect the squared errors on a source array $c$ into the bound

\begin{equation}\label{eq:budget5}
       \mathcal B_h(c)=\left(2^{-n}+\frac{m_h^3}{2^{2n}}\right)\norm c^2+
                                      2^{-n}\norm{\Rep c}^2 .
\end{equation}
The three terms correspond to one prescribed word, a tie followed by another contact, and repeated output rows. In the chosen range,
\begin{equation}\label{eq:absorb}
 \frac{m_h^2}{2^n}\le1,\quad
 \frac{m_h^8}{2^{4n}}\le\frac{m_h^3}{2^{2n}},\quad
 \ip c{\Rep c}\le\norm{\Rep c}^2 .
\end{equation}
The last inequality uses that $\Rep$ takes nonnegative integer values. In particular the stronger quadratic estimate in \eqref{eq:Hcost} fits \eqref{eq:budget5}.

\subsection{Restrictions on prefixes and answers}
A numerical table may conceal the matching that produced it. An address restriction can be applied to the numerical prefix. A restriction on the original matching may require grouping paths by their final answer.

\paragraph{Numerical prefix restrictions.}
Give each visited cell a temporary flag indicating whether it was fresh or old. Fill the fresh cells uniformly and leave old words numerical for now. At fixed flags the numerical prefix is recoverable from the resulting table by reading from $x_*$. Erasing the newly added cells recovers the old table. Thus the map is contractive, including after retaining only some of its numerical outcomes. The fresh assignments of a fixed old table have squared factors $2^{-n\cdot\#\mathrm{fresh}}$. For fixed flags different such assignments are orthogonal. Combining at most eight flag patterns costs a constant in squared norm. This also applies when a prefix is followed by the true unitary continuation.

\paragraph{Source restrictions at a fixed answer.}
For any specified insertion type in \secname{sec:five-mark}, the same readback proves boundedness at fixed $y$ even before requiring that the extended matching pass the source tests. In this use, keep only the stated numerical address and reuse conditions. In particular, if the allowed type gives a numerical path to $y$ and $P_y$ selects a set of old \emph{source columns}, then
\begin{equation}\label{eq:flat-source}
  \norm{2^{-n}\sum_{y\in X} R_y P_y c}^2
        \lesssim\frac1{2^{2n}}\sum_{y\in X}\norm{P_y c}^2
        =\sum_I\frac{\#\{y:\,P_y(I)=1\}}{2^{2n}}\norm{c_I}^2 .
\end{equation}
Here $R_y$ is that parent insertion, including the parent average. The inequality follows from orthogonal answer spaces and the proof of \lem{lem:marked5}. This estimate permits restrictions on the original source even when the averaged row no longer determines it.

\subsection{The terminal mean of a singleton}
The true terminal value is $c_v=u+b$. Varying it with $u,v$ fixed varies the answer along the masked row $z=v+g(b)$. The following calculation is used only for a terminal with one owner.

\begin{lemma}[A clipped output slice]\label{lem:clipped}
Fix all other slots $I$ and the input of one slot in a harmonic array. Let $d(b,z)$ be its output slice, extended by zero at used answers. Write $d_P$ for the slice after the public tests. Then
\begin{equation}\label{eq:clipped}
 \E_g\sum_v2^{-n}\norm{\sum_b d_P(b,v+g(b))}^2
 \le \left(2^{-n}+\frac{K(I)}{2^{2n}}\right)\norm d^2
\end{equation}
if the parent passes the public tests. Otherwise the left side is zero.
\end{lemma}
\begin{proof}
By \eqref{eq:six-zero-sum} the original slice sums to zero. \lem{lem:public} deletes at most $K(I)$ positions, so $\norm{\sum d_P}^2\le K(I)\norm d^2$. In the squared expression the equal-key terms give $\norm{d_P}^2/2^n$. Independent masks at different keys give the remaining contribution
\[
       2^{-2n}\left(\norm{\sum_{b,z}d_P(b,z)}^2
                          -\sum_b\norm{\sum_z d_P(b,z)}^2\right).
\]
Drop the negative term to get \eqref{eq:clipped}.
\end{proof}

\paragraph{Order of the signed summation.}
For a recorded singleton use the actual parent insertion. For fixed $v$, its first two numerical cells and all spectator operations are independent of the variable $b$ in the slice. Only $c_v=u+b$ changes. Erasing that value therefore takes exactly the sum in \eqref{eq:clipped}, followed by a bounded map. The retained first two values identify $v$ through \eqref{eq:five-again}, so different $v$ are orthogonal at this stage. The other terminal pair, if present, can undergo its common-mode projection after the signed sum. All structural tests at fixed $v$ are constant along the sum. The public tests have already been accounted for in $d_P$.

For a singleton in a clean old parent the mean projector on $c_v$ commutes with the normalized cover average, as both are diagonal in Walsh coordinates. It also commutes with the numerical distinct-$u$ test. Pull it to the true path in each source copy before applying contractivity. On the tree transform \eqref{eq:one-tree} this gives the same signed sum. A missing-input restriction holds the inputs fixed throughout this output slice.

Since $\Rep(I)$ cannot exceed the original surplus after adding an edge, summing \eqref{eq:clipped} over the other slots costs
\begin{equation}\label{eq:terminal-charge}
      O\left(\frac{\norm c^2+\ip c{\Rep c}}{2^n}
                           +\frac{m_h^2}{2^{2n}}\norm c^2\right)
                        \lesssim \mathcal B_h(c)
\end{equation}
for a specified owner. On an occupied query that owner is unique. At a first contact we will explicitly pay for the number of possible owners.

\subsection{An input already in the record}
\begin{lemma}[Recorded opening]\label{lem:recorded5}
For harmonic $c$ and the recorded part at $x_*$,
\[
              \norm{D_p W_5 c^\Rec-W_5^p c^\Rec}^2\lesssim\mathcal B_h(c).
\]
\end{lemma}
\begin{proof}
The split into recorded and missing parts is made first. In particular the output slice of the recorded edge retains the full zero sum before public deletion. By \eqref{eq:ideal-matching-open} this part of the record is unchanged by $C_p$.

\textit{The state before the first read.}
Let $Z$ be the full marked insertion $W_5^p c^\Rec$ from \secname{sec:five-mark}. In particular it uses the full parent average, even when adding a visible singleton changes the possible hidden covers. On each marked path prepare the following intermediate vector,
\begin{equation}\label{eq:pre-five}
 Z_{\rm pre}=
 \begin{cases}
    P_v^\perp Z+\ket\bot_v\bra+_v Z & \text{if the mark shares terminal }v,\\
    Z & \text{otherwise}.
 \end{cases}
\end{equation}
The first line keeps the terminal mean blank until the third read. The first two cells are numerical in both lines. As usual, these formulas apply separately to the indicated contributions before adding them.

\textit{Comparison with the closed child.}
We may replace the input to the first read, up to squared error $O(\mathcal B_h(c))$, by
\[
    \begin{cases}
    Z_{\rm pre} & \text{on first-address types},\\
    F Z_{\rm pre} & \text{on middle and terminal ties},
    \end{cases}
    \qquad F=P^\perp_{s_{a_*}} .
\]
The comparison with the full insertion splits according to the type of the repeated label.
\begin{itemize}
\item For first addresses use \lem{lem:firstarm}. For a middle tie use \lem{lem:midtie}, summing over any temporary middle labels.
\item At a terminal tie use \lem{lem:visible5} and \lem{lem:hidden-count} to control competing assignments. At a marked double, \lem{lem:recombine} gives precisely the two pieces in \eqref{eq:pre-five}.
\item For a visible mark beside a hidden pair the deletion identity holds outside $\mathsf{Twice}(v_m)$. On this exception \lem{lem:H} bounds \emph{both} the closed contribution and the corresponding parent insertion after the true pair mean $C_0$. Thus we can compare to the full parent insertion here too, paying the sum of the two errors. This preserves the whole output slice needed in \eqref{eq:clipped}.
\end{itemize}
In these comparisons we use the pin before first-wire centering and numerical distinctness. We apply $F$ after the overlap bounds. For exceptional sources we use boundedness after routing. Equation~\eqref{eq:absorb} puts all costs within the claimed bound. We now follow the three physical reads, estimating each error on its own numerical prefix as in \eqref{eq:six-telescope}.

\textit{First value.}
The first error is $(H-\Id)Z_{\rm pre}$ on first stars and $(HF-\Id)Z_{\rm pre}=-P^+Z_{\rm pre}$ on the other types. Both depend only on the mean at the first wire. Erasing $s_{a_*}$ leaves the set of old middle addresses. The erased word must be $t_*+u$ for one of them. On a clean block $a_*+T_2(u)$ must be in $\Vcal$, giving at most $m(a_*)$ restorations. This set is determined by the surviving cells. On the low-count blocks \lem{lem:erase} costs $O(1/2^n)$ squared. On high-count blocks use \lem{lem:many} before erasure. On any tie type the coarse list of $h$ addresses suffices, since it multiplies a source of squared weight $O(h^2/2^n)\norm c^2$.

\textit{Middle value.}
The first value now fixes $u$. On a clean block the erased $d$ is recovered by the identity $\xorsum_i d_i=\xorsum_i a_i+\xorsum_i v_i$. On a tie type with all terminals visible it belongs to $a_*+\Vcal$, of size at most $h$. On a reduced type both the first and middle lists are simple, and the two hidden occurrences cancel in the XOR. Thus
\[
           d=\xorsum A+\xorsum S+\xorsum_{u'\ne u} T_2(u')
\]
where the last sum is over the other occupied middle addresses. The coarse cost on all tie types is again at most $O(h^3/2^{2n})\norm c^2$.

\textit{Terminal value.}
For a singleton use \eqref{eq:terminal-charge}. At a shared terminal, $H_v$ fixes the centered part and restores the blank to the uniform word. Thus $H_v Z_{\rm pre}=Z$ by \lem{lem:recombine}. No singleton estimate is used at that cell.
\end{proof}

\subsection{An input missing from the record}
We first compare physical reads to numerical expansion, stopping branches whose combined cost fits \eqref{eq:budget5}. A stopped branch continues with the physical unitaries. At each remaining old read, the discrepancy is \eqref{eq:unread-leakage}. At the end we group by the computed answer to identify the very same parent insertions used above.

\begin{lemma}[Missing opening]\label{lem:missing5}
For a harmonic $c$ and the missing part at $x_*$,
\[
            \norm{D_p W_5 c^\Mis-W_5^p C_p^{\rm flat}c^\Mis}^2
                      \lesssim\mathcal B_h(c).
\]
\end{lemma}
\begin{proof}
Fix the matching size. By Definition~\ref{def:five-admitted}, the parent of each admitted child is admitted. Thus it suffices to consider the parent sources in the closed map. We partition them according to the presence of a tie and the membership of $a_*$ in $A$.

A fresh draw hits a set of at most $h$ words with probability at most $h/2^n$, conditional on the old table. The squared weight of a tied parent is $O(h^2/2^n)$ on original sources by \lem{lem:public}. The conditional estimate lets us multiply these two bounds. An old first cell supplies no fresh draw, so we must justify any multiplication separately.

\textit{Clean parent, fresh first address.}
The first fill makes $u$ uniform. A middle tie and a terminal hit occur together precisely when the value $d$ lies in
\[
                  \Dcal\cap(a_*+\Vcal).
\]
This set has size $m(a_*)$ by \eqref{eq:candidates}. If $u$ is old, exactly $m(a_*)$ old centers contain such a value, since the parent is clean. If $u$ is fresh, exactly $m(a_*)$ choices of the new word $d$ lie in this set. Stop these two kinds of branch. Each has squared fraction at most $m(a_*)/2^n$ by the prefix calculation. The count is common to the whole block, so we can bring it back through the averaging contraction. On the original columns,
\begin{equation}\label{eq:mean-candidates}
    \E_{f,g}\left[\ind_{\{\text{clean},\,a_*\notin A\}} m(a_*)\right]\le 1+h^2/2^n .
\end{equation}
Indeed, diagonal nominations in \lem{lem:many} are impossible, at most one public target equals $x_*$, and each of at most $h^2$ other nominations costs $1/2^n$. Thus the two stopping costs together are $O((1+h^2/2^n)/2^n)=O(1/2^n)$ squared. A single middle or terminal contact stays in the comparison.

\textit{Clean parent, old first address.}
Now $u=t_*+s_{a_*}$ is already determined. The cost of hitting an old middle address as well is $O(h^2/2^{2n}+h^8/2^{4n})$ squared by \lem{lem:negative}. After a fresh middle fill, either a repeated value or an old terminal costs at most $2h/2^n$ conditional on the prefix. This multiplies the $h/2^n$ first-hit price, since the event $a_*\in A$ is a block test and has probability at most $h/2^n$ on each missing column. Together these estimates remove all combinations of two or more ties on clean parents, counting a hit on an old middle address as a repeated middle value.

\textit{The three possible old values.}
An old first word on a first-address type has zero mean already by \eqref{eq:charge}. This remains true after projecting to distinct middle addresses. At a single old middle hit on a clean parent, remove the known fresh first cell. The old $d$ is recovered by the clean XOR identity. There are at most $h$ possible old centers, a squared factor $1/2^n$ for reaching each from the fresh first fill, and another $O(1/2^n)$ for erasing the uniquely recoverable value by \lem{lem:erase}. This costs $O(h/2^{2n})$ squared.

At a single old terminal hit, the fresh middle fill prescribes $d=a_*+v$ with squared factor $1/2^n$ per old terminal. The fresh prefix and stopping tests do not depend on the struck terminal value. Sum the old-parent version of \eqref{eq:terminal-charge} over its at most $h$ owners and multiply by $1/2^n$. This stays within $\mathcal B_h(c)$.

\textit{Parent with a tie, fresh first address.}
Stop at any old middle address, or at a fresh middle fill that repeats a value or reaches an old visible terminal. The total fraction is at most $3h/2^n$ of the numerical weight of this type. Multiplying by the actual tie weight gives
\begin{equation}\label{eq:cubic}
                   O\left(\frac{h}{2^n}\frac{h^2}{2^n}\right)\norm c^2
                         =O(h^3/2^{2n})\norm c^2 .
\end{equation}
In a reduced component, a blank can still stand for the true hidden terminal. We postpone this one restriction until the answer is fixed. During the numerical expansion we keep the original parent average, with its full denominator.

\textit{Parent with a tie, old first address.}
A terminal tie costs an output-mask equation independent of a first-address hit. For a middle-value tie with different output keys there is again a nonzero output row independent of the input hit equation. There are at most $h^3$ choices for the pair and the first owner, so stop these branches at squared cost $O(h^3/2^{2n})$. If the repeated middle value already uses the same output key twice, the two $g$ entries cancel. The public triple condition then forces different input keys. There are $\Rep(I)$ within-row pairs on an allowed source, each costing $1/2^n$ over $f$. Set these columns aside on both routes by boundedness, for squared cost $O(\ip c{\Rep c}/2^n)$. We have used no independence from the first hit here.

For a parent with first ties, an old first hit can carry the very same mask equation as a previous tie. We retain the hit. Stop only a third actual owner at $a_*$, at cost $O(h^2/2^{2n})$ for two independent input-mask equations on distinct keys. The owner multiplicity is tested on the actual columns before the average. The covered first value remains centered. An old middle address after this hit is paid for by \lem{lem:negative}, and a fresh middle value hitting the old value or terminal sets costs at most $(2h/2^n)(h/2^n)$. This leaves exactly the allowed first-star extensions.

\textit{The surviving terms.}
For three fresh cells the numerical amplitude is $2^{-3n/2}$ per path. Grouping by $y$ gives the flat partner factor $2^{-n}$ and the uniform $u$ insertion. For each of the three possible old cells, the allowed middle addresses are precisely those in~\eqref{eq:marked-sum} with $j(u)=2$. In all three cases two fresh words give $2^{-n}$, so the insertion coefficient is one. A fresh middle read with an old value still occurs in the uniform sum. This explains why the equal-value case contains both possibilities. The same parent averages are used throughout.

The remaining cuts need not be readable from a joined table. Use \eqref{eq:flat-source} at each of the finitely many insertion types. Excluding used and publicly forbidden outputs costs at most the original quadratic form with weight $C K(I)/2^{2n}$, bounded by \eqref{eq:budget5}. At a reduced parent the true hidden address forbids at most $2^n$ full answers, one $z$ for each $b$, at fixed masks. This costs $O(1/2^n)$ squared. We keep the full parental denominator exactly as in the marked map. For any cut already made on true columns, such as a third first owner, no admitted extension of that type has been lost. Hence the surviving sum is precisely $W_5^p C_p^{\rm flat}c^\Mis$. Adding the bounded number of prefix, erasure and answer errors proves the claim at each size.
\end{proof}
\subsection{Opening across matching sizes}
At fixed degree the cost of the exceptional partner sets in~\eqref{eq:rankfour} is absorbed by the cubic term of~\eqref{eq:budget5}. The linear surplus term from Lemma~\ref{lem:visible5} is bounded by the squared surplus in~\eqref{eq:absorb}. Thus the same quadratic form controls the recorded and missing contributions. We now combine the bounds without paying for the number of possible degrees.

\begin{proposition}[Five-round opening]\label{prop:five}
For every forward point and $m_h\le 2^{2n/5}/4$,
\[
            \norm{(D_pW_5-W_5^p C_p)c}^2\lesssim\mathcal B_h(c)
                    \qquad(c\in\Z_{\le h}).
\]
\end{proposition}
\begin{proof}
At one size combine \lem{lem:recorded5} and \lem{lem:missing5} using \eqref{eq:ideal-matching-open}. To replace the flat amplitude, use \eqref{eq:matching-flat-partner} and \lem{lem:marked5}. The additional norm $O(h/2^{2n})\norm c$ fits the budget.

For a superposition of sizes use the maximum of the three numerical table domain sizes. It equals $k$ on the size-$k$ closed map. Each physical read changes at most one cell in its own table, so this maximum lies between $k-1$ and $k+1$ after the three reads. On the marked side the maximum is the child size, either $k$ or $k+1$. Indeed a table of full size exists for each insertion type, including both realizations of a middle tie and both components of a terminal tie. Thus at most three original sizes meet at any output size. Cauchy--Schwarz costs at most three, and \eqref{eq:budget5} adds over orthogonal sizes.
\end{proof}
\section{Shared-Cell Moments and Proof of Lemma~\ref{lem:six-contact-moment}}\label{app:encoding-details}\label{app:ordered-weights}\label{app:moment-series}
This appendix proves Lemma~\ref{lem:six-contact-moment} by reducing the six-round encoding norm to ordered shared-end projections, bounding middle-contact weights, and evaluating the optional-mean generating series.

\paragraph{Ordered slots and reconstruction cost.}
At matching size $k$ use the ordering and vector $v_G(c^{\rm ord})$ of~\eqref{eq:geometry-vector}. On a marked row the first read identifies $(a,u)$, or $(b,v)$ in decryption. Condition~1 allows only one path through both addresses, so every compatible pairing uniquely identifies the mark.

Write $E_G$ for all shared ends of $G$, and let $E$ be the eligible set ($E_G$ for the closed encoding, or $E_G$ minus the marked shared end, if any, for the marked encoding). For any $E_0\subseteq E$ and $z\ge1$, expanding the commuting orthogonal projections gives
\begin{equation}\label{eq:six-projection-product}
 \sum_{E_0\subseteq B\subseteq E}z^{|B|}Q_B^{E}
 =z^{|E_0|}\prod_{e\in E_0}P_e^+
       \prod_{e\in E\setminus E_0}\bigl(\Id+(z-1)P_e^+\bigr).
\end{equation}
In particular, dropping any retention test $\mathcal S$ after squaring yields
\begin{equation}\label{eq:optional-projection-bound}
 \sum_{B\in\mathcal S}2^{|B|}\|Q_B^{E}u\|^2
 \le\sum_{U\subseteq E}\Big\|\prod_{e\in U}P_e^+ u\Big\|^2 ,
\end{equation}
and tests or partial inner products on other cells commute with these factors. Now let $\mathcal W$ be $W_{6,f,g}$ or $W^p_{6,f,g}$, acting on an array $c$ supported on matchings of size $k$. Each fixed $(G,B)$ reflects to rows $R$ with $b(R)=|B|$. Summing over compatible unordered pairings $\pi$ with weight $2^{|B|}$ (Lemma~\ref{lem:six-blank-decode}) and distributing $a_{R,\pi}$ equally across the $l$ compatible orderings (each carrying $a_{R,\pi}/\sqrt l$, so their squared norms sum to $\|a_{R,\pi}\|^2$) yields
\begin{equation}\label{eq:six-reconstruction-sum}
 \|\mathcal W c\|^2
 \le\sum_G\sum_{B\subseteq E\ \mathrm{retained}}2^{|B|}\|Q_B^{E}v_G(c^{\rm ord})\|^2
 \le\sum_G\sum_{T\subseteq E_G}2^{|T|}\|Q_T^{E_G}v_G(c^{\rm ord})\|^2 .
\end{equation}
Here the second inequality extends $\prod_{e\in E}(\Id+P_e^+)$ to $E_G$ in~\eqref{eq:optional-projection-bound}, since each commuting factor has eigenvalues $1$ and $2$.
\paragraph{Squared weight of prescribed contacts.}\label{sec:six-weights}
At fixed external matching and masks, each path carries two free middle words, and a shared cell imposes the following constraints on its two owners:
\begin{align*}
 T_1:\ &\ a_i=a_j,\ u_i+u_j=t_i+t_j && (\text{1 free word lost}),\\
 T_2:\ &\ u_i=u_j,\ v_i+v_j=a_i+a_j && (\text{2 free words lost}),\\
 T_3:\ &\ v_i=v_j,\ u_i+u_j=b_i+b_j && (\text{2 free words lost}),\\
 T_4:\ &\ b_i=b_j,\ v_i+v_j=z_i+z_j && (\text{1 free word lost}).
\end{align*}
For a size-$k$ matching with $e$ shared ends and $j$ shared middle cells on disjoint pairs, these equations remove $e+2j$ free words while saving $e+j$ table prescriptions. Whenever the end addresses agree (before other distinctness tests), the total squared weight is
\begin{equation}\label{eq:six-numerical-weight}
 2^{n(2k-e-2j)}\,w(k,4k-e-j)^2=2^{-nj}.
\end{equation}
\begin{lemma}[Counting internal words at fixed endpoints]\label{lem:six-weighted-middle-contacts}
Fix an ordered external matching $I$ of size $k$, outer masks $(f,g)$, integers $s,t\ge0$, and $s$ prescribed middle contacts on disjoint slot pairs. Let $\Omega$ be a set of consistent path lists on $I$ satisfying these $s$ contacts and Condition~1 of Definition~\ref{def:six-admitted}. For each exact contact pattern $\mathcal P$ (specifying which disjoint slot pairs share which table), let $\mathcal A(\mathcal P)\subseteq (V^2)^k$ be the set of middle-word assignments satisfying the equal-address and equal-value equations of $\mathcal P$ before distinctness tests. If $|\Omega\cap\mathcal A(\mathcal P)|\le 2^{-nt}|\mathcal A(\mathcal P)|$ for every $\mathcal P$, then for every $\theta\in\{1,2\}$,
\begin{equation}\label{eq:six-middle-contacts}
 \sum_{\gamma\in\Omega}\theta^{j(\gamma)} w(k,m(\gamma))^2
 \le 2^{-nt}(\theta 2^{-n})^s\exp(\theta k^2/2^n).
\end{equation}
\end{lemma}
\begin{proof}
The masks determine which end addresses coincide. By~\eqref{eq:six-numerical-weight}, each exact contact pattern with $j$ shared middle cells has squared weight at most $2^{-nj}$, and the additional equations multiply this by at most $2^{-nt}$. Choosing the remaining $l=j-s$ middle contacts specifies $l$ tables ($T_2$ or $T_3$) and $l$ unordered slot pairs in at most $k^{2l}/l!$ ways. Summing $(\theta k^2/2^n)^l/l!$ over $l\ge0$ yields~\eqref{eq:six-middle-contacts}.
\end{proof}
Because only Condition~1 is used,~\eqref{eq:six-middle-contacts} also covers labeled children that fail a later admission test.
\paragraph{Averaging the word at a shared end.}
A \emph{tie} requires two specified slots to share a first or last address. Suppose slots $i,j$ share a first address $a$. Varying its stored word $y=T_1(a)$ moves both plaintexts via $t_s=y+u_s$ and $\ell_s=a+f(y+u_s)$ ($s\in\{i,j\}$). Shifting the shared word by $\delta$ therefore applies the common displacement
\begin{equation}\label{eq:six-end-displacement}
 \begin{aligned}
 (t,\ell)&\longmapsto(t+\delta,\ \ell+f(t)+f(t+\delta))
     &&\text{at a first cell},\\
 (r',z)&\longmapsto(r'+g(z)+g(z+\delta),\ z+\delta)
     &&\text{at a last cell},
 \end{aligned}
\end{equation}
preserving $a=\ell+f(t)$ and $b=r'+g(z)$, respectively. Successive displacements add. Given $d$ ties on disjoint slot pairs $\mathcal B$, applying the corresponding update with shift $\delta_j\in V$ on pair $j$ produces a displaced tuple $I^\delta$ ($\delta\in V^d$). We define on all ordered tuples
\begin{equation}\label{eq:six-orbit-operator}
 (A^{\mathcal B}_{f,g}c)(I)
 =\mathbf1_{\{\text{all ties hold at }I\}}\,2^{-n d}\sum_{\delta\in V^d}c(I^\delta).
\end{equation}
These displacements form a group permuting the tuples while preserving every tied address. Uniform averaging over them is therefore an orthogonal projection commuting with the tie indicator. Hence $A^{\mathcal B}_{f,g}$ (abbreviated $A_{f,g}$ when $\mathcal B$ is fixed, with matching coefficients extended by zero on invalid tuples) is an orthogonal projection. For an admitted list, varying end words at fixed geometry preserves distinctness of endpoints, so every displaced tuple remains a valid matching.
\begin{lemma}[Weight of averaging shared end cells]\label{lem:six-endpoint-means}
Fix a collection $\mathcal B$ of $d\ge0$ disjoint slot pairs, each assigned a first- or last-address tie, and fix exposed input sets $D_f,D_g\subseteq V$ with $|D_f|+|D_g|=L$. Let $c$ be a workspace-valued array supported on ordered matchings that is independent of the unexposed mask values $(f|_{V\setminus D_f},g|_{V\setminus D_g})$. Then
\[
 \mathbb E\!\left[\|A^{\mathcal B}_{f,g}c\|^2\,\middle|\,f|_{D_f},g|_{D_g}\right]
 \le 2^{-n d}\prod_{j=0}^{d-1}(1+L+2j)\,\|c\|^2 .
\]
\end{lemma}
\begin{proof}
Restricting the conditional expectation of $A_{f,g}$ to valid tuples gives a symmetric nonnegative matrix $K$ satisfying $\mathbb E\|A_{f,g}c\|^2=\langle c,Kc\rangle$. For each tuple $I$, form a graph connecting the two inputs of each mask equation (e.g.\ $f(t_i)+f(t_j)=\ell_i+\ell_j$), keeping $f$- and $g$-inputs disjoint and marking the $L$ exposed vertices. Letting $s(I)$ be the number of unexposed vertices minus the number of components with no exposed vertex, Lemma~\ref{lem:feistel-graph-differences} supplies the Schur weight
\[
 \omega(I)=2^{-ns(I)},\qquad \Pr[I\text{ tied}]\le\omega(I).
\]

Fix masks for which $I$ is tied. The two endpoints of each tie have distinct mask inputs whose difference remains nonzero under displacement. Reveal the $d$ independent shifts successively. The first vertex of edge $j+1$ is uniform; if it avoids the at most $L+2j$ exposed or previously used inputs, that edge adds an independent equation (even if its second vertex was already used). Thus $\Delta s_j\in\{0,1\}$ satisfies
\[
 \mathbb E_\delta[2^{-n\Delta s_j}\mid\text{earlier edges}]
 \le 2^{-n}+(1-2^{-n})(L+2j)/2^n \le (1+L+2j)/2^n .
\]
Iterating over $s(I^\delta)=\sum_j\Delta s_j$ in~\eqref{eq:six-orbit-operator} yields
\begin{equation}\label{eq:six-weighted-row}
 \frac{(K\omega)(I)}{\omega(I)}
 \le \frac{\Pr[I\text{ tied}]}{\omega(I)}
       \sup_{f,g:\,I\text{ tied}}\mathbb E_\delta\,\omega(I^\delta)
 \le 2^{-n d}\prod_{j<d}(1+L+2j),
\end{equation}
with impossible ties giving zero rows. The weighted Schur bound~\eqref{eq:weighted-schur} completes the proof.
\end{proof}
\begin{proof}[of Lemma~\ref{lem:six-contact-moment}]
Set $E=E_G$, $z=3$, and $E_0$ to the $b$ prescribed ends in~\eqref{eq:six-projection-product}, so choosing $k$ optional means ($d=b+k$ selected ties in Lemma~\ref{lem:six-endpoint-means}) carries multiplier $3^b 2^k$. For the $b+k$ selected owner pairs $\mathcal B$, the coefficient at an ordered numerical row $(I,\gamma)$ is
\begin{equation}\label{eq:six-orbit-coefficient}
 w(|I|,m(\gamma))\, 2^{-n(b+k)}
       \sum_{\delta\in V^{b+k}}c(I^\delta)
 = w(|I|,m(\gamma))\,(A_{f,g}^{\mathcal B}c)(I).
\end{equation}
Because displacements vary only the selected end words, they preserve $G$, admission, and weight, as well as any geometry restriction in Lemma~\ref{lem:six-contact-moment}.

At fixed $(I,f,g)$, the averaged coefficient is shared by every compatible middle assignment. Summing their squared weights first via~\eqref{eq:six-middle-contacts} with $\theta=2$ contributes $2^{(1-n)s} e^{2\lambda}2^{-nt}$. Next, average the $b+k$ tied means via Lemma~\ref{lem:six-endpoint-means} and sum over the at most $h^{2k}/k!$ choices of optional ends (two tables and one unordered pair per end). Evaluating the binomial series
\begin{equation}\label{eq:optional-mean-series}
 \sum_{k\ge0}\frac{z^k}{k!}\prod_{j<k}(1+L+2j)
 =(1-2z)^{-(1+L)/2} \qquad (0\le 2z<1)
\end{equation}
yields the overall bound
\[
 e^{2\lambda} 2^{-nt}2^{(1-n)s}(3/2^n)^b
 \prod_{i<b}(1+L+2i)\,(1-4\lambda)^{-(1+L+2b)/2}.
\]
Setting $b=s=L=t=0$ gives $e^{2\lambda}(1-4\lambda)^{-1/2}=\Gamma(h^2/2^n)$ as used in~\eqref{eq:feistel-six-query-sum}, while for fixed $(b,s,L)$ the prefactor is uniformly bounded on $\lambda\le1/16$. Finally, writing $u=|B|$, any polynomial factor is absorbed pointwise via $2^u(1+j+u)^m\le C_m 2^j 3^u$.
\end{proof}
\section{Proofs of the Six-Round Path-Opening Bounds}\label{app:opening-details}
This appendix gives the complete proofs of Lemma~\ref{lem:six-stopping-loss} (total stopping error) and Lemma~\ref{lem:six-stored-reads} (four physical reads) from Section~\ref{sec:six-query}.

\subsection{Parent Reconstruction, Failure Witnesses, and Proof of Lemma~\ref{lem:six-stopping-loss}}\label{sec:six-stop}\label{app:witnesses}
We bound rejected extensions by deleting guessed fresh cells to recover an admitted parent first, establish the crossing-rank and fixed-witness bounds, and verify each failure witness of Lemma~\ref{lem:six-stopping-loss}.

Let $c^{\rm ord,miss}$ and $c^{\rm ord,rec}$ be the ordered coefficients lifted from $c^{\rm miss}$ and $c^{\rm rec}$ as in Appendix~\ref{app:ordered-weights}, with averages acting on the already restricted array (at a first address $a_0$ with two owners, whether $x_0$ is recorded depends on whether $T_1(a_0)\in\{t_0+u_i,t_0+u_j\}$). Writing $D_j$ for the physical read at table $j$, $D_{\ge j}=D_4\cdots D_j$, and $D_{\ge5}=\Id$, let $\psi_j$ collect missing-input prefixes that stop before read $j$, $\psi_{\rm rej}$ those that fail admission or retention after completion, and $\psi'_j$ the second terms of~\eqref{eq:six-marked-end-split} on recorded paths. By Lemma~\ref{lem:six-missing-agreement},
\begin{equation}\label{eq:six-failure-vectors}
 \eta_p(c)-W_6^p C_p^{\rm flat}c
 =\sum_{j=1}^{4}D_{\ge j} \psi_j + \psi_{\rm rej}
  +\sum_{j\in\{1,4\}}D_{\ge j+1} \psi'_j .
\end{equation}

Each rejected row $R'$ records its read prefix. For a set $F\subseteq\{1,2,3,4\}$ of guessed fresh positions, let $O_F(R')$ denote the parent observation obtained by deleting the visited cells in $F$ and removing the new path's prefix, and write $a_{R',F,\pi}$ for the amplitude sum at fixed $(R',F)$ and compatible parent pairing $\pi$ (including the sum over old hidden words).
At fixed masks, the four reads identify the visited cells, so deleting those in $F$ recovers the unique observed parent $O_F(R')$ (whose pairings determine the hidden addresses while the prefix fixes the inserted path). Applying Cauchy--Schwarz over the $16$ choices of $F$ and then over the pairings of Lemma~\ref{lem:six-blank-decode}, and averaging over masks, gives
\begin{equation}\label{eq:six-prefix-recovery}
 \|\psi_{\rm rej}\|^2\le16\,\mathbb E\sum_{R',F}2^{b(O_F(R'))}
     \sum_{\pi\in\operatorname{Pair}(O_F(R'))}\|a_{R',F,\pi}\|^2 .
\end{equation}

For a prescribed collection of crossings, form the \emph{crossing graph} on the incident contact groups with an edge between the groups of middle owners $i,j$ for each crossing with predicted-end owners $s,s'$, requiring
\begin{equation}\label{eq:six-extra}
 v_i+v_j=a_i+a_s,\qquad u_i+u_j=b_j+b_{s'} .
\end{equation}
At fixed endpoints, masks, and within-group offsets in a disjoint contact pattern, the group translations remain independent and uniform in $V^2$. Each edge~\eqref{eq:six-extra} fixes the difference between two translations. Hence, by Lemma~\ref{lem:feistel-graph-differences}, if the crossing graph has $g_0$ vertices and $c_0'$ components, the fraction of middle assignments satisfying all crossings (before distinctness tests) is either $0$ or $2^{-2n(g_0-c_0')}$.

\paragraph{Ordered expansion and fixed-witness mass.}
For an ordered parent $I=(x_j,y_j)_{j\le l}$, set $c^{\rm ord,miss}(I)=c^{\rm miss}_{\mathrm{set}(I)}/\sqrt{l!}$ (where $\mathrm{set}(I)$ forgets the order) and reserve slot $*=l+1$ for the queried pair, with coefficient
\[
 \begin{aligned}
 D(I,y)&=2^{-n}\mathbf1_{y\notin\operatorname{ran} I}\,c^{\rm ord,miss}(I),\\
 \|D\|^2&=\sum_I(1-l/2^{2n})\|c^{\rm ord,miss}(I)\|^2\le\|c^{\rm miss}\|^2 .
 \end{aligned}
\]
Old witness indices range over $[l]$. Let $G$ specify the ordered child middle pairs, middle entries, and end addresses (with $*$ distinguished), let $m_G$ be its cell count, and let $E_0(G)$ be the shared ends of its parent. At fixed masks, define the numerical end-word array $v_G(D)[Y,Z]=w(l+1,m_G)D(I,y)$, setting $D=0$ on invalid tuples and whenever the last plaintext is not $x_0$. By Lemma~\ref{lem:six-visible-decode} (using only Condition~1 at fixed ordered $G$), the end words $(Y,Z)$ stand in bijection with compatible endpoints, and~\eqref{eq:feistel-first-contact-match} identifies $v_G(D)$ with the amplitudes prior to closing the old ends. For a witness test $P_{\mathcal W}$ on fixed witness slots, define its \emph{projected squared mass}
\begin{equation}\label{eq:rejected-parent}
 \mathcal E_{\mathcal W}=\mathbb E\sum_{F,G,B}2^{|B|}
             \|P_{\mathcal W}Q_B^{E_0}v_G(D)\|^2 .
\end{equation}
\begin{lemma}[Squared mass of a fixed rejection witness]\label{lem:six-witness-mass}
Fix integers $a,s_0,e_0\ge0$ and the slots and contact-group restrictions of a completed-rejection witness $\mathcal W$ (with projection $P_{\mathcal W}$) such that:
\begin{enumerate}
 \item $P_{\mathcal W}$ commutes with all old hidden end-word means;
 \item at fixed external labels, its mask event depends on $L=O(|\mathcal W|)$ specified inputs and has probability at most $2^{-na}$;
 \item it prescribes $s_0$ middle ties on disjoint slot pairs, and for every eligible exact contact pattern $\mathcal P$, its remaining word equations hold on at most a $2^{-ne_0}$ fraction of $\mathcal A(\mathcal P)$ (as in Lemma~\ref{lem:six-weighted-middle-contacts}).
\end{enumerate}
Then for $H^2/2^n\le1/16$, there is a constant $C_{\mathcal W}$ depending only on $|\mathcal W|$ such that
\[
 \mathcal E_{\mathcal W}\le C_{\mathcal W}\,2^{-n(a+s_0+e_0)}\|c^{\rm miss}\|^2.
\]
\end{lemma}
\begin{proof}
Grouping~\eqref{eq:six-prefix-recovery} by parent ordering and first failed test yields~\eqref{eq:rejected-parent} before the factor $16$. Both numerical admission and blank-set retention depend only on addresses and middle entries. Because a completed prefix missed all old paired owners, varying their hidden end words leaves its hit tests unchanged, so these indicators commute with the old end means. Dropping retention, expanding optional means via~\eqref{eq:optional-projection-bound}, and bounding factors incident to the witness by $2\Id$ each leaves only means that preserve the witness's external labels.

Slice $D$ by the witness labels $\xi$, which are preserved by all remaining means, and reveal the $L$ mask inputs deciding the required mask event $H_\xi$. Since Lemma~\ref{lem:six-endpoint-means} holds for every revealed value and $\Pr(H_\xi)\le 2^{-na}$,
\begin{equation}\label{eq:six-conditioned-slot-sum}
 \mathbb E\sum_\xi\mathbf1_{H_\xi}\|A^{\mathcal B}D_\xi\|^2
 \le 2^{-n(a+k)}\prod_{j<k}(1+L+2j)\,\|D\|^2 .
\end{equation}
For fixed masks and an external child tuple $K$ with $K|_{\mathcal W}=\xi$, the squared coefficient $\|(A^{\mathcal B}D_\xi)(K)\|^2$ multiplies the sum of $w(|K|,m)^2$ over all compatible middle assignments. Dropping the remaining parent and prefix restrictions inside this nonnegative sum (noting each assignment determines $F$ uniquely), Lemma~\ref{lem:six-weighted-middle-contacts} with $\theta=1$ bounds the sum by $e^\lambda 2^{-n(s_0+e_0)}$, where $\lambda=H^2/2^n$. Summing over the at most $H^{2k}/k!$ choices of $\mathcal B$ and setting $d=a+s_0+e_0$ yields, \emph{for fixed witness slots prior to summing their choices},
\begin{equation}\label{eq:fixed-rejected-witness}
 \mathcal E_{\mathcal W}\le
 \frac{C_{|\mathcal W|}e^\lambda}{2^{nd}}
 \sum_{k\ge0}\frac{\lambda^k}{k!}
   \prod_{j<k}(1+L+2j)\,\|c^{\rm miss}\|^2
 \le C_{\mathcal W} 2^{-nd}\|c^{\rm miss}\|^2 ,
\end{equation}
where the series converges by~\eqref{eq:optional-mean-series} since $\lambda\le1/16$.
\end{proof}

\paragraph{Repeated contacts and contacts with paired paths.}
For an early stop, deleting the fresh prefix cells via~\eqref{eq:six-prefix-recovery} at the stopping address leaves hit tests that commute with the old means (since the prefix has visited no old shared end). The projection and conditioning bounds of Lemma~\ref{lem:six-witness-mass} then apply directly to $c^{\rm ord,miss}$ with the old weight and the fresh-prefix squared factor $2^{-n|F|}$ before appending a partner.

A first hit on an already paired owner costs $2^{-2n}$ for specified owners. The old contact contributes $2^{-n}$, either via~\eqref{eq:six-numerical-weight} at a middle cell or via its mask equality at an end. The new hit at $T_2,T_3,T_4$ is fixed by the preceding fresh word with probability $2^{-n}$ before earlier miss tests. At $T_1$, the new mask equality is independent of an old $T_4$ tie, and the middle-contact cost is uniform in the masks. For an old $T_1$ tie, $a_0=a_i=a_j$ involves three distinct mask inputs on $c^{\rm ord,miss}$, so conditioning on $f(t_0)$ prescribes both old values.

Suppose instead that the first hit occurs on an unpaired owner $i$ at $T_r$, costing $2^{-n}$ (from the mask at $r=1$ or a fresh word otherwise). A second hit at $T_s$ with $s\ge r+2$ prescribes the fresh word at $T_{s-1}$ and costs another $2^{-n}$. For an adjacent second hit ($s=r+1$),~\eqref{eq:feistel-contact-difference} shows that the shared word maps distinct preceding addresses to distinct next addresses (with $t_i\ne t_0$ at $r=1$ because $x_0$ is missing). The second hit must therefore strike a different owner $j$, imposing:
\begin{align*}
 r=1:\quad & a_0=a_i,\quad u_i+u_j=t_i+t_0,\\
 r=2:\quad & u_0=u_i,\quad v_i+v_j=a_i+a_0,\\
 r=3:\quad & v_0=v_i,\quad u_0=b_j+T_3(v_i).
\end{align*}
For $r=1,2$, the second equation fixes a difference of independent group translations (as $i$ is unpaired). For $r=3$, the two fresh draws produce a uniform pair $(u_0,v_0)$ before miss tests. Every case therefore costs $O(2^{-2n})$ for specified owners.

\paragraph{Internal crossings and competing pairs.}
We test the admission conditions in order. For Condition~3, a shared first end costs one mask equality and fixes $u_i+u_j=t_i+t_j$ while leaving $v_i,v_j$ free before distinctness tests. Requiring $v_i+v_j=a_i+a_s$ therefore costs another $2^{-n}$ for each specified $s$. Symmetrically, a shared last end fixes $v_i+v_j$ and requires $u_i+u_j=b_j+b_s$. For Condition~4, Conditions~2 and~3 rule out paired owners of extra paths (since crossing within a shared middle cell yields a chosen path). Distinct unordered middle-owner pairs therefore form a two-edge forest on singleton groups even when they share a vertex. Thus~\eqref{eq:six-extra} has rank four in words, with intersecting owner sets using at most seven slots (allowing both orientations of the same pair). For a swap of two singleton owners,~\eqref{eq:six-core-path} gives
\[
 (T_2(u_i),T_3(v_i))=(T_2(u_j),T_3(v_j))
 \quad\Longleftrightarrow\quad
 (v_i+v_j,u_i+u_j)=(a_i+a_j,b_i+b_j),
\]
fixing both coordinates of their relative translation (a fraction $2^{-2n}$).

\paragraph{Change in visibility when an end cell is blank.}
Let $e$ be the marked shared end. A discrepancy occurs only when $B$ passes~\eqref{eq:six-hidden-test} while $B\cup\{e\}$ fails. Reconstructing with $e$ visible incurs multiplicity $2^{|B|}$ (Lemma~\ref{lem:six-blank-decode}) on the pre-reflection component $Q_{B\cup\{e\}}v_G$, whose moment allows weight $3^{|B|+1}\ge 2^{|B|}$. Although averaging $e$ can shift the marked endpoint, it preserves $a_0$ by~\eqref{eq:six-end-displacement}. Since at most two paths own $a_0$, summing over the possible marks costs at most a factor of $2$ in squared norm, and at fixed mark we place that path first as in~\eqref{eq:six-reconstruction-sum}.

A failed test~\eqref{eq:six-hidden-test} involves $u_i,v_j$ from two distinct hidden pairs together with a private end owned by $s$ (belonging to either pair or a third hidden pair). Let $k\in\{2,3\}$ count these pairs; one of them must contain the mark since the test passed before hiding $e$. The two failure modes require:
\begin{align*}
 \text{blank }T_4\text{ end at }s:\quad & a_{ij}^{\rm pred}=a_s\ \Longleftrightarrow\ v_i+v_j=a_i+a_s,\\
 \text{blank }T_1\text{ end at }s:\quad & b_{ij}^{\rm pred}=b_s\ \Longleftrightarrow\ u_i+u_j=b_j+b_s.
\end{align*}
Each case fixes one difference between the two independent group translations at fixed masks, and displacing end words preserves this equation. With the mark placed first, Lemma~\ref{lem:six-contact-moment} ($b=k$, $t=1$) bounds the squared cost by
\[
 O\!\left(\sum_{k=2}^3
 \underbrace{H^{2k-1}}_{\text{slot choices}}
 \underbrace{2^{-nk}}_{\text{required blank ends}}
 \underbrace{2^{-n}}_{\text{word difference}}
 \right)\|c\|^2
 =O(H^2/2^{2n})\|c\|^2 .
\]

\begin{proof}[of Lemma~\ref{lem:six-stopping-loss}]
With the query fixing one slot, a witness having $v$ free old slots and $d=a+s_0+e_0$ prescribed words has total squared cost bounded by
\begin{equation}\label{eq:six-failure-count}
 H^v2^{-nd}\le H^2 2^{-2n}(H^2/2^n)^{d-2},
 \qquad d\ge2,\quad v\le 2d-2 ,
\end{equation}
which is $O(H^2/2^{2n})$ for $H^2/2^n\le 1/16$. By the estimates above, all five failure modes satisfy $d\ge2$ and $v\le 2d-2$:
\begin{enumerate}
 \item \emph{Condition~1 of Definition~\ref{def:six-admitted} (second or paired hit):} $v\le 2$, $d=2$, cost $H^2/2^{2n}$.
 \item \emph{Condition~2 of Definition~\ref{def:six-admitted} (extra path through a paired owner):} specify middle owners $i,j$, predicted-end owners $s,s'$, and a mate of one of these four. The crossing~\eqref{eq:six-extra} gives $e_0=2$, and the mate adds one tie or mask equality, so $(a,s_0,e_0)\in\{(0,1,2),(1,0,2)\}$. With the inserted slot among these owners, this leaves $v\le 4$, $d=3$, and cost $H^4/2^{3n}$.
 \item \emph{Condition~3 of Definition~\ref{def:six-admitted} (crossing at a shared end):} $v\le 2$, $d=2$, cost $H^2/2^{2n}$.
 \item \emph{Condition~4 of Definition~\ref{def:six-admitted} (singleton crossings or partner swap):} $(v,d)=(6,4)$ for two distinct crossings (cost $H^6/2^{4n}$) and $(v,d)=(1,2)$ for a middle-partner swap (cost $H/2^{2n}$).
 \item \emph{Retention rule~\eqref{eq:six-hidden-test} (crossing of hidden pairs):} $v\le 2k-1$, $d=k+1$ for $k\in\{2,3\}$, cost $H^{2k-1}/2^{(k+1)n}$.
\end{enumerate}
Thus every term on the right-hand side of~\eqref{eq:six-failure-vectors} has squared norm $O(H^2/2^{2n})$. Taking square roots and summing these unitary continuations yields $\|\eta_p(c)-W_6^p C_p^{\rm flat}c\|=O(H/2^n)$.
\end{proof}

\subsection{Middle-Word Erasure and Component Recovery}\label{sec:six-middle-read}
Fix the query point, the masks and the set $F$ of prefix positions guessed to be fresh. At a middle read $j\in\{2,3\}$, erase the word at the visited address $e$ in $T_j$ but keep the address. Write $\xi$ for the addresses and numerical words of the cells read at positions in $F$, in read order. Removing these cells leaves a reduced observation $R$. Restoring the word $y$ at $e$ in $R$ gives the parent observation $R^y$.

The pair $(R,\xi)$ indexes the physical row after erasure. Indeed, replaying the first $j-1$ reads from the query point determines every visited prefix cell without using $T_j(e)$. Thus the physical row determines $\xi$ and $R$, and reinserting the cells of $\xi$ into $R$ recovers the row. Distinct pairs are therefore orthogonal. In particular, two fresh prefixes can reach the same $e$ and leave the same $R$ while differing in a word that remains in the physical tables.

Let $t$ distinguish the three recorded cases (private, shared numerical or blank next address) and the first-contact case. For each $t$, let $D_t(R)$ contain all possible erased words for that case over the prefixes compatible with $R$. For $y\in D_t(R)$ and $\pi\in\operatorname{Pair}(R^y)$, write $a_{t,R,\xi,y,\pi}$ for the sum of amplitudes over compatible hidden end words, taking an empty sum to be zero. By~\eqref{eq:unread-leakage}, erasure sums amplitudes within each physical row and contributes a factor $2^{1-n}$ to the squared norm. Applying Cauchy--Schwarz first to the four cases, then to the candidate words and finally to the pairings as in~\eqref{eq:six-pairing-cost}, we obtain
\begin{equation}\label{eq:six-list-pairing}
 2^{1-n}\,\mathbb E\sum_{R,\xi}\left\|\sum_{t,y,\pi}a_{t,R,\xi,y,\pi}\right\|^2
 \le 4\cdot2^{1-n}\,\mathbb E\sum_{t,R,\xi,y,\pi}
       |D_t(R)|\,2^{b(R^y)}\|a_{t,R,\xi,y,\pi}\|^2 .
\end{equation}
Here the expectation averages over the masks. We combine the at most $2^{j-1}$ choices of $F$ by Cauchy--Schwarz, since a physical row need not determine which cells were fresh.

Omit from the occupied-cell hypergraph every edge that reads the erased word, write $C(\ell,z)$ for the resulting connected component of a surviving vertex $(\ell,z)$, and for $\ell\ne j$ define the \emph{excess-count address set}
\[
 L_\ell(R)=\{z:\nu_\ell(C(\ell,z))>\nu_j(C(\ell,z))\}.
\]
Let $b_0$ be the number of old blanks, $s_j$ the number of shared $T_j$-cells, and $N_j=2b_0+2s_j+6$.
\begin{lemma}[Component imbalance at a broken path]\label{lem:six-component-recovery}
Let $e$ be the erased $T_j$-address ($j\in\{2,3\}$) in the observation $R$. If a surviving private $T_\ell$-address $z$ ($\ell\ne j$) lies on a path through $e$, then
\begin{equation}\label{eq:six-component-list}
 z\in L_\ell(R).
\end{equation}
Moreover, $|L_\ell(R)|\le N_j$ for every $\ell\ne j$.
\end{lemma}
\begin{proof}
Let $v=(\ell,z)$ be a surviving private $T_\ell$-vertex on a path through the erased $T_j$-vertex $(j,e)$. If $v$ is isolated, it already has excess one. In a paired component, only its chosen path uses $v$ (Lemma~\ref{lem:six-visible-components}), so erasing $e$ isolates $v$.

In an all-private component, only one chosen path breaks, while every intact path contributes equally to both table counts within its component. Hence each remaining component $C$ satisfies
\[
 \nu_\ell(C)-\nu_j(C)=\mathbf1_{\{v\in C\}}-\mathbf1_{\{(j,e)\in C\}}.
\]
Because every edge incident to $(j,e)$ read the erased word, $(j,e)$ becomes isolated, and the component of $v$ retains excess one even if an extra edge survives there. Outside the original component (which holds at most six $T_\ell$-vertices), old blanks contribute at most $2b_0$ isolated $T_\ell$-vertices and components sharing a $T_j$-cell contribute at most $2s_j$ candidates. All other components have zero excess, proving~\eqref{eq:six-component-list} and $|L_\ell(R)|\le N_j$.
\end{proof}

\begin{corollary}[Total squared error of middle-table reads]\label{cor:middle-table-reads}
For $H=h+3\le c_0\,2^{n/2}$, the middle-table reads ($j\in\{2,3\}$) have total squared error $O(2^{-n})\|c\|^2$ (specifically $O(2^{-n})\|c^{\rm rec}\|^2$ for recorded reads and $O(H/2^{2n})\|c^{\rm miss}\|^2$ for first contacts).
\end{corollary}
\begin{proof}
The erased $T_j$-word is the XOR of its two neighboring addresses on the old path. On a recorded path $F=\varnothing$, so $R$ fixes the preceding address $z_{\rm prev}$. At a first contact both neighbors of the old owner are private. A blank next address is possible only at $T_4$ after a recorded read at $T_3$. Let $i$ be the recorded path, with $v_i=e$. Its mate has isolated middle addresses $u',v'$ satisfying $b_i=u'+T_3(v')$ with $v'\ne v_i$, so the entry at $v'$ survives. Writing $U_0,V_0$ for the isolated middle addresses after erasing the word at $v_i$, define
\[
 B(R)=\{u'+T_3(v'):u'\in U_0,\ v'\in V_0\setminus\{v_i\}\},
\]
where each isolated set has size at most $2b_0+6$. Letting set addition denote pairwise XOR and letting $\operatorname{dom}_{\rm num}$ include isolated addresses, the candidate sets $D_t(R)$ for all four cases (together with their size bounds and reconstructed squared weights prior to multiplying by $|D_t(R)|$ and $2^{1-n}$) are:
\begin{itemize}
 \item \emph{Recorded, private next address:} $D_t(R)=z_{\rm prev}+L_{j+1}(R)$, size $\le N_j$, squared weight $O(1)$;
 \item \emph{Recorded, shared numerical next address:} $D_t(R)=z_{\rm prev}+\operatorname{dom}_{\rm num}T_{j+1}$, size $\le H$, squared weight $O(H/2^n)$;
 \item \emph{Recorded, shared blank next address:} $D_t(R)=z_{\rm prev}+B(R)$, size $\le (2b_0+6)^2$, squared weight $O(1)$;
 \item \emph{First contact (private neighbors):} $D_t(R)=L_{j-1}(R)+L_{j+1}(R)$, size $\le N_j^2$, squared weight $O(H/2^n)$.
\end{itemize}
A shared numerical neighbor has at most $H$ possible mates. A specified middle tie costs $2^{-n}$ by Lemma~\ref{lem:six-contact-moment} ($s=1$). For an end tie, we apply~\eqref{eq:six-conditioned-slot-sum} to the ordered old array with the mark first, bounding factors incident to the two owners by $2\Id$ each and revealing their two mask inputs (contributing $2^{-n}$ with $L=2$).

At a first contact, all $j-1$ preceding reads are fresh. In~\eqref{eq:six-list-pairing} we sum over $\xi$ after squaring, so each fresh word contributes weight $2^{-n}$. Fix the old parent and the first $j-2$ fresh words. By~\eqref{eq:six-core-path}, varying the last fresh word runs through all $2^n$ addresses of $T_j$ exactly once. At most $H$ of them are occupied. Summing the earlier fresh words with their uniform weights costs at most one, so the total weight of first contacts is at most $H/2^n$ times the parent weight.

Lemma~\ref{lem:six-contact-moment} absorbs any fixed polynomial in $(b_0,j(G))$ alongside the pairing weight, and $s_j\le j(G)$ makes every candidate count except the numerical shared-address case such a polynomial. Substituting into~\eqref{eq:six-list-pairing} therefore yields
\begin{equation}\label{eq:six-middle-cost}
 \begin{aligned}
 \text{recorded path:}\quad &O\!\left(2^{-n}+\frac{H}{2^n}\frac{H}{2^n}\right)=O(2^{-n}),\\
 \text{first contact:}\quad &O\!\left(2^{-n}\frac{H}{2^n}\right)=O(H/2^{2n}).
 \end{aligned}
\end{equation}
\end{proof}

\subsection{Private-End Cancellation and Proof of Lemma~\ref{lem:six-stored-reads}}\label{sec:six-end-read}\label{app:middle-cases}
We now bound private-end reads via conditional zero partner-sum cancellation and complete the proof of Lemma~\ref{lem:six-stored-reads}. At a recorded private first cell, each pairing identifies the unique owner $i$ of $a_0$ and the word $t_0+u_i$, so~\eqref{eq:unread-leakage} and~\eqref{eq:six-mean-series} immediately give squared error $O(2^{-n})$. At the remaining private ends, however, all $2^n$ words can contribute.

\paragraph{A private end without other shared-end means.}
Write $c_l$ for the restriction of $c$ to matchings of size $l$.
For $k=0$ other means, deleting the fresh prefix cells leaves surviving end addresses and middle entries that still determine the parent pairing list. Fix a pairing and order its $l$ owners (mark first on a recorded path), normalized by $1/\sqrt{(l-1)!}$ (recorded) or $1/\sqrt{l!}$ (missing). Varying only the erased owner's ciphertext $(r',z)$ at fixed plaintexts (omitting $x_0$ if missing) gives a slice $d_z(r')$, extended by zero on invalid matchings, that sums to zero by~\eqref{eq:six-zero-sum}. At $b$, erasure contributes $2^{-n/2}$ and a first contact also prescribes the fresh word $u_0+b$, giving
\[
 v_i(b)=s\sum_z d_{i,z}(b+g(z)),\qquad
 s=\begin{cases}
 2^{-n/2}&\text{on a recorded path},\\
 2^{-n}&\text{at a first contact}.
 \end{cases}
\]
At fixed $b$, the remaining fresh draws have squared weight $\sum_{u_0,v_0}2^{-2n}=1$. The row means $\mu_z=2^{-n}\sum_{r'}d_z(r')$ sum to zero, and the independent shifts $g(z)$ cancel cross terms between centered rows. Summing the unscaled squared norm over $b$ therefore costs at most $\|d\|^2$, yielding at most $\|c_l\|^2/2^n$ (recorded) and $l\|c_l\|^2/2^{2n}$ (first contact) summed over owners. At a first contact on entry, condition on $f(t_0)$ to fix $a_0=\ell_0+f(t_0)$ and discard slices with $x_0$ in another slot, leaving $2^{-n/2}\sum_{t\ne t_0} d_t(a_0+f(t))$. Before normalization, the centered rows have conditional variance at most $2^{-n}\|d\|^2$, while the omitted row leaves mean $-\mu_{t_0}$ with $\|\mu_{t_0}\|^2\le 2^{-n}\|d\|^2$. Erasing and summing over owners thus costs at most $2l\|c_l\|^2/2^{2n}$.

\paragraph{Conditional bound with additional shared-end means.}
For $k$ selected shared-end means away from the erased owner, fix their base words. Let $\sigma$ denote the tuple on which their displacements act, $\nu$ the erased owner together with its opposite endpoint and the remaining fixed labels, and $\zeta\in\{a_0,b\}$ the private address. Write $I^{\delta,y}$ for the tuple with displacement $\delta$ and restored word $y$, and let $c^{\rm ord}$ be the ordered size-$l$ coefficients of $c_l$ extended by zero on invalid tuples. Define the \emph{normalized end-cell row} $v$ at $(\sigma,\nu,\zeta)$ by
\[
 v(\sigma,\nu,\zeta)=s\sum_{y\in V}\mathbf1_{\rm case}(I^{0,y})\,c^{\rm ord}(I^{0,y}),
\]
where $\mathbf1_{\rm case}$ requires $x_0\notin\operatorname{dom}I^{0,y}$ on a missing branch and requires the selected owner to have plaintext $x_0$ on a recorded branch, and $s=2^{-n}$ at a first contact with $T_4$ while $s=2^{-n/2}$ for a recorded last cell or a first contact with $T_1$.
\begin{lemma}[Conditional coefficient bound for a private end]\label{lem:six-private-end}
Let $l\le h$ with $H=h+3\le 2^{n/2}/4$, and fix a collection $\mathcal B$ of $k\ge0$ disjoint end-tie slot pairs away from the erased owner. Then the normalized end-cell rows $v$ satisfy
\begin{equation}\label{eq:six-signed-spectators}
 \mathbb E\|A^{\mathcal B}_{f,g}v\|^2
 \le \frac{C(1+k)^2}{2^n}\,2^{-nk}2^k k!\,\|c_l\|^2 ,
\end{equation}
where $C$ is an absolute constant.
\end{lemma}
\begin{proof}
After factoring out the parent pairing weight, deleting fresh cells and expanding means gives, for a missing input with geometry weight $w(l,m)$ and fresh prefix positions $F$,
\begin{equation}\label{eq:private-coefficient}
 P\,w(l,m)\,p_F\,2^{-nk}\sum_\delta 2^{-n/2}\sum_y
       \mathbf1_{\rm miss}(I^{\delta,y})\,c^{\rm ord}(I^{\delta,y}),\qquad p_F=2^{-n|F|/2},
\end{equation}
with the recorded indicator on a recorded branch. The factor $P$ tests admission, contact, and prefix; since a first hit is unpaired and a recorded shared first word is already open, these tests are invariant under restored and displaced words, so we drop $P$ after squaring. The displacement average then acts on the normalized end-cell rows $v$ above (absorbing the prescribed fresh factor into $s$ at a $T_4$ first contact).

Write $A=A^{\mathcal B}_{f,g}$ for the projection in~\eqref{eq:six-orbit-operator} acting on $\sigma$ with $\nu,\zeta$ fixed. For each first-end tie on slots $i,j$, a nonzero entry $A_{\sigma\sigma'}$ requires matching opposite endpoints, equal shifts $t_i+t_i'=t_j+t_j'$, and equal first addresses at all four old and primed endpoints (reversing the roles for a last-end tie). These conditions determine the shifts uniquely, so $A_{\sigma\sigma'}=2^{-nk}$ if all tests pass and $0$ otherwise. Exposing these mask inputs (plus $f(t_0)$ for a first-cell read) yields conditioning data $\mathcal F$ that determine $A_{\sigma\sigma'}$, with exposed sets $D_f,D_g$ of sizes $d_f\le4k+1$ and $d_g\le4k$.

Write $C_\tau$ for the original ordered slice at $\tau\in\{\sigma,\sigma'\}$ and $a_\tau=\|C_\tau\|$. At the last cell, summing over $b$ via~\eqref{eq:feistel-shifted-all} on the zero-sum ciphertext slice yields $\max(1,d_g)a_\tau^2/2^n$ for a recorded read and $l\max(1,d_g)a_\tau^2/2^{2n}$ for a first contact (after summing over possible owners). At the first cell, $a_0$ is fixed, and for each owner we discard slices containing $x_0$ in another slot. Because $t_0\in D_f$, the indicator in~\eqref{eq:private-coefficient} equals $1$ on all unexposed rows $t\notin D_f$. Hence~\eqref{eq:feistel-shifted-one} (including normalization and summing over owners) contributes at most $l(1+d_f)a_\tau^2/2^{2n}$. On the exposed rows, let $R_i$ retain tuples whose $i$-th plaintext lies in $\{(t,a_0+f(t)):t\in D_f\}$. Cauchy--Schwarz costs $d_f$, and distinctness of plaintexts gives $\sum_i\|R_i C_\tau\|^2\le d_f a_\tau^2$. Combining both parts yields
\[
 \mathbb E[\|v_\tau\|^2\mid\mathcal F]
 \le 2\bigl(l(1+d_f)/2^{2n}+d_f^2/2^n\bigr)a_\tau^2
 \quad\text{at the first cell}.
\]
Hence all three conditional multipliers are bounded by $B_k=C(1+k)^2/2^n$ for an absolute constant $C$. Expanding $\mathbb E\|Av\|^2=\mathbb E\langle v,Av\rangle$ (using $A^*A=A$ and $A_{\sigma\sigma'}\ge0$) and conditioning each entry $(\sigma,\sigma')$ on $\mathcal F$ via Cauchy--Schwarz bounds it by $B_k(\mathbb E A)_{\sigma\sigma'}a_\sigma a_{\sigma'}$. Summing over $(\sigma,\sigma')$ and applying Lemma~\ref{lem:six-endpoint-means} to the deterministic array $a$ (with $L=0$, $\sum_\tau a_\tau^2\le\|c_l\|^2$, and $\prod_{i<k}(1+2i)\le 2^k k!$) establishes~\eqref{eq:six-signed-spectators}.
\end{proof}

\begin{corollary}[Total squared error of private-end reads]\label{cor:private-end-reads}
For $h+3\le 2^{n/2}/4$, the private-end reads have total squared error $O(2^{-n})\|c\|^2$.
\end{corollary}
\begin{proof}
After squaring~\eqref{eq:private-coefficient}, bound the prefix indicator by $1$ and sum over old Condition-1 geometries with the indicated private owner at the erased address. At fixed $(f,g,\sigma,\nu,\zeta)$, complete the erased endpoint by setting
\begin{align*}
 \text{first end:}\quad &(0,\,a_0+f(0)), & T_1(a_0)&=u_i,\\
 \text{last end:}\quad &(b+g(0),\,0), & T_4(b)&=v_i .
\end{align*}
Because this representative uses the erased address (which is private to $i$), it is distinct from every other end block on that side, and its ordered matching is fixed by $(f,g,\sigma,\nu,\zeta)$. Its ordered middle assignment recovers every old address, entry, and base word via~\eqref{eq:six-core-path} (including the restored word), injecting the old numerical rows into the consistent lists of that matching without changing $m$. Applying~\eqref{eq:six-middle-contacts} with $\theta=1$ bounds their squared weights by $e^{l^2/2^n}$. At a $T_4$ first contact, the extra prefix sum at fixed $b$ is $\sum_{u_0,v_0}2^{-2n}=1$, because the third fresh word $u_0+b$ is already factored into $v$. This gives
\[
 e^{l^2/2^n}\,\mathbb E\sum_{\sigma,\nu,\zeta}
                  \|(Av)_{\sigma,\nu,\zeta}\|^2 .
\]
Together with the recorded first-cell bound above, orthogonality across recovered sizes for each of the at most $16$ fresh-prefix guesses and at most $H^{2k}/k!$ choices of $k$ means give total squared error at most
\[
 \frac{C'e^{H^2/2^n}}{2^n}\sum_l\|c_l\|^2
       \sum_{k\ge0}(1+k)^2(2H^2/2^n)^k .
\]
Because $2H^2/2^n\le 1/8$, the series converges to a constant, yielding $O(2^{-n})\|c\|^2$.
\end{proof}

\begin{proof}[of Lemma~\ref{lem:six-stored-reads}]
Fresh and stopped reads agree identically. By~\eqref{eq:six-marked-end-split} and Corollary~\ref{cor:private-end-reads} at the ends, and Corollary~\ref{cor:middle-table-reads} in the middle, each term $D_jv_{j-1}-v_j$ has norm $O(2^{-n/2})$. Since $v_0=W_6c$ and $v_4=\eta_p(c)$, telescoping yields $D_pW_6c-\eta_p(c)=\sum_{j=1}^4 D_{\ge j+1}(D_jv_{j-1}-v_j)$.
\end{proof}
\end{document}